\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.06in,top=1.02in,bottom=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem}
\usepackage{microtype,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{RGB}{22,68,95}
\definecolor{accent}{RGB}{155,67,25}
\usepackage[colorlinks,allcolors=ink,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Convergence and rates for the planar Nelder-Mead method},pdfauthor={Mingchang Liu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\title{\vspace{-1.7em}Convergence and rates for the planar\\ Nelder--Mead method}
\author{Mingchang Liu}
\date{}
\begin{document}
\maketitle
\vspace{-1.7em}
\begin{abstract}
We prove that the ordered planar Nelder--Mead method with expansion
converges to the minimizer from every noncollinear triangle when the
objective is twice continuously differentiable with positive definite
Hessian and bounded sublevel sets. Eventually every six iterations
reduce the largest objective error among the vertices by a common
factor less than one. Both conclusions hold with unit reflection and
any fixed expansion and contraction coefficients sufficiently close
to the standard pair. We group the iterations by the number of
expansions between contractions. At a nonminimal limiting level,
expansions would outnumber contractions in every late group,
contradicting the decay of area.
\end{abstract}

\section{The ordered method}

A triangle can shrink to a point at which the gradient is nonzero.
McKinnon's examples \cite{McKinnon} show that the Nelder--Mead method
can do precisely this, even on a strictly convex function. In his smooth
examples the Hessian is singular at the limit. Lagarias, Poonen and
Wright \cite[Theorem 1.2 and \S4.3]{LPW} ruled out such convergence for
positive definite Hessians when expansions are disabled. They asked
whether one can allow expansions.

An anonymous preprint \cite[Theorem 1]{Concurrent}
also reports convergence for the standard coefficients. Its
hypotheses require strict convexity, with smoothness and positive
definiteness only away from the minimizer.
We give a different argument that treats an open set of coefficients
and yields a common eventual rate. If the limiting value were too high, we could
partition the tail of the run into groups in which expansions
outnumber contractions. The strict inequality lets us vary the two
coefficients from one run to another.

We use the ordering and comparisons of Lagarias, Reeds, Wright and
Wright \cite[\S2]{LRWW}. Write $f(a)\le f(b)\le f(c)$ for the values on
the current triangle. Set $m=(a+b)/2$, $v=c-m$, $r=m-v$ and
$e=m-\chi v$. Replace $c$ according to the following rule.
\[
\begin{array}{@{}ll@{}}
\toprule
\text{Value at the reflection}&\text{Replacement}\\ \midrule
 f(r)<f(a)& e\text{ if }f(e)<f(r),\quad r\text{ otherwise}\\
 f(a)\le f(r)<f(b)&r\\
 f(b)\le f(r)<f(c)&m-\gamma v\quad\text{(outside contraction)}\\
 f(c)\le f(r)&m+\gamma v\quad\text{(inside contraction)}\\
\bottomrule
\end{array}
\]
Here $\chi>1$ and $0<\gamma<1$. Figure~\ref{fig:trials} shows the four trials. Since $f(m)<f(b)$ by strict convexity,
both contraction tests succeed and a shrink never occurs. Retain the
relative order of $a,b$ and insert the new vertex \emph{after} any
survivor with the same value. We denote an accepted expansion by $E$,
either contraction by $C$, and a reflection inserted in position $j$
by $R_j$. Thus $R_1$ includes an unsuccessful test of $e$. In
particular, the expansion has to improve on the reflection. This
distinction matters when comparing variants of the original
method \cite{NM,LRWW}.

\begin{theorem}\label{thm:conv}
Let $f\in C^2(\mathbb R^2)$ have positive definite Hessian everywhere
and bounded sublevel sets. With $(\chi,\gamma)=(2,1/2)$ all three
vertices converge to the unique minimizer $p$ of $f$, for every
noncollinear initial triangle and every initial ordering consistent
with its values. There is a single open neighborhood of $(2,1/2)$ on which the
same assertion holds for every fixed pair, every such objective
and every such start.
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=2.5cm,y=1.25cm]
\coordinate (a) at (-.32,1.12); \coordinate (b) at (.32,-1.12);
\coordinate (c) at (1,0); \coordinate (r) at (-1,0);
\coordinate (e) at (-2,0); \coordinate (m) at (0,0);
\fill[ink!8] (a)--(b)--(c)--cycle;
\draw[black!55] (e)--(c);
\draw[ink,thick] (a)--(b)--(c)--cycle;
\draw[ink,dashed] (a)--(r)--(b);
\foreach \p in {a,b,c,r,e,m} \fill[ink] (\p) circle (1.7pt);
\foreach \x in {-.5,.5} \draw[accent,thick,fill=white] (\x,0) circle (2.3pt);
\node[above] at (a) {$a$ (best)};
\node[below] at (b) {$b$ (second)};
\node[right] at (c) {$c$ (worst)};
\node[above left=1pt and -4pt] at (r) {$r$};
\node[left] at (e) {$e$};
\node[above right=0pt and 1pt] at (m) {$m$};
\node[above=4pt,font=\small] at (-.44,0) {$m-\gamma v$};
\node[below=4pt,font=\small] at (.44,0) {$m+\gamma v$};
\end{tikzpicture}
\caption{The four trials for $(\chi,\gamma)=(2,1/2)$. The dashed triangle is
the half-turn of $abc$ about $m$. The open circles are the outside and
inside contractions, which halve the area.}
\label{fig:trials}
\end{figure}

Put $W_i=f(c_i)-f(p)$ at the start of iteration $i$. A single
iteration may leave $W_i$ unchanged. Our rate concerns a fixed number
of successive iterations, counting a rejected trial as part of its
iteration.

\begin{theorem}\label{thm:rate}
There are a neighborhood $U$ of $(2,1/2)$ and $0<\lambda<1$ such
that for every $f$ and initial triangle as in Theorem~\ref{thm:conv},
every admissible initial ordering and every fixed $(\chi,\gamma)\in U$,
\[
                         W_{i+6}\le\lambda W_i
                    \qquad(i\ge i_0).
\]
In coordinates in which $\nabla^2 f(p)$ is the identity, the area $A_i$
and diameter $d_i$ satisfy $A_i\asymp W_i\asymp d_i^2$ for $i\ge i_0$
with absolute comparison constants. The index $i_0$ may depend on the run.
\end{theorem}

Neither the size of $U$ nor $\lambda$ is explicit. Reflection has
coefficient one throughout. All comparisons are exact. On positive
definite quadratics five steps suffice (Corollary~\ref{rate:five}).
For convergence alone we can allow a singular Hessian at the minimum
and require positive curvature only along the other levels, under
the hypotheses of Corollary~\ref{cor:tangent}.

\paragraph{Scope of verification.}
For the standard pair, Appendix~\ref{term:cert} gives two finite rational
tests and their counts. The \href{https://github.com/michaeliu4/nelder-mead-verification/tree/7d97894bf5f2ec5812c48e290b0da393ea269921}{Python programs}
reproduce both tests.
The coefficient and rate extensions have received preliminary checks,
but full independent verification of their proofs is pending.
In addition to the standard argument, they use the exclusion of
equal counts in Lemma~\ref{lem:group} and, for the rate, the
variable-radius estimates of Section~\ref{rate:sec} and
Appendix~\ref{rate:appendix}.

\subsection{What expansion changes}

For the standard rule, equality of the three limiting values and decay
of the diameter are due to \cite[Theorems 5.1--5.2]{LRWW}. The difficulty
is to identify the limiting value. Mack \cite{Mack} gives a Lean proof
for $x^2+y^2$. An invertible affine change of variables transports the
trials and preserves their ranks, so this also treats every positive
definite quadratic in the plane. For a general function, even a very
accurate quadratic approximation may reverse a comparison near a tie.

The argument in \cite{Concurrent} adapts Mack's potential, controlling
the changes in the objective gaps across long strings of reflections.
Our proof uses the projection of the triangle at the two ends of
such a string. The terminal count uses only the area and two
horizontal lengths at the next contraction.
Han and Neumann \cite[\S3.3]{HN} analyze a special planar start
with the minimizer as a vertex. For matrix product criteria see
Gal\'antai \cite{Galantai,G24}. Gugat \cite{Gugat} gives deterministic
inertia identities and studies almost sure convergence under a
probabilistic model. Here the common rate factor applies to every
admissible start and the decisions are deterministic.

Consider a small triangle on a regular level. At a contraction its
normal width is of order at most the square of its diameter. On
magnifying the normal coordinate by one extra power of the inverse
diameter, the objective becomes
\[
                          q(x,y)=y+x^2/2.
\]
Lagarias, Poonen and Wright \cite[\S\S3.3--3.8]{LPW} used this
normalization and measured area relative to the cube of a horizontal
length. Expansion can drive this ratio arbitrarily low. The question
is how many contractions the triangle can then undergo before
expansions resume.

Call the time from one contraction up to but excluding the next an
\emph{interval}. Mark an interval if it contains at least three
expansions. A \emph{group} runs from a marked interval up to but
excluding the next marked interval. For the standard rule its area
multiplier is $2^{E-M}$, where $E$ counts expansions and $M$ counts
contractions. We use $E$ for the move as well as its count. We shall
prove that on a regular limiting level marks must recur and that
every sufficiently late group would have $M<E$. This is incompatible with area tending to zero. To vary the
coefficients, one must first bound the counts in a group whose
area decreases. Along coefficients tending to the standard pair,
such a group would then yield a limiting group with $M\ge E$.

An opening interval with $N$ expansions contributes $1-N$ to $M-E$.
A long run of expansions may leave the normalized area $B$ of
Section~\ref{sec:regular} very small. Count the intervals without
expansion until $B$ reaches a threshold $b_*$ or expansions resume.
When $B$ starts below $b_*$, their number is bounded by a constant
plus a multiple of $\log(b_*/I_1)$, where $I_1$ is a second
normalized area just after
the opening interval (Lemma~\ref{lem:stop}). After this recovery
the remaining short intervals add at most four to $M-E$
(Lemma~\ref{lem:high}). Figure~\ref{fig:group} illustrates the count.
Its sign depends on the constants.

Reflections preserve shape but can move a triangle far from its
starting point. We keep the limiting comparisons at \emph{both ends}
of a long string of reflections. To bound $I_1$ we work backwards
from the last expansion of the opening interval
(Section~\ref{term:sec} and Appendix~\ref{term:cert}).
Section~\ref{sec:global} explains why a finite count suffices.
The rate requires a separate argument in Section~\ref{rate:sec}
because a long reflection string can change the distance to the
minimum. Appendices~\ref{app:energy}--\ref{rate:appendix} complete
the two main proofs. Appendices~\ref{bounds:sec}--\ref{ex:sec}
give further estimates and examples.

\section{Triangles near a regular level}\label{sec:regular}

\subsection{Descent and collapse}
Write $s=f(b)-f(a)$, $h=f(c)-f(a)$ and $L=f(a)+f(b)+f(c)$.
The area multipliers for $C,R,E$ are $\gamma,1,\chi$, respectively.
In particular the triangles remain noncollinear. Reflection is a
half-turn of the unordered triangle about $m$, exchanging $a,b$.
The outside contraction is a half-turn of the inside contraction.
In every direction the factors for width are in $[\gamma,1]$ at $C$
and $[1,\chi]$ at $E$. Indeed the retained segment contains $m$,
so dilation of the shorter projected interval about $m$ by
$1/\gamma$ or $\chi$ covers the longer one.

\begin{lemma}\label{lem:spread}
The diameters tend to zero and all three values tend to the same
limit. There are infinitely many contractions. For the standard pair,
if $\mu>0$ bounds the Hessian below on the initial sublevel set, then
\[
 \sum_i h_i\le20(L_0-3f(p)),\qquad
 \frac{\mu}{32}\sum_{i:\,C}d_i^2+
 \frac{\mu}{8}\sum_{i:\,E}d_i^2\le L_0-3f(p).
\]
Here length is Euclidean.
\end{lemma}
\begin{proof}
All three ordered values are nonincreasing. Write $a,b=m\mp u$,
where $u$ is a vector in this calculation. At $C$ the decrease of $L$
is at least
\[
             \frac{1-\gamma}{2}
             \bigl(h+\mu |u|^2+\mu\gamma |v|^2\bigr).
\]
Apply strong convexity first to $a,b$ and then to $m$ and the better
of $c,r$. At $E$, strong convexity at $r=(1-1/\chi)m+e/\chi$
and $f(e)<f(r)$ give $f(e)<f(m)-\mu\chi |v|^2/2$.
The decrease is therefore at least $\mu(|u|^2+\chi |v|^2)/2$.
Compare the descent bounds in \cite[Theorem 2.1]{GH}.
Now $d^2\le4(|u|^2+|v|^2)$. This proves the second estimate and
collapse along nonreflections. A final infinite string of reflections
is impossible. Its vertices would lie in the affine lattice generated
by its first triangle, in a compact sublevel, with $L$ strictly
decreasing. The width bounds now give collapse at all times.
Uniform continuity gives a common limiting value, and area tending to
zero forces contractions to recur.

Five successive $R_2$ are impossible. With the best at zero they
would insert $b-c,-c,-b,c-b,c$, contradicting strict improvement on
the second vertex. Within five moves one therefore pays at least a
quarter of the then current spread in $L$. Any preceding decrease of
spread is at most the preceding decrease of $L$. Thus
$h_i\le4(L_i-L_{i+5})$, which gives the first estimate.
\end{proof}

\subsection{The scale of a contraction}

In what follows an input is the triangle just before a contraction.
An interval with no expansion is a \emph{zero interval}. An interval
with at least one expansion is \emph{active}. We also call its input
active. A \emph{short} interval contains zero, one or two expansions.

We argue by contradiction. If Theorem~\ref{thm:conv} fails, take a
sequence of failing runs, indexed by $j$, with coefficients tending to
$(2,1/2)$. A constant sequence is allowed. Each run approaches a compact
regular level, since convergence of the values to $f(p)$ implies
convergence of the vertices to $p$ by compactness. Constants on this
level may depend on $j$. We will take a sufficiently late tail
\emph{separately in each run} before comparing runs.

Measure lengths in the metric $H=\nabla^2f(a)$ at the best vertex,
and write $G=|H^{-1/2}\nabla f(a)|$. Denote metric area by $A$ and
metric diameter by $d$. In a fixed frame the area factor relative to
ordinary area is $\sqrt{\det H}$. Define
\[
                         \Gamma=GA/d^3 .
\]
Where a metric changes along an orbit we specify which quantities are
transported. The following localization justifies uniform use of the
limits below.

\begin{lemma}\label{lem:chart}
Tails may be chosen with $jd/G=o(1)$ and relative Hessian error $o(1)$
on each metric ball of radius $jd$ about $a$, as $j\to\infty$. In a block
consisting of a single nonreflection and all following reflections up to
the next nonreflection, the metrics, their area factors and $G$ vary by
factors between $e^{-\epsilon_j}$ and $e^{\epsilon_j}$, with
$\epsilon_j\to0$. At inputs, $h=O(d^2)$ and $\Gamma=O(1)$ uniformly.
\end{lemma}
\begin{proof}
First fix the run. In the metric at $a$, Taylor's formula gives
\[
 f(r)-f(a)=s-h+O(d^2),\qquad
 f(e)-f(r)=(\chi-1)(s/2-h)+O(d^2).
\]
At an input $f(r)\ge f(b)$, proving the spread bound. Every edge
therefore has normal component $O(d^2/G)$, proving the area bound.
The constants are absolute once the relative Hessian error is small.

An $R_1$ also gives $h=O(d^2)$ by the second identity. At $R_2$,
$h-s=O(d^2)$ and the new best-to-second gap is $O(d^2)$. If another
reflection follows, either estimate at that next step bounds the new
spread $s$ by $O(d^2)$. Hence the spreads throughout any string of
at least two reflections, including the output, are $O(d^2)$.

For localization, fix $j$ and use Euclidean lengths. The spread
estimates hold with run-dependent constants by compactness. The
half-turns preserve a Euclidean diameter direction up to sign.
If strings of vanishing mesh had nonvanishing spatial extent, pass to
a limiting direction. Every limit point would have that tangent on
the limiting level. A strictly convex compact sublevel has at most
two such support points. Successive triangles intersect, so visits
near both would force a third limit point. This contradiction proves
localization. For fixed $j$, compactness of the regular band and
$d\to0$ let us require $jd/G\le1/j$ and relative Hessian error
at most $1/j$ even on the enlarged balls. Continuity and
localization give the remaining bounds on the same tail.
\end{proof}

\paragraph{Limits of finite lists.}
Take a fixed number of nonreflections starting at an input. Pass
to a subsequence on which the moves and ranks are fixed and each
intervening reflection count is fixed or tends to infinity. At an
anchor $a_0$ choose orthonormal coordinates in its metric, with unit
normal $\nu$ along the gradient and unit tangent $\tau$. Write
\[
 z=a_0+D x\tau+(D^2/G_0)y\nu,\qquad
 \frac{f(z)-f(a_0)}{D^2}=q(x,y)+o(1),\qquad q(x,y)=y+x^2/2 ,
 \tag{2.1}\label{eq:chart}
\]
on bounded sets, where $D$ is the initial metric diameter. Directional
widths stay comparable to their initial widths within fixed factors.
In particular, transverse span stays $O(D^2/G_0)$ in the first
frame and tangential span stays comparable to $D$. Bounded words
thus have ordinary limits in \eqref{eq:chart}. At the far end of a
diverging string use a fresh anchor. The spread bound there again
gives bounded coordinates. The two limiting tangents agree up to
sign, as both are parallel to the limiting diameter. The horizontal
differences agree up to a common sign and the known permutation.
Keep the same length unit $D$ at the new anchor. By
Lemma~\ref{lem:chart} the metric area factor and $G$ change by
$1+o(1)$ across the string. The scaled area $G_0 A/D^3$ therefore
passes unchanged between ends.
The linear term in the objective can change. We do not identify
score gaps across the string.

In a chart $s,h$ denote the corresponding differences of $q$.
All limiting comparisons are weak, with the tested branches and
insertion ranks inherited. In particular, an $R_1$ retains
$q(e)\ge q(r)$ even at a limiting tie. No reflection discards the
point just inserted by a reflection. At positive limiting area,
every input has its worst projection strictly outside the retained
pair. Indeed
\[
 q(r)-q(b)=(x_a-x_c)(x_b-x_c)-h\ge0 .
\]
Equality of two projections involving $c$ would force $h=0$ and
coincident sites. The following additional restriction controls the
unbounded counts left in this extraction.

\begin{lemma}\label{lem:collision}
In a diverging string of reflections two of the three limiting
horizontal projections coincide.
\end{lemma}
\begin{proof}
Otherwise the initial end gives an infinite path of weak reflections
by successive subsequences. Normalize horizontal width to one by
$(x,y)\mapsto(kx,k^2y)$. The symmetry
$(x,y)\mapsto(x+b,y-bx-b^2/2)$ makes the extreme chord horizontal
and preserves $q$. Half-turns keep this chord horizontal. Use the
notation
\[
 (t-1/2,Y),\quad(t+1/2,Y),\quad(t+s-1/2,Y+H).
\]
Here $s$ is a spacing. Each step changes $(s,H)$ to $(1-s,-H)$.
Skip one move if necessary and reverse $x$ to start successive
pairs with $H\ge0$, $0<s\le1/2$.

The middle site exceeds the chord interpolation of the scores by
$H-s(1-s)/2$. On the second step of a pair this excess is negative,
so an endpoint goes. For the middle to go first we need
$H-s(1-s)/2\ge\max((1-s)t,-st)$. Its reflection then beats both
endpoints by at least $s(1-s)$. Rejection of expansion gives
$H\le-t(s-1/2)+3(s-1/2)^2/2$. Together these require
\[
                       |t|\le T=\tfrac34-4s(1-s).
\]
A right, left or middle discard shifts the chord midpoint by
$s-1,s,0$, respectively, and replaces $s$ by $1-s$.
If an endpoint goes first the same side must go again, since the
opposite endpoint is new. Comparing the two endpoints at the
second step gives $t\ge1-s$ for a right pair and $t\le-s$ for a
left pair. These pairs send $t$ to $t-1$ and $t+1$ respectively.
A middle start sends $t$ to $t-s$ for $t>0$, to $t+1-s$ for $t<0$,
and to either at zero, as one sees by taking the two midpoints.

Consequently $[-s,1-s]$ is invariant and is reached in finitely
many pairs. Only its ends allow endpoint pairs, and two successive
exchanges of the ends would undo the last reflection. Infinitely
many pairs must start in the middle. At these starts $t$ modulo one
rotates by $-s$. For $s>1/4$ we have $T<0$. Otherwise the forbidden
open interval $(T,1-s)$ has length greater than $s$. Any translate
of $0,s,\ldots,\lfloor1/s\rfloor s$ has circular gaps at most $s$,
a contradiction in either case.
\end{proof}

\subsection{Three measures of shape}\label{sec:gauges}
At each input let $u$ be half the horizontal distance between the two
retained sites and $v$ the absolute distance of the worst projection
from their midpoint. At positive limiting area, $v>u\ge0$ and the
width is $u+v$. Use
\[
 \Phi=7u^2+v^2,\qquad P=2u+v,\qquad
 B=\frac{A}{\Phi^{3/2}},\qquad I=\frac{A}{P^3},\qquad Q=\frac{\Phi}{A}.
\]
Here and below $A$ in the model denotes actual unsigned triangle
area in $(x,y)$ coordinates. In metric coordinates take $u,v$ to be
the lengths of the corresponding vectors, and use $GA$ in the
numerators of $B,I$. Thus in model limits $I\le B$ since
$P^2-\Phi=u(4v-3u)$, and $\Phi$ is comparable to squared width.
The same comparability with $d^2$ holds in physical units.
While $B<b_*=.0255$, growth of $I$ bounds the number of
initial zero intervals. After recovery to $B\ge b_*$, a decrease
of $Q$ limits the remaining excess of contractions. Figure~\ref{fig:group}
shows where the count splits.

\section{The two ends of a long reflection string}\label{loc:rays}

A string of reflections preserves the three projected distances. Its two
ends can nevertheless have different scores. We first determine which
moves can border such a string, working at each end separately.
Throughout this section and the next we use the limiting comparisons,
including the inherited ranks. We assume positive area unless stated
otherwise. A \emph{long} string has a number of reflections tending to
infinity along the chosen subsequence. At a contraction write $r=v/u$,
setting $r=\infty$ when $u=0$. This use of $r$ for a ratio is local
to the projection estimates.

\begin{lemma}\label{loc:reverse}
At a contraction let the two projected distances from the worst point
be $a\le W$. Then $a>0$ and $4A\le Wa(W+a)$.
Suppose a move inserts a point of score $p$, retaining scores $c\le d$.
Let $l$ be the projected half-length of the retained edge and $w$ the
projected offset of the new point from its midpoint. Then
\[
\begin{array}{lll}
 C & 2p\le c+d-l^2+w^2, &4p+l^2+2w^2\ge c+3d,\\
 R & p\le c+w^2-l^2, & c+d-2p\le l^2+2w^2\quad(R_1\text{ only}).
\end{array}
\]
\end{lemma}
\begin{proof}
The reflected score minus the second score equals the product of the
signed projected displacements from the worst point minus the score
spread. At contraction the product is nonnegative. Equality would make
two points coincide. Place the worst at zero with score zero, and take
the other projections to be $a,W$ with scores $-b,-c$. Then
$0\le b,c\le aW$ and $2A=|Wb-ac-Wa(W-a)/2|$, as claimed.

For $C$, doubling the offset of the inserted point in the plane gives
the better of the old worst point and its reflection. Its score is
$2p-(c+d-l^2)/2+w^2$. It is at least $d$ and at most the score at
the opposite offset. For $R$, the former worst had score
$c+d-p+w^2-l^2\ge d$. Insertion at rank one also requires rejection
of the expansion at twice the reflected offset.
\end{proof}

At the initial end of a long string we can retain every fixed
number of its first moves, passing to a diagonal subsequence.
This gives a forward infinite sequence of comparisons. At the
terminal end the last moves similarly give a backward sequence.
We call these the forward and backward rays.

Figure~\ref{fig:columns} shows the coordinates for a collision
and the restrictions at the end of the string.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex,font=\small]
\begin{scope}[x=2.7cm,y=5.2cm]
\draw[->] (-.5,0)--(1.6,0) node[below] {$x$};
\draw[->] (-.5,-.22)--(-.5,.53) node[above] {$q$};
\coordinate (lo) at (0,0); \coordinate (up) at (0,.4);
\coordinate (si) at (1,.27); \coordinate (nw) at (1,-.13);
\fill[ink!8] (lo)--(up)--(si)--cycle;
\draw[ink,thick] (lo)--(up)--(si)--cycle;
\draw[accent,dashed,thick] (lo)--(nw)--(si);
\foreach \p in {lo,up,si} \fill[ink] (\p) circle (1.8pt);
\draw[accent,thick,fill=white] (nw) circle (2.2pt);
\node[below left=0pt and -4pt] at (lo) {$(0,0)$};
\node[above] at (up) {$(0,H)$};
\node[right] at (si) {$(1,U)$};
\node[right] at (nw) {$(1,U-H)$};
\node at (.55,-.33) {(a) one reflection};
\end{scope}
\begin{scope}[shift={(7,0)},x=7.2cm,y=5.2cm]
\draw[->] (0,0)--(.62,0) node[below] {$H$};
\draw[->] (0,0)--(0,.53) node[above] {$U$};
\fill[ink!8] (0,0)--(.375,.375)--(.5,.25)--(.375,0)--cycle;
\draw[ink] (0,0)--(.375,0) (.375,.375)--(.5,.25);
\draw[black!50,dashed] (0,0)--(.5,.25);
\draw[ink,ultra thick] (0,0)--(.375,.375);
\draw[accent,ultra thick] (.375,0)--(.5,.25);
\draw[black!45,dotted] (.375,0)--(.375,.375) (.5,.25)--(.5,0);
\node[below] at (0,0) {$0$};
\node[below] at (.375,0) {$\tfrac38$}; \node[below] at (.5,0) {$\tfrac12$};
\node[anchor=south east] at (.27,.28) {$C$: $U=H$};
\node[anchor=west] at (.51,.14) {$E$: $U=2H-\tfrac34$};
\node at (.3,-.33) {(b) the last input of a long string};
\end{scope}
\end{tikzpicture}
\caption{A long reflection string in $(x,q)$ coordinates (Lemma~\ref{loc:double}).
(a) Replace the upper point at $x=0$ by the open point. The new pair
at $x=1$ has the same height $H$. After reversing $x$ and subtracting
the new lowest score, $U$ becomes $H-U$. Lines join points of a triple.
(b) Bounds on $(H,U)$ at the last input. The region is symmetric under
$U\mapsto H-U$ (dashed axis). A contraction can follow only on the left thick edge,
an expansion only on the right one.}
\label{fig:columns}
\end{figure}

\begin{lemma}\label{loc:double}
By Lemma~\ref{lem:collision}, at either end of a long string we can
write the limiting points in $(x,q)$ coordinates as
$(0,0),(0,H),(1,U)$ with $H>0$. Then $H\le1/2$.
At the terminal input,
\begin{equation}\label{loc:strip}
 0\le U\le H,\qquad 2H-3/4\le U\le3/4-H.
\end{equation}
A contraction there requires $U=H$, retains coincident projections
and has $B=H/2$. An expansion requires $U=2H-3/4$ and $H\ge3/8$.
In the degenerate case $H=0$ the terminal input has $U=0$ and
expansion is impossible.

At the initial end with $H>0$ the preceding move has one of three forms.
\begin{itemize}
\item A contraction created the singleton, with $u=0$ at its input.
\item A contraction created the lower member of the double column,
with $r=2$ at its input and $H\le1/4$ at its output.
\item An expansion created the lower member of the double column,
with input projections $0,3/4,1$ and worst at $3/4$.
Here $3/16\le H\le15/32$.
\end{itemize}
\end{lemma}
\begin{proof}
Write $D$ for reflection discarding the upper member of the double
column and $J$ for reflection discarding the singleton. Recentring at
the lower member of the new double column gives
\[
 D:\ U\mapsto H-U\quad(U\le H),\qquad
 J:\ U\mapsto 1+H-U\quad(U\ge\max(H,1)).
\]
The word $JJ$ would discard the point just inserted. The word $DJ$
requires $U\le H-1$, so the first reflected score $U-H$ strictly
beats both survivors. Rejection of its expansion then requires
$U/2-H+3/8\ge0$, a contradiction. Thus a backward ray consists of
$D$'s and a forward ray begins with $DD$ or $JDD$.

In $DD$ the parameters alternate between $U$ and $H-U$, giving
$0\le U\le H$. In the interior both reflections beat the best and
their expansion rejections give the remaining inequalities in
\eqref{loc:strip}. At either endpoint the rejection at parameter zero
gives $H\le3/8$, which suffices. Hence $H\le1/2$. Since $DD$
restores $U$, the same bounds hold at the end of the backward ray.
If the forward ray starts with $J$, applying \eqref{loc:strip} after
that move gives $U\ge2H+1/4$.

At the terminal input discarding the upper point gives reflected
score $U-H<U$, excluding contraction. Discarding the singleton requires
$U=H$ and gives reflected score $1$, excluding expansion. Expansion
at the upper point requires $U/2-H+3/8\le0$, forcing equality in
\eqref{loc:strip}. For the degenerate case $H=0$, either member of
the double column can have the worse rank. The same two maps still
give $U=0$ at the backward end, and neither discard permits expansion.

At the initial end apply Lemma~\ref{loc:reverse}. A contraction
creating the singleton gives $U\le(1+H)/2<1$. Creating the upper
member requires $2H\le U\le(4H+3/4)/3<1$, excluding both $D$ and
$J$. For the lower member the better inverse score is
$3/8-(U+H)/2\ge\max(U,H)$. Thus the ray starts with $DD$, so
$U\ge0$ and $H\le1/4$. The two possible input shapes follow by
doubling the corresponding offset.

An expansion inserts a best point. If this is the singleton, the old
reflected score $H/4+U/2-1/8$ gives $U\le H/2-1/4\le0$. Then $DD$
forces $U=0,H=1/2$, contrary to \eqref{loc:strip}. For insertion
at the lower member the old worst has projection $3/4$ and score
$3(H+U)/4-3/32$. Comparing it with both survivors gives
\[
 H/3+1/8\le U\le3H-3/8.
\]
The upper bound excludes $J$, since $U\ge2H+1/4$ would require
$H\ge5/8$. Combining the lower bound with
$U\le\min(H,3/4-H)$ gives the stated range.
\end{proof}

\begin{lemma}\label{loc:escape}
An expansion terminating a long reflection string reaches the next
contraction input with $B>.07$. Counting from this expansion, the
number of expansions is $1$, $3$ or $30$. In the first case
$H=3/8$, $\Phi=2$ at the contraction input and no reflection intervenes.
\end{lemma}
\begin{proof}
Switch to $(x,y)$ coordinates. The input points are
$a=(0,0)$, $b=(1,2H-5/4)$ and $c=(0,H)$. The expansion inserts
$p=(3/2,H-15/8)$. If $b$ precedes $a$, then $H=3/8$ and the next
reflected score is $9/8$. This forces contraction with
$B=(3/8)/2^{3/2}$.

For order $(p,a,b)$ the next two points are
\[
 d=(1/4,-5H/2-5/16)\quad(E),\qquad
 j=(7/4,-3H/2-35/16)\quad(R).
\]
Indeed the two margins for $d$ (best minus reflection, reflection
minus expansion) are affine in $H$ and equal to $(1/2,11/32)$
and $(3/4,17/32)$ at the endpoints of $[3/8,1/2]$. Also
$q(j)-q(d)=H-3/8$ and $q(j)<q(p)$. At the tie the competing
expansion loses by $69/128$. From $(d,j,p)$ the next expansion
to $(0,-8H)$ has endpoint margins $(37/32,5/8)$ and $(47/32,1)$.
Its successor's reflected
score exceeds the second score by $105/32-13H/2\ge1/32$.
Thus $B=4H/(11/4)^{3/2}$.

The only remaining order is $(j,d,p)$ at $H=3/8$. Here is a short
rational calculation for this isolated case. Start with
\[
 (a,b,c)=\bigl((7/4,-11/4),(1/4,-5/4),(3/2,-3/2)\bigr).
\]
At each step put $p=a+b-c$, $d=3(a+b)/2-2c$. For $E$ record
$\min(q(a)-q(p),q(p)-q(d))$ and replace the triple by $(d,a,b)$.
For $R_2$ record $\min(q(p)-q(a),q(b)-q(p))$ and replace it by
$(a,p,b)$. At the last input record
$\min(q(p)-q(b),q(c)-q(p))$. These recursions give the following
lower bounds on the minima in successive blocks.
\[
\begin{array}{c|rrrrrr}
 &E^{13}&R_2&E^7&R_2&E^8&C\\ \hline
 &3/8&30&16&71&3267&37080
\end{array}
\]
Thus the indicated trial comparisons are strict after the tie. Including the expansions to $p,d$
before the tie gives $2+13+7+8=30$ expansions. The final area is $201326592$
and the projected width is $W=131708689413/134217728$. Hence
$A/W^3>1/5$ and $\Phi\le2W^2$ gives the claim.
\end{proof}

\section{Short intervals between contractions}\label{loc:returns}

Call a short interval a zero, single or double according as it
contains zero, one or two expansions. We use $0,1$ as subscripts
for the initial and terminal contraction inputs. We shall prove
that $B$ stays above the threshold
\[
                         b_* =51/2000=.0255
\]
once reached, for as long as the intervals are short and the height
is transported unchanged. In this range a zero may increase $Q$,
but then the next short interval compensates for the increase.

First suppose all reflection counts are bounded. Let $S$ be half the
sum of the three squared projected edge lengths. A reflection preserves
$S$. Contraction retaining length $L$ and expansion retaining length
$d$ satisfy, respectively,
\begin{equation}\label{loc:S}
 \Phi_0=4S_{\rm after}-5L^2/4,\qquad
 S_{\rm after}=4S_{\rm before}-9d^2/4 .
\end{equation}
Indeed, for projections $m-\ell,m+\ell,m+w$ one has
$S=3\ell^2+w^2$.
At the terminal contraction retaining length $l$, $\Phi_1=S+l^2$.

\subsection{What can precede the first expansion?}

\begin{lemma}\label{loc:origins}
The first expansion retains a nonzero projected length. Normalize
its input in rank order to projections $(0,1,t)$ and scores $(0,s,h)$.
Write $e$ and $-z$ for the projection and score of its output point.
Then
\begin{equation}\label{loc:firstE}
\begin{aligned}
 e&=3/2-2t,& z&=2h-3s/2-3t^2+3t-3/8,\\
 h&\ge s/2+P(t),& z&\ge|1/8+(t-1/2)^2-s/2|,
\end{aligned}
\end{equation}
where $P(t)=2t^2-2t+3/8$. The immediately preceding move satisfies
one of the following rows, with subscripts indicating insertion rank.
Put $F=(3+2t+3t^2)/4$.
\[
\begin{array}{c|l}
 C_1 & s+3h\le F,\quad 0<t<6/5\\
 C_2 & 2s\le h+1-t,\quad 3h\le4s+3t^2/4-2t+2,\quad -2<t<13/12\\
 R_1 & s+h\le F,\quad -1/7<t<1\\
 R_2 & s\le1-t,\quad -1/2\le t\le1
\end{array}
\]
In particular $t>-2$. For $t\ge1$ a preceding reflection requires
$t=1,s=0$.
\end{lemma}
\begin{proof}
For coincident retained projections normalize instead to $(0,0,1)$
and $(0,s,h)$. Then $s>0$ and expansion requires $h\ge s/2+2$.
By Lemma~\ref{loc:reverse}, $R_1,R_2$ require $s+h\le3/4$ or
$s\le0$. The three contraction ranks require, respectively,
$s+3h\le3/4$, the pair $2s\le h,\ 3h\le4s+3/4$, or $2h\le s+1$.
All are impossible. The reflection exclusion also applies immediately
before any later expansion.

For distinct retained projections the reflected score is
$(s/2-1/8-(t-1/2)^2-z)/2$, between $-z$ and zero, giving
\eqref{loc:firstE}. Lemma~\ref{loc:reverse} gives the score columns
of the table. Creation of rank three would require
$h\le s/2-1/8+(t-1/2)^2/2$, inconsistent with
\eqref{loc:firstE} and $h\ge s$. For $C_1$ use $3P(t)\le F$.
For $C_2$ eliminate $s$ to obtain
\[
 (61t^2/4-14t+1)/5\le h\le 4-4t+3t^2/4,\qquad
 23t^2/2+6t-19\le0 .
\]

For $R_2$ the previous triple has projections $(0,t,t-1)$ and
scores $(0,h,j)$ with $j=h-s+1-t\ge h$. Applying the two reflection
and three contraction tests there requires one of
\begin{equation}\label{loc:prev}
\begin{gathered}
 h+j\le P(t)+3/8,\qquad h\le t,\qquad h+3j\le P(t)+3/8,\\
 h\le 1-s,\qquad 2j\le h+1-t .
\end{gathered}
\end{equation}
For $t<-1/2$ we have $h\ge P(t)>1-t$, excluding all five.

For $R_1$, $P(t)\le F$ gives $5t^2-10t-3/2\le0$, so
$-1/7<t<15/7$. If $t\ge1$ the previous
triple has projections $(1,t,1+t)$ and scores $(s,h,j)$ with
$j=s+h+t$. Creation at rank one requires
$2h-s+t\le P(t)+3/8$ even for contraction, forcing $2t^2-t\le0$.
A reflection at rank two requires $h\le s+1-t$, giving coincident
points. Contraction at rank three requires $2j\le s+h+t$.
At rank two it gives $h\ge4s+5t-3t^2/4-2$, hence
$5s\le3t^2/2-9t/2+11/4<0$ on $[1,15/7]$.
\end{proof}

The next restriction depends on the whole string before the expansion.
In the initial contraction coordinates $\{-u,u,-v\}$ the new point
projects inside the retained edge precisely when $r<2$.

\begin{lemma}\label{loc:chord}
If $r<2$ and an expansion occurs, it immediately follows the
contraction, discards a projected endpoint and is immediately followed
by contraction.
\end{lemma}
The proof in Appendix~\ref{loc:details} follows the transported
chord in pairs of reflections. Each pair translates the chord and
increases the difference of its endpoint scores by the same positive
amount. The bounds from the opening contraction then exclude a
delayed expansion.

\subsection{One and two expansions}

The absolute bound below uses the backward calculation in
Lemma~\ref{term:reset}, whose inputs are the elementary comparisons
of Lemma~\ref{loc:reverse}.

\begin{proposition}\label{loc:short}
With bounded reflection counts, singles and doubles satisfy
\[
 \begin{array}{c|ccc}
 &\Phi_1/\Phi_0 & Q_1/Q_0 & B_1/B_0\\ \hline
 \text{single} & <1 & <1 & >1\\
 \text{double} & \le11/7 & \le11/14 & \ge 2(7/11)^{3/2}>1 .
 \end{array}
\]
In both cases $B_1>.026$ irrespective of $B_0$.
\end{proposition}
Let $d$ denote the retained length of the first
expansion. For a single, \eqref{loc:S} gives
\begin{equation}\label{loc:single}
 \Phi_0-\Phi_1=9d^2/4-5L^2/4-l^2 .
\end{equation}
In expansion units $d=1$, the old edge length $L$ belongs to
$\{1,|t|,|1-t|\}$. For a single, $l$ belongs to
$\{1,|e|,|1-e|\}$ and cannot equal the final width. If a reflection
immediately follows the first expansion then
\begin{equation}\label{loc:follow}
 -1/2\le e<5/4,\qquad L\le1 .
\end{equation}
The proof of \eqref{loc:follow} is in Appendix~\ref{loc:relative}.
These restrictions and Lemma~\ref{loc:chord} give the sign in
\eqref{loc:single}. For separated expansions the decisive point is
that the second retains the entire projected width. For a double with
adjacent expansions followed by a reflection we get $e>0$ and
$-1/2\le t\le3/10$. The proof, including both endpoint tests, is in
Appendix~\ref{loc:details}.

\subsection{Intervals with a long string}

In the regular-level argument the height $H$ in Lemma~\ref{loc:double}
is the same at the two ends of a long string. To use the calculation
again near the minimum we allow the terminal height to be $\beta$
times the initial height, $0<\beta\le1$. Projected lengths are still
transported in common units. In this case $A$ in $Q$ denotes physical
area, while $B$ uses the area in the local chart. If an interval
contains $n$ expansions and its total height factor is $\beta$
(the product over long strings), write $\rho=Q_1/Q_0$. Then
\begin{equation}\label{loc:ratio}
 \rho=2^{1-n}\Phi_1/\Phi_0,\qquad
 B_1/B_0=\beta\,2^{(1-n)/2}\rho^{-3/2}.
\end{equation}
In particular $\beta=1$ for bounded reflection counts.

\begin{lemma}\label{loc:loss}
A short interval contains at most one long string. With $R^*$ denoting
that string, the table gives bounds on the entire interval. The final
$C$ denotes the terminal contraction input.
\[
\begin{array}{l|c|l}
\text{interval or part containing }R^*&\rho\ \text{at most}&
\text{terminal information}\\ \hline
 CR^*C,\ u=0 &1/2& u_1=0\\
 CR^*C,\ r=2 &8/11&u_1=0\\
 CR^*EC &1/2&B_1>.07\\
 \text{single ending in }ER^*C &1/2& u_1=0,\ B_1\ge3\beta/32\\
 \text{double ending in }ER^*EC &1/2&B_1>.07\\
 \text{double ending in }ER^*C &4/11&u_1=0,\ B_1\ge3\beta/32
\end{array}
\]
In the first two rows $B_0\le1/16$ and $B_0\le2/11^{3/2}$,
respectively. In particular Proposition~\ref{loc:short} holds also
for long strings when $\beta=1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{loc:escape} any long string ending at expansion
in a short interval must be followed by just that expansion and
then contraction. This proves uniqueness. Work in units of the width
of the long string. If it follows $C$, Lemma~\ref{loc:double} gives
two possibilities. For $u=0$ we have $\Phi_0=4$ and initial
height $8B_0\le1/2$. For $r=2$ we have $\Phi_0=11/4$ and
initial height $11^{3/2}B_0/8\le1/4$. The latter excludes a terminal
expansion. A contraction terminating the string gives $\Phi_1=1$,
and the exceptional single expansion gives $\Phi_1=2$. This proves
the first three rows.

If the long string follows an expansion, its initial height is at
least $3/16$. This gives the two stated lower bounds $3\beta/32$.
That expansion has input projections $0,3/4,1$ and $S=13/16$.
If it is the first expansion then $L\le1$, so
$\Phi_0=4(13/16)-5L^2/4\ge2$. This gives the fourth and fifth rows.

If it is the second expansion, the first retained length $d$ belongs
to $\{1,3/4,1/4\}$. For $d=1/4$ the first expanded projection in
its own chord units is $-3$ or $4$. A following reflection is
excluded by \eqref{loc:follow}. For adjacent expansions the proof
of Proposition~\ref{loc:short} gives
$e>0$ and $t\ge-1/2$ when a reflection follows the second, excluding
both values. For $d\ge3/4$ the same projection lies in
$[-1/3,4/3]$, so $0\le t\le1$ and $L\le d$. Thus
\[
 \Phi_0=13/16+9d^2/4-5L^2/4\ge11/8 .
\]
Since $\Phi_1=1$ and area doubles, this proves the last row.
\end{proof}

\subsection{Zero intervals}

\begin{lemma}\label{loc:zero}
At the start of a zero interval $B_0\le1/8$.
If $B_0\ge .07$ then $B_1/B_0\ge(40/17)^{3/2}/2$ and $B_1>1/8$.
For $\beta=1$ and $B_0\ge b_*$ we have
$B_1/B_0\ge(932/569)^{3/2}/2>1$.
For every $\beta$, if $B_0\ge b_*$ or $u=0$, then $\rho<5/4$.
Under this same hypothesis, nondecrease of $Q$ requires
$11/4<r\le\sqrt{14}$ and
$r_1=r/2$.
\end{lemma}
\begin{proof}
The case of a long string follows from Lemma~\ref{loc:loss}. The
projected shape after contraction is $\{-u,u,-v/2\}$ up to translation
and reversal. If $u=0$, only the singleton can be worst at the next
contraction. Hence $u_1=0$, $\Phi_1/\Phi_0=1/4$ and the terminal
determinant gives $B_0\le1/8$.

Take $u=1$ otherwise. Apply Lemma~\ref{loc:reverse} first at entry,
giving $A_0\le r(r^2-1)/2$, and then at the next contraction.
Substitution of the surviving lengths gives
\begin{equation}\label{loc:zeroRows}
\begin{array}{c|c|c|c}
\text{next worst}&\text{range}&2\Phi_1-\Phi_0&A_0\ \text{at most}\\ \hline
 +1&r>1&1-2r&(r+2)(r+6)/4\\
 -1&1<r<2&1+2r&(2-r)(6-r)/4\\
 -r/2&r>2&7-r^2/2&r(r^2-4)/8
\end{array}
\end{equation}
Call the rows far, near and singleton. At $r=2$ only the far row
is possible. Divide the area bounds by $(7+r^2)^{3/2}$.
The entry cap increases and the near cap decreases. At $281/200$
both are below $.02546$, excluding the near row for $B_0\ge b_*$.
The increasing singleton cap is below $.02204$ at $11/4$, and is
always below $1/8$. Thus at $B_0\ge b_*$ that row gives
$\Phi_1/\Phi_0=(7+r^2/4)/(7+r^2)<569/932$.
The far row gives a ratio below $1/2$. These inequalities imply
the growth bound and the assertion about nondecrease.

At $B_0\ge.07$ the far row requires $3/2<r<8$ by the two caps,
so $(2r-1)/(7+r^2)>1/5$ and $\Phi_1/\Phi_0<2/5$. The singleton
row requires $r>24/5$, so the ratio is below $319/751<17/40$.
As $(7/200)(40/17)^{3/2}>1/8$, this proves the stronger increase.
It remains to exclude $B_0>1/8$ in the far row. The determinant
estimates alone leave a small range here. We show in
Appendix~\ref{loc:details} that the scores then force expansion
within two moves.
\end{proof}

\subsection{Compensation between successive intervals}

\begin{proposition}\label{loc:pair}
The condition $B\ge b_*$ or $u=0$ is preserved by short intervals.
Starting in this set, every sequence of at least two short intervals
has total $Q$ multiplier strictly below one. If a long string occurs,
the multiplier is at most $25/32$. If $u=0$ initially, the multiplier
of the first interval and of every prefix of length at least three
is at most $67/128$.
\end{proposition}
\begin{proof}
Invariance follows from Proposition~\ref{loc:short} and
Lemmas~\ref{loc:loss} and~\ref{loc:zero}, since a zero from $u=0$
again has $u_1=0$. It suffices first to prove the strict assertion
for pairs and triples with bounded reflection counts. A pair
containing a double has multiplier at most $(11/14)(5/4)<1$.
The only other pairs needing attention contain a nondecreasing
zero, necessarily in the singleton row of \eqref{loc:zeroRows}.
Use $u=1$ at the first contraction in the two cases starting with
such a zero.

\smallskip
\noindent\emph{Two zeros.}
If the first is nondecreasing, $r_1=r/2<2$ forces the far row
next, and $4\Phi_2-\Phi_0=7-r^2/2+2(1-r)<0$. Suppose instead the
second is nondecreasing. Then the first cannot start or end with
coincident retained projections. In its own units $u=1$, if the
first uses the singleton row then $r=2r_1>11/2$ and
$4\Phi_2-\Phi_0=21-3r^2/4<0$. If it uses the far row then
$r_1=(6+r)/|2-r|$ forces $4<r<7$, giving
$4\Phi_2-\Phi_0=(13r^2-100r+36)/16<0$.

\smallskip
\noindent\emph{Zero then single.}
The expansion input is congruent in projection to $\{-1,1,-r/4\}$.
Lemma~\ref{loc:chord} excludes retention of the full chord. Thus
$d\le1+r/4<2$ and the normalized expansion parameter $t$ lies
outside $[0,1]$. Negative $t$ would give $e>3/2$, impossible for a
single. So $t>1$, and no reflection immediately precedes or follows
the expansion by Lemma~\ref{loc:origins} and \eqref{loc:follow}.
The $C_1$ origin would give $2/d=t-1<1/5$, leaving $C_2$. Hence
$t=2/d<13/12$, $d>24/13$, $r>44/13$ and $-2/3<e<-1/2$.
By \eqref{loc:single} with $l=|e|d$,
\[
 \Phi_1-\Phi_2>(9/4-4/9)(24/13)^2-5
 =15/13>7/2-r^2/4=(2\Phi_1-\Phi_0)/2 .
\]

\smallskip
\noindent\emph{Single then zero.}
Normalize the intermediate projections to $0,a,1$ with zero worst.
For a nondecreasing zero $11/4<(1+a)/(1-a)\le\sqrt{14}$, hence
$1/3<a<29/50$. We need the gain in \eqref{loc:single} with
$l=1-a$ to exceed
$2\Phi_2-\Phi_1=7(1-a)^2/4-(1+a)^2/8$.
For $d=1$ the expanded point is interior, $L\le1$, and the gain
is at least $1-(1-a)^2$, sufficient since $a>1/3$.

Otherwise $d=a$ or $1-a$, both below $2/3$. The expanded point
is exterior. The possibility $e>1$ would require $e=1/d>3/2$.
Thus $e=-(1-d)/d<-1/2$ and $t=1/4+1/(2d)>1$. As before no
reflection adjoins the expansion. Hence $l=1-d$ so $d=a$ and
$t>11/10$. Only $C_1$ is possible, with $t<6/5$. This gives
$a>10/19$ and $L=1/2-3a/4\le1/8$. The gain exceeds
$9/16-5/256-1/4$, whereas the loss is below $7/16-9/32$.

\smallskip
\noindent\emph{Triples.}
If either outer interval decreases $Q$, pair the other two.
Otherwise the first leaves $r_1=r/2<2$. The middle cannot be a
double by Lemma~\ref{loc:chord}. A middle zero uses the far row,
leaving $r_2>7$. A middle single leaves $r_2=1+2/|e|>4$ by the
zero-then-single calculation. Both exclude the last nondecrease.

If a pair or triple contains a long string, Lemma~\ref{loc:loss}
gives the bound $(1/2)(5/4)^2=25/32$ unless the string occurs
in a zero from $r=2$. This zero has multiplier $8/11$ and leaves
$u_1=0$, so neither immediate neighbor can be nondecreasing.
When it is at an end of a triple, pair the other two if they
contain no long string. With a second long string use
$(8/11)^2(5/4)<25/32$. Partitioning into pairs and triples proves
the result for all lengths.

Finally take $u=0$. Zeros and long strings give at most $1/2$.
For a bounded active interval $L=0$, and in first expansion units
$\Phi_0=4$, $t=0$ or $1$. A single requires $t=1$, $l=1/2$ and
$\Phi_1=2$. Adjacent expansions require $t=0$ and $e=3/2$.
The second expansion then inserts at $1/4$, so $\Phi_1\le7/2$.
Separated expansions require $t=1$, $e=-1/2$,
giving $\Phi_1\le7(3/2)^2/4+(1/2)^2=67/16$. After area doubling
the multiplier is at most $67/128$. A suffix of length at least
two only decreases it.
\end{proof}

\section{Two bounds on diameter}\label{sec:growth}

Two estimates are needed before we can bound the length of a group.
When $\Gamma$ is small, each contraction costs a factor a little
smaller than $1/\sqrt2$ in diameter, on average. In the other
direction, an expansion costs at most $\sqrt2$ on average at the
standard pair. The strict separation will be used only once.

\subsection{A collinear limit}

\begin{lemma}\label{lem:scalar}
In a limiting list from Section~\ref{sec:regular} with $\Gamma=0$ at
the first input, no expansion can follow that contraction. Across
$n\ge1$ zero intervals the horizontal width changes by a factor at most
$(319/67)(.707)^{n-1}$.
\end{lemma}
\begin{proof}
The limiting points lie on a nonvertical line, so completing the
square makes the comparisons those of $x^2$ on the line. The first
contraction brackets zero. Indeed if the survivors are $0<A\le B$,
a negative worst $-C$, $C\ge B$, gives the inside point
$(A+B)/4-C/2\le0$. For a positive worst $C\ge B$, its reflection
$A+B-C$ must be at most $-B$, since a value at least $B$ would
give zero width. The outside point is then nonpositive.

After reversal if necessary write the bracket as $-N,p,P$ with
$N\ge0$, $0\le p\le P$. If $-N$ goes, $p+P+N$ cannot improve on
the best. If $P$ goes, the reflection $p-P-N$ can weakly beat the
best only when $P=p\ge N$. Its expansion then has magnitude
$(p+3N)/2>N$. Thus even the weak tests forbid expansion.

Set $a=P-p$, $z=p+N$, $t=|p-N|$. A reflection requires
$p\ge a+N$ and yields $-p,N,a+N$ after reversal. This preserves
$(a,z,t)$. Two consecutive reflections require also $N\ge a+p$,
hence $a=0$, $p=N$. At the far end of a long string the doubled
column and the singleton have equal scores by Lemma~\ref{loc:double}
at zero height. Width fixes their common absolute abscissa, so this
case also preserves the three quantities.

For a contraction discarding $P$ one has $t\le a$ by ordering and the
reflection test. The output has one negative magnitude $\max(p,N)$
and positive pair $\min(p,N)$, $\min(p,N)+(2a-z)/4$, up to reversal.
When $-N$ goes, $t\ge a$ and the new magnitude is $N/2-(p+P)/4$.
These formulas include ties and zeros by retaining the assigned sign.
At $t=a$ use the row for the site actually discarded.
In particular bracketing persists. Set
\[
 \begin{pmatrix}X\\Y\\Z\end{pmatrix}
 =\begin{pmatrix}211&226&-250\\205&1&318\\200&186&-119\end{pmatrix}
 \begin{pmatrix}a\\z\\t\end{pmatrix},
 \qquad V=\max(X,Y,Z).
\]
Then $67(a+z)\le V\le319(a+z)$.
The table proves $1000V'\le707V$. In each row the last column
is the least component of $707D-1000(X',Y',Z')$ over the listed
generators of the cone, including the conditions $0\le t\le z$,
$a\ge0$. Three digits denote a vector in $(a,z,t)$.
\[
\begin{array}{@{}cclllr@{}}
\toprule
 &\text{case}&4(a',z',t')&D&\text{generators}&\min\\ \midrule
 t\le a&2a\ge z&(2a-z,4z,4t)&X,Y,X&100,120,121,111&218\\
 &2a\le z&(z-2a,2a+3z,4t+z-2a)&X,Z,X&010,120,121&2\\
 t\ge a&4t\le a+2z&(4a,2z-a,a+2z-4t)&Y,X,(Y+Z)/2&010,021,232&240\\
 &4t\ge a+2z&(4a,2z-a,4t-a-2z)&Y,Y,Y&011,111,021,232&240\\
\bottomrule
\end{array}
\]
The initial contraction cannot increase width. The remaining $n-1$
give the assertion.
\end{proof}

Appendix~\ref{app:scalar} sharpens the scalar estimate when a single
best site survives.

\begin{corollary}\label{lem:floor}
On the chosen tails $\Gamma$ is bounded below by an absolute positive
constant at active inputs. For any fixed $.707<\theta<1/\sqrt2$ there
are $\epsilon>0$ below that lower bound and $C_0$ such that
\begin{equation}\label{lem:thin}
                         d_n\le C_0\theta^n d_0
\end{equation}
if $\Gamma_i<\epsilon$ at inputs $0,\ldots,n-1$. The last diameter
is measured at input $n$, where no smallness condition is imposed.
\end{corollary}
\begin{proof}
Otherwise extract up to the first expansion from active inputs with
$\Gamma\to0$, contradicting Lemma~\ref{lem:scalar}. Next choose $J$
with $(319/67)(.707)^{J-1}<\theta^J$. If no small threshold gave
the factor $\theta^J$ on every such block, take thresholds tending to
zero and extract $J$ intervals. Their limiting widths are the limits
of the relative diameters by tangency, contradicting the strict
choice of $J$. Concatenate full blocks and use the width and metric
bounds on the remaining fewer than $J$ intervals.
\end{proof}

\subsection{Expansions and intervening reflections}

The quantity $S$ below is $3/2$ times the sum of squared distances
to the centroid, the moment of inertia used in \cite{Gugat}.
Including the spread will let the same expansion factor control
the length estimate and the area change.

\begin{lemma}\label{lem:energy}
Let $S$ be half the sum of the three squared side lengths and set
$\Psi=S+7h/5$. An expansion followed by any number of reflections
satisfies $\Psi_{\rm end}\le\chi\Psi_{\rm start}$ on the chosen tails.
Diameters and energies use the metric at each endpoint.
In the model the upper bound is $2\Psi_{\rm start}-S_{\rm start}/100$,
using horizontal lengths. Across a whole interval with $N$ expansions,
\[
                         d_1\le C_1\chi^{N/2}d_0 .
\]
\end{lemma}
\begin{proof}
Use vectors $u=(b-a)/2$ and $v=c-m$ in the metric of the expansion
input. Here $S=3|u|^2+|v|^2$. Expansion replaces $v$ by $-\chi v$.
Taylor expansion, keeping the actual linear terms in the scores, gives
for the immediate output
\begin{align*}
 \chi\Psi-\Psi'={}&(2.3\chi-3.7)|u|^2+
 (1.7\chi-.3\chi^2)|v|^2+.7(\chi-1)s+o(d^2).
\end{align*}
In particular the term in $h$ cancels exactly. This leaves a positive
margin in both squared lengths. Reflections preserve $S$ up to the
single $o(d^2)$ change of metric at the end.

If their count diverges, the final spread is at most the spread just
after expansion plus $o(d^2)$. Indeed Lemma~\ref{loc:double} gives
the doubled-column height as final spread, and the scores on the
initial doubled column differ by this height. If $h/d^2\to\infty$
then also $h'/d^2\to\infty$ by the display and $s\le h$.
By Lemma~\ref{lem:chart} at most one reflection follows, necessarily
$R_2$, which cannot raise the spread. In the remaining case we have
a bounded word and bounded scaled spread. Apply the model estimate
proved in Appendix~\ref{app:energy}. Its strict margin gives the
claimed bound for all sufficiently large $j$ by subsequences.

At the opening contraction $h=O(d_0^2)$. This remains true up to the
first expansion or the next input, by Taylor's formula for boundedly
many moves and Lemma~\ref{lem:chart} for longer strings. Iterating
the estimate for $\Psi$ and using $d^2\asymp S$ proves the last claim.
\end{proof}
\section{Counting contractions up to a prescribed input}\label{sec:stop}

All areas here are positive in the limiting charts. Long strings
preserve horizontal differences up to reversal and preserve area.
No radius change is allowed in this section. Put $\eta=1.237$.

\begin{lemma}\label{lem:stop}
Consider $n\ge1$ consecutive zero intervals with $B_i\le b_*$ at
$0\le i<n$. At the designated end $n$ there is no condition. Then
\[
                      n\le 8.54+\frac{\log(b_*/I_0)}{\log\eta}.
\]
\end{lemma}

The point is that $I$ can decrease on an individual interval.
We divide the list into blocks whose gain covers their length,
except for a last piece of at most eleven intervals. A last piece
of length nine or more forces a better bound on its \emph{initial}
area. We shall need this saving even when the stopping input is fixed
before passage to the limit.

\subsection{Slow intervals}
For clarity we give names to the three possible changes of lengths.
The projections after contraction, up to a common reversal, are
$-u,u,-v/2$. According as the next discard on this transported
triangle is $u,-u,-v/2$, the new $(u,v)$ is
\begin{equation}\label{eq:maps}
 F=\tfrac14(|2u-v|,6u+v),\quad
 L=\tfrac14(2u+v,6u-v)\ (r<2),\quad
 T=(u,v/2)\ (r>2).
\end{equation}
Here $r=v/u$. At $r=2$ only $F$ is possible, at $u=0$ only $T$.
Each step halves area. Call $L$ slow. In units $u=1$ its two
input determinants (Lemma~\ref{loc:reverse}) give
\begin{equation}\label{eq:caps}
 A\le\min(U_1,U_2),\quad U_1=r(r^2-1)/2,\quad U_2=(2-r)(6-r)/4 .
\end{equation}

\begin{lemma}\label{lem:slow}
Two successive slow intervals require
$A\ge D(r)=r(6-r)(2-r)/24$ and $r>1.15$ at the first input
in units $u=1$. Three require $I<.0151$ there. Nine are impossible.
\end{lemma}
\begin{proof}
Subtract the retained chord from the vertical coordinate, so the
score is $x^2/2-\xi x$ plus residual height, up to a constant. In this
proof $\xi$ is a center, and $-\sigma$ is the residual height at $-r/2$.
Before contraction the better of the two candidates was at $-r$
with residual $-2\sigma$, the other at $r$ with residual $2\sigma$.
Both scored at least the retained maximum. Thus
\[
 a=\xi-2\sigma/r\le0,\qquad r^2/2+ra\ge1/2+|\xi|.
\]
In particular the singleton scores at most $r^2/8$.
If $\xi<0$, the far endpoint $1$ is worst. Its reflection exceeds
the singleton and the other endpoint by
$2+r+2\xi\ge3+r-r^2$ and
$3/2+r+r^2/8+\xi+ra/2\ge2+r-3r^2/8$, both positive.
This forces $F$. Hence for $L$ we have $A=2\sigma$ and
\begin{equation}\label{eq:slowband}
 0\le \xi\le\min\{2\sigma/r,(r^2-1)/2,U_2/r\}\le1/2,\quad
 (r-1)\xi\ge2\sigma-(r^2-1)/2,\quad \sigma\le5/8 .
\end{equation}

Set $\Delta=1-r/2$, $m=\Delta/2$ and $u'=(2+r)/4$.
If $\sigma<r(2-r)/4$ the near point must contract immediately in a slow
interval. Its reflection exceeds the singleton by $2-r-2\xi>0$ and
the far endpoint by $(2-r)(6-r)/8-\Delta \xi-\sigma>(2-r)^2/8$.
A far discard at a tie cannot give $L$. The new retained chord joins
$-r/2$ to $1$. Its score center is $\xi-\sigma/(1+r/2)\le2A/[r(2+r)]$,
and its midpoint is $m$. For another slow step the center must be
within $A/(2u'^2r')$ of $m$ by \eqref{eq:slowband}, where
$r'=g(r)=(6-r)/(2+r)$. Adding gives $m\le6A/[r(6-r)]$.
This gives $D$ and the case $\sigma\ge r(2-r)/4$ gives it directly.
Comparing with $U_1$ gives $11r^2+8r-24\ge0$.

We next determine the possible delay. If the near point reflects,
it goes to $2-r/2$ at height $-\sigma$. It cannot go again. Discarding
the singleton next would test $3$ at height zero, of score
$9/2-3\xi\ge3$, above both survivors, and would contract at the
transported far endpoint. The old far endpoint must therefore go
and reflect, since it currently represents the singleton.
This inserts $1-r$ at height $-2\sigma$, translating the whole triple
by $(\Delta,-\sigma)$. In the original frame the new center is $\xi-\Delta$.
As long as the translated center is nonnegative the same alternatives
apply, since the singleton score only decreases in that frame.
At the first negative center $\xi'=\xi-k\Delta$ we have $-\Delta\le \xi'<0$.
The far endpoint then contracts. Indeed, the two excesses are
$2+r+2\xi'>0$ and
$3/2+r+r^2/8+(1+r/2)\xi'-\sigma\ge 1/2+r+3r^2/8-\sigma>0$.
A near contraction after $k$ pairs needs $k\Delta\le \xi$, and
$\xi/\Delta<2$ by $(r^2-1)/(2-r)$ up to $6/5$ and $(6-r)/(2r)$
thereafter. Thus $k=0$ or $1$.

If another slow step follows, this near contraction must be outside.
Indeed the near site is above the new retained chord, and inside
contraction would give the wrong residual sign. Reorienting and
rescaling gives
\[
 \sigma_1=\sigma/(2u'^3),\qquad \xi_1=(m+k\Delta-\xi+\sigma/(1+r/2))/u'.
\]
Always $\xi\le m+\sigma/(1+r/2)$. For $k=0$ use $\xi_1\ge0$ and for $k=1$
compare the old far endpoint to the singleton after the first
reflection. Hence for $k=1$, $\xi_1\ge2(2-r)/(2+r)$.

If $k=0$, reflection at the near point scores at least the far value,
so $\sigma+\Delta \xi\le U_2/2$. Combining with \eqref{eq:slowband} gives
\[
 \sigma\le(r-1)(2-r)(r+8)/8,\qquad
 I\le (r-1)(2-r)(r+8)/(4(r+2)^3)<.0151 .
\]
With $x=r-1$, the last inequality reduces to positivity of
$16308-73692x+85436x^2+10604x^3$ by the quadratic discriminant.
For $k=1$ and three successive slow steps, the second input gives
\[
 \xi_1\le\frac{3r-2}{4(2+r)}+\frac{2(2+r)\sigma_1}{10+r},\qquad
 \sigma_1\le\frac{4(2-r)(6-r)}{(2+r)^3}.
\]
Its lower bound requires $-11r^3-146r^2+252r-24\le0$.
This polynomial decreases from $r=1$ and is positive at $1.4535$,
so $r>1.4535$ and $I\le U_2/(2+r)^3<.0151$.

Finally nine slow steps imply $A\ge J(r)$ by applying $D$ after
seven iterations of $L$, with
\[
 J(r)=\frac{2^7(5622+863r)(16422+4759r)(1726+1011r)}{24\,4^{21}} .
\]
The three factors are $4^7$ times $v_7,6u_7-v_7,2u_7-v_7$.
Both $J$ and $U_1/J$ increase, the latter by logarithmic
differentiation. Since $J>U_1$ at $1.36$ and $J>U_2$ at $1.4535$,
we have $1.36<r<1.4535$, so $k=0$. The preceding upper bound on $\sigma$
is increasing here. Up to $1.38$ it is below $.27625$, whereas
$J/2>.29252$. Above $1.38$ the bounds are $.29287$ and $.29640$.
Both contradict $\sigma\ge J/2$.
\end{proof}

\subsection{Blocks ending before the stop}
\begin{proof}[Proof of Lemma~\ref{lem:stop}]
When $r\ge2$ and $w$ is the outgoing ratio, either row gives
\[
                 I'/I=4[(w+1)/(w+2)]^3\ge32/27
\]
with the limiting convention at infinity. When $r<2$ take the
initial $j$ slow steps, then $F$ and one more step. Throughout,
if a step is unavailable, stop the block there. The $F$ step sends
the ratio above $7$, where $F$ gives a larger $P$ than $T$ by
$(v-6u)/4$. Hence the final $P$ is at most
$(22,1)L^j(u,v)^{\mathsf T}/16$ using the matrix of $L$.
For $j=0,1,2$ the bounds are
\[
 (22u+v)/16,\qquad(50u+21v)/64,\qquad(226u+29v)/256 .
\]
By area halving the gains in $I$ exceed $2.27,2.47$ in the first
two cases. In the third the gain is at least
$[256(2+r)/(226+29r)]^3/16$, exceeding $\eta^4$ for $r\ge1.54$.

In the remaining cases let $t$ be the ratio at the start of the
last two slow steps. We have $1.15<t\le1.54$ by Lemma~\ref{lem:slow}
and $g(1.15)<1.54$ if $j\ge3$. Reset $u=1$ there. Thus
$A\ge D(t)\ge D(1.54)>.13164$. After $L,L,F$ we have
$(u_3,v_3)=(14-5t,66+13t)/64$. There are two possibilities.
\begin{itemize}
\item After $F$ we get $(u_4,v_4)=(38+23t,150-17t)/256$.
Hence $1.68<r_4<2.025$ and $B_4>.01077$ using separate endpoint
maxima in $\Phi_4$. A slow step would require
\[
 A\le4u_4(2u_4-v_4)(6u_4-v_4)
 =4(38+23t)(63t-74)(78+155t)/256^3<.12762
\]
by $U_2$. Row $T$ would require
$B_4\le r_4(r_4^2-4)/[8(7+r_4^2)^{3/2}]<.001$
by Lemma~\ref{loc:reverse} at its output. So the next step must
be $F$. Its multiplier for $B$ is
$\sqrt2[1-(2r_4-1)/(7+r_4^2)]^{-3/2}>2.1$, and $r_5>23$.
Either row at $r^2\ge14$ gives another factor at least $\sqrt2$.
Thus $B>b_*$ within $j+4$ steps. For $j=8$, applying $g^6$ to
$[1,2]$ yields $1.324<t<1.442$. Using $D(1.442)$ and the separate maxima of $u_4,v_4$ gives
$B_4>.01362$, so $j+3$ steps suffice.
\item After $T$ we get $u_4=(14-5t)/64$, $v_4=(66+13t)/128$.
Here $r_4>4.90$ and $B_4>.0192$, so again $j+3$ steps suffice.
\end{itemize}
In particular these exceptional cases end the list in at most
eleven steps. If we start instead at $r\ge2$ and the one-step
gain is below $\eta$, the output ratio is below $1.09$. It cannot
begin two slow steps. Append the block for $j=0$ or $1$ above.
The factors $(32/27)2.27$ and $(32/27)2.47$ exceed $\eta^3$ and
$\eta^4$ respectively.

Take the resulting blocks only when they finish strictly before
the prescribed end and cover their length by the stated gain.
After $p$ such steps, $I_p\ge\eta^p I_0$ and $I_p\le b_*$.
There are at most eleven steps left. If at least nine remain,
the last block began with at least three slow steps, so
$I_p<.0151$ by Lemma~\ref{lem:slow}. Hence
\[
 n-\log(b_*/I_0)/\log\eta
 \le\max\{8,11+\log(151/255)/\log\eta\}<8.54 .
\]
\end{proof}

\begin{lemma}\label{lem:high}
On any suffix of short intervals beginning at $B\ge b_*$,
the number of contractions minus expansions is at most four.
\end{lemma}
\begin{proof}
Let $z,j$ count zeros and doubles. If $z-j\ge5$, the prefix
before the penultimate zero has surplus at least three.
By Proposition~\ref{loc:pair} it decreases $Q$ and it cuts area
by at least a factor eight. Since $B=A^{-1/2}Q^{-3/2}$, the
penultimate zero starts above $2^{3/2}b_*>.07$ and ends above
$1/8$ by Lemma~\ref{loc:zero}. Subsequent singles and doubles
increase $B$, precluding the last zero.
\end{proof}

\section{The last expansions}\label{term:sec}

Consider a finite interval from one contraction input to the next, in a
single positive-area chart with score \(q=y+x^2/2\) and inherited comparisons.
The interval includes its opening contraction and excludes the closing one.
Write \(N\) for its number of expansions and \(B_1,I_1\) for the closing
values. If \(N>0\), discard the trailing reflections and let \(m\) be the
length of the final run of expansions. Set
\[
 b(n)=
 \begin{cases}
 .07 & n=3,\\
 \max\{b_*,2^{-(n-2)/2}/8\} & n\ge4.
 \end{cases}
\]

Here is the count that motivates the constants. The opening costs
$1-N$ in contractions minus expansions. The initial zeros contribute
at most $8.54+\log(b_*/I_1)/\log 1.237$ when $B_1<b_*$.
After the first recovery there are at most four net contractions.
Adding the three allowances explains $13.54$. We must prove a
strictly negative sum, even in the case of equal counts.

\begin{proposition}\label{term:prop}
If \(N\ge3\) and \(B_1\le b(N)\), then \(N\ge m\ge12\) and
\begin{equation}\label{term:budget}
 13.54-N+\frac{\log(b_*/I_1)}{\log 1.237}<-.00726 .
\end{equation}
\end{proposition}

The two conclusions come from different comparisons. Reversing a few
steps from the last expansion rules out a short final run. For a long
run we need the size of the triangle when expansion stops. The last
accepted expansion bounds its width. The first decision after the run gives a second estimate when many expansions preceded it.

\subsection{Reversing the last expansion}

\begin{lemma}\label{term:reset}
If \(N=1\) or \(2\), then \(B_1>.026\).
\end{lemma}

\begin{lemma}\label{term:tail}
If \(N\ge3\) and \(B_1\le b(N)\), then \(m\ge12\).
\end{lemma}

\begin{proof}[Proof of Lemmas \ref{term:reset} and \ref{term:tail}]
Immediately after the last expansion, put the abscissas in increasing
order at \(0,t,1\), allowing \(0\le t\le1\). In score order the scores
are \(0,s,h\), where \(0\le s\le h\), and the abscissas up to reversal are
\((0,t,1),(0,1,t),(t,1,0)\). With \(q_L,q_M,q_R\) in projection order, put
\[
 \Delta=q_M-(1-t)q_L-tq_R+t(1-t)/2 .
\]
Thus \(|\Delta|=2A>0\). The closing contraction has retained projected
length \(g=t\) or \(1-t\), since reflections preserve the projected
distances and the worst site is exterior. We have
\(\Phi=1-g+2g^2\). If \(B_1\le b\), Lemma~\ref{loc:reverse} gives
\begin{equation}\label{term:gap}
 0<|\Delta|\le
 \min\{2b(1-g+2g^2)^{3/2},(1-g)(2-g)/2\}.
\end{equation}
For the first lemma take \(b=.026\). For the second, a suffix containing
\(n\) expansions permits \(b=b(\max\{3,n\})\), by monotonicity.

Each earlier site has abscissa affine in \(t\), and score affine in
\(s,h\) plus a quadratic in \(t\). By combining two inequalities
we can often bound one sign of \(\Delta\) from below by a cubic.
Appendix~\ref{term:cert} gives the full elimination and branching rules.
The rational interval tests close all 56 leaves in the first case.
In the second they close 235 leaves and leave only the prescribed
suffix \(E^{12}\). Each test uses weak inequalities, including at
projection coincidences.
\end{proof}

\subsection{The entrance to a run}

\begin{lemma}\label{term:cost}
In a finite interval as above, \(m\ge12\) alone implies
\eqref{term:budget}.
\end{lemma}

We prove this lemma in stages. Write the end of the interval as
\[
 (ER_2)^k E^m R^\ell ,
\]
where \(R^\ell\) denotes arbitrary accepted reflections and \(k\) is
maximal for the given \(m\). Let \(j=1\) if the step immediately before
these \(k\) pairs was an expansion, and \(j=0\) otherwise. In particular
\(j=0\) if \(k=0\), and
\begin{equation}\label{term:disjoint}
 N\ge m+k+j .
\end{equation}

At the input to \(E^m\), write the ordered abscissas as \(0,L,t\) and
scores as \(0,s,h\), with \(L\ge0\). Put \(D=2h-2ts+t(1-t)\) when
\(L=1\). Thus \(|D|=4A\) in those units. Reversing one pair \(ER_2\) keeps the length of the projected
chord and, in units \(L=1\), gives
\begin{equation}\label{term:pair}
 t'=\tfrac34-\tfrac12t,\qquad s'=1-t-s,\qquad D'=D/2 .
\end{equation}
Indeed, with current sites \(a,b,c\) and \(U=b-a\), the triple before
the reflection was \(a,c,c-U\). Before the expansion it was
\(c,c-U,a+3(c-a-U/2)/2\). Reorienting the chord gives
\eqref{term:pair} by substitution. For general \(L\) the first two
formulas are \(t'=3L/4-t/2,\ s'=L^2-Lt-s\).

Write \(0,L,T\) and \(0,S,J\) for the oldest triple, obtained after
\(k\) reversals. Here are the bounds on the step that formed it.
For \(L=1\) put \(F_T=(3+2T+3T^2)/4\), and let \(C_i\) in this table
refer to insertion rank \(i\).
\begin{equation}\label{term:origin}
\begin{array}{c|l}
 \text{step}&\text{necessary bounds}\\ \hline
 C_1 & S+3J\le F_T\\
 C_2 & 3J\le4S+2-2T+3T^2/4,\quad 2S\le J+1-T\\
 R_1 & S+J\le F_T\\
 R_2 & S\le1-T,\quad J\le\max\{T^2-T+3/8,T,1,1-T\}\\
 E & J\le3S+3(1+T^2)/8-T/4
\end{array}
\end{equation}
The contraction and first reflection bounds follow from
Lemma~\ref{loc:reverse} as in Lemma~\ref{loc:origins}. In particular \(C_2\) gives
\(J\le4-4T+3T^2/4\). A contraction inserting third immediately before
an expansion is impossible, as proved in Appendix~\ref{term:cert}.
For \(R_2\) the previous triple has abscissas \(0,T,T-1\) and scores
\(0,J,\widehat J\) with \(\widehat J=J-S+1-T\ge J\).
By maximality its preceding step was \(R_1,R_2,C_1,C_2\) or \(C_3\).
The same inverse tests give, respectively,
\[
 \begin{gathered}
 J+\widehat J\le 2T^2-2T+3/4,\qquad J\le T,\qquad
 J+3\widehat J\le2T^2-2T+3/4,\\
 J\le1-S,\qquad 2\widehat J\le J+1-T .
 \end{gathered}
\]
Finally the reflection competing with a preceding \(E\) has score
\((S+J)/4-3(1+T^2)/32+T/16\le S\).

The bounds are homogeneous if constants and linear terms in \(T\) are
multiplied by \(L^2\) and \(L\), respectively. There is no division
by \(L\) in the inverse tests. If \(L=0\), then \(t\ne0\) and the first
expansion gives \(h\ge s/2+2t^2\). For \(k=0\) the table gives
\(h\le t^2\), impossible. For \(k>0\) the pair formulas force
\(s=S=0\) and \(T=(-1/2)^kt\). Two sites with equal score and the same
abscissa coincide, also impossible. Henceforth take \(L=1\).

Set \(e=3/2-2t\) and let \(-z\) be the score of the first expanded site.
Then \(D=z+es+e(e-1)/2\). The first expansion beating its reflection,
and the next reflection beating the best, give
\begin{equation}\label{term:launch}
 D\ge(1-2t)s+3(t-1/2)^2,\qquad s\ge2t-1/2 .
\end{equation}
Here and below, comparisons are weak. The twelfth expansion beating
its reflection gives a much narrower restriction when \(D\) is small,
\begin{equation}\label{term:twelfth}
 \begin{split}
 D&\ge U(e)+(e-\xi)s,\qquad \xi=292244/242509,\\
 U(e)&=\frac{(242509e-292244)(1599473e-1909668)}{993316864}.
 \end{split}
\end{equation}
To reproduce the calculation use the triple just after the first
expansion in chronological order, with projections \(1,0,e\). Record
the first and third affine weights in units of \(1/65536\). Starting
with \((65536,0),(0,0),(0,65536)\), replace \((c,b,a)\) ten
times by \((b,a,3(a+b)/2-2c)\). We are now just before the twelfth
expansion. The reflection \(a+b-c\) and expansion \(3(a+b)/2-2c\)
have weight pairs
\[
 (-25846016,21711424),\qquad (-35197824,29471712).
\]
For weights \((i,j')\) after division by \(65536\), the score is
\(is-j'z+[(i+j'e)^2-i-j'e^2]/2\). Comparison gives \eqref{term:twelfth}.

\subsection{Bounds at the entrance}

First take \(k\le3\). Put \(V=1+|t|\). For \(k=0\),
\eqref{term:origin} gives \(h\le4V^2\), so
\[
 D-(e-\xi)s=2h-(3/2-\xi)s+t(1-t)\le8.25V^2 .
\]
For \(1\le k\le3\), \(s\le1-t\) and \eqref{term:launch} give \(t\le1/2\).
The pair formulas give \(|T|\le V,\ S\le2V\), so \(J\le9V^2\).
Consequently
\[
 D=2^k\{2(J-TS)+T(1-T)\}\le178V^2,\qquad
 D-(e-\xi)s\le179V^2.
\]
By \eqref{term:twelfth}, \(-.55<t<.75\). Indeed,
\(U(3/2-2t)/V^2\) exceeds \(318\) and \(183\) at the respective
endpoints and increases outwards, as seen from its two linear factors.

This gives \(s\le7,\ D\le56\) in all four cases. For \(k=0\)
use \(s\le h\le6.43\) from \eqref{term:origin}. For \(k=1\)
we have \(.5\le T\le1.025,\ S\le1.55\), so \(J\le5.5\).
For \(k=2,3\) we have \(.2375\le T\le.63125,\ S\le.7625\),
so \(J\le3.2\). For later use, the following implications of
\eqref{term:twelfth} hold for \(0\le s\le7\).
\[
\begin{array}{c|cc}
 D\ \text{at most}& e\ \text{between}&t\ \text{between}\\ \hline
 56& .8,\ 1.6&-.05,\ .35\\
 8.25&1.02,\ 1.38&.06,\ .24\\
 1&1.12,\ 1.28&.11,\ .19
\end{array}
\]
For a pair \(l,r\) in the middle column, evaluate
\(U(l)+7(l-\xi)\) and \(U(r)\). Both exceed the entry on the left,
and the two quadratics increase outwards.

In the first strip, \(k=0\) implies \(h\le4.21,\ D<9.1\).
Since \(U(1.5)>9.1\), this forces \(t>0\), whence \(h\le4\),
\(D\le8.25\) and \(s\le2.5\) by \eqref{term:origin}.
For \(1\le k\le3\) we have \(s\le1.05\). At \(k=1\),
\(.575\le T\le.775,\ S\le1.05\). The \(E\) row gives
\(J-TS\le(3-.575)1.05+.75\), and the other rows give \(J<2\).
Thus \(D<14\). At \(k=2,3\), \(.3625\le T\le.56875,\ S\le.6375\),
hence \(J\le2.67\), giving \(D<22.5,45\), respectively.

Finally, for \(D\le1\), we have \(2(1-t)s\le D\), so \(s\le.62\).
The first comparison in \eqref{term:launch} and the second expansion
beating its reflection give
\[
 \begin{split}
 D&\ge(e-.5)s+A_e,\qquad A_e=3(2e-1)^2/16,\\
 D&\ge-(2-e)s+B_e,\qquad B_e=4-4.5e+1.25e^2 .
 \end{split}
\]
For the second inequality use \(z+2s\ge4-4e+3e^2/4\).
On \([1.12,1.22]\) elimination of \(s\) gives
\(D\ge[(2-e)A_e+(e-.5)B_e]/1.5>.38\). This cubic is concave
with endpoint values \(.387376,.380016\). For \(e\ge1.22\)
use \(A_e\ge.3888\).

Now take \(k\ge4\). Again \(t\le1/2,\ 0\le s\le1-t\).
Let \(s_i,t_i\) denote the successive reversals in \eqref{term:pair}.
Since \(s_1+s_4=1-t_3+t_2-t_1=1/2+7(t-1/2)/8\), we have
\(t\ge-1/14\). Thus
\[
 13/28\le T=1/2+(-1/2)^k(t-1/2)\le29/56,\qquad
 0\le S\le1-t_{k-1}\le15/28 .
\]
Write \(d_* = J-TS+T(1-T)/2=D/2^{k+1}\).
Since \(J\ge S\), we have \(d_*>.12\). Substitution of
\eqref{term:origin} bounds \(d_*\) above by
\(.54,1.01,1.34,1.125,1.84\) in row order. For instance the
\(C_2\) bound follows by maximizing
\((4/3-T)15/28+(2-2T+3T^2/4)/3+T(1-T)/2\) at \(13/28\).
Thus \(d_*\le1.34\) if \(j=0\), and \(d_*\le1.84\) in all cases.
In particular \(D\) is positive in every case and equals four times
the area at the start of \(E^m\).

\subsection{The last accepted expansion}

Let \(P_0,P_1,P_2\) be the sites with abscissas \(t,1,0\) in this
order. Each accepted expansion gives
\(P_{i+3}=3(P_{i+1}+P_{i+2})/2-2P_i\).
This is the planar case of the ordered expansion matrix of
Gal\'antai \cite[Theorem~3]{Galantai}. Its roots are
\(1,\alpha=(1+\sqrt{33})/4,\ \zeta=(1-\sqrt{33})/4\).
Set \(\tau=|\zeta|/\sqrt\alpha=2/\alpha^{3/2}\). We write
\[
 x_i=x_*+a\alpha^i+b\zeta^i,\qquad
 q(P_i)=q_*+c\alpha^i+d\zeta^i+(a\alpha^i+b\zeta^i)^2/2 .
\]
Here \(c,d\) absorb the cross term
\(x_*(a\alpha^i+b\zeta^i)\). The constants \(x_*,q_*\)
cancel from the comparisons. To give the
coefficients, put
\[
 (P,Q_0)=\frac{(-\zeta,-1-\zeta)}{(\alpha-1)(\alpha-\zeta)},\qquad
 (R,S_0)=\frac{(-\alpha,-1-\alpha)}{(\zeta-1)(\alpha-\zeta)} .
\]
Matching the first three abscissas and ordinates, and substituting
\(h=D/2+ts-t(1-t)/2\), gives
\begin{equation}\label{term:resid}
 \begin{aligned}
 a&=Q_0-Pt,& b&=Rt-S_0,\\
 -c&=PD/2+F_{P,Q_0},& d&=RD/2+F_{R,S_0}.
 \end{aligned}
\end{equation}
Here
\[
 F_{p,q'}=\tfrac43pt^2-\tfrac16(p+8q')t
             +\tfrac16q'+(pt-q')s ,
\]
and \(.3009<P/2<.301\) and \(0<R/2<.135\).

Set \(X=a\alpha^m,\ Y=b\zeta^m,\ A_0=\alpha^2-3/8,\ B_0=\zeta^2-3/8\),
and \(Z=X+\ell_0Y\) with \(\ell_0=(A_0+B_0)/(2A_0)\).
On \(X,Y\) the last expansion has multipliers \(\alpha^2,\zeta^2\),
the competing reflection \(\alpha^2-3/4,\zeta^2-3/4\).
Their score difference is
\[
 \tfrac34\{c\alpha^m+d\zeta^m+A_0X^2+(A_0+B_0)XY+B_0Y^2\}\le0 .
\]
Completing the square yields
\begin{equation}\label{term:ellipse}
 2.468 Z^2\le -c\alpha^m-d\zeta^m+.21Y^2 ,
\end{equation}
since \(A_0>2.468\) and \((A_0-B_0)^2/(4A_0)<.21\).

The closing quantity \(W_*=2u+v\) is the width plus half the retained
projected length. For successive differences \(d_1=x_{m+1}-x_m\)
and \(d_2=x_{m+2}-x_{m+1}\), either adjacent gap is at most
\(\max(|d_1|,|d_2|)\). Indeed it is one of the two smaller lengths
among \(|d_1|,|d_2|,|d_1+d_2|\). Trailing reflections preserve these.
Thus \(W_*\le\max(1.5|d_1|+|d_2|,|d_1|+1.5|d_2|)\).
Substitute
\[
 \binom{d_1}{d_2}=V(\alpha)Z+
       \bigl(V(\zeta)-\ell_0V(\alpha)\bigr)Y,\qquad
 V(z')=\binom{z'-1}{(z')^2-z'} .
\]
Taking the four signed combinations \(1.5d_1\pm d_2,d_1\pm1.5d_2\)
before bounding their coefficients gives \(W_*\le H(|Z|,|Y|)\), where
\begin{equation}\label{term:width}
 H(z',y')=\max_{(p,q')\in\mathcal H}(pz'+q'y'),\qquad
 \begin{aligned}
 \mathcal H=\{&(2.423,.015),(2.188,2.24),\\
               &(1.051,5.335),(.130,5.790)\}.
 \end{aligned}
\end{equation}
Since \(I_1=2^{m-2}D/W_*^3\), cancellation in the first row matters.

\subsection{Lower bounds for the closing area ratio}

The table supplies upper bounds \(C,F,Y_0\) on
\(F_{P,Q_0}, |F_{R,S_0}|, |b|\tau^m\), respectively.
The first bound is one-sided. In each row \(s\) lies between
zero and the indicated upper bound.
\[
\begin{array}{c|c|c|ccc|c}
 D&t&s\le&C&F&Y_0& p\\ \hline
 {[.38,1]}&[.11,.19]&.62&.0141&.267&.1345&.105\\
 {[1,8.25]}&[.06,.24]&2.5&.14&1.1&.14&.105\\
 {[6.5,14]}&[-.05,.35]&1.05&.17&.55&.149&.100\\
 {[6.5,22.5]}&[-.05,.35]&1.05&.17&.55&.149&.080\\
 {[6.5,45]}&[-.05,.35]&1.05&.17&.55&.149&.059\\
 k\ge4&[-1/14,.5]&1-t&.207&.65&.1513& -
\end{array}
\]
For $1\le k\le3$ the first two rows also cover $D\le6.5$,
since $s\le1.05$ and even $s\le.62$ for $D\le1$.
Above $6.5$ use the third, fourth or fifth row for $k=1,2,3$,
respectively. To verify the entries, substitute both endpoints in \(s\) into
\eqref{term:resid}, and test the endpoints and any interior vertex of
each quadratic in \(t\). Use \(\tau^{12}<.3375\) and
\((|\zeta|/\alpha)^{12}<.0147\). In the first row the three
bounds before rounding are below \(.014066,.266246,.134408\).
In the last row the same calculation gives \(F_{P,Q_0}>-.113\)
and \(|a|<.207\). All radical bounds here can be checked with rational
intervals by enclosing each square root between consecutive multiples
of \(10^{-24}\) by squaring.

By \eqref{term:ellipse} and \eqref{term:width},
\[
 W_*\le\alpha^{m/2}H(z_D,Y_0),\qquad
 z_D^2=\frac{.301D+C+(.135D+F).0147+.21Y_0^2}{2.468} .
\]
For the first five rows \(I_1/\tau^m\ge D/(4H(z_D,Y_0)^3)>p\).
Indeed \(H^3/D\) is log-convex in \(\log D\), since a positive sum
or maximum preserves log-convexity, as does taking a positive power.
The lesser of the two endpoint ratios exceeds
\(.10566,.11939,.10071,.08264,.05963\), respectively.
Hence for \(k=0,1,2,3\),
\begin{equation}\label{term:short}
 I_1>p_k\tau^m,\qquad (p_0,p_1,p_2,p_3)=(.105,.100,.080,.059).
\end{equation}

For \(k\ge4\) divide both arguments of \(H\) by \(2^{k/2}\).
They are then bounded by \(\sqrt{.2457d_*+.09/16}\) and
\(.1513/4\), respectively. The same endpoint test for \(d_* /(2H^3)\)
with these arguments, on \([.12,1.34]\) and \([.12,1.84]\), gives
\begin{equation}\label{term:long}
 I_1>p'_j\,2^{-k/2}\tau^m,\qquad (p'_0,p'_1)=(.241,.208).
\end{equation}

\subsection{The first decision after the run}

When \(k\ge7\) the factor \(2^{-k/2}\) in \eqref{term:long} can be
too costly. We now use the stopping decision on the very same triangle.
Let
\[
 x=\frac{|X|}{\sqrt D\,\alpha^{m/2}},\qquad
 y=\frac{|Y|}{\sqrt D\,\alpha^{m/2}},\qquad
 w=\frac{W_*}{\sqrt D\,\alpha^{m/2}} .
\]
At the next step either the reflection scores at least as high as the
best, or the expansion scores at least as high as the reflection.
For these comparisons use the polynomial pairs
\[
 (g_+,g_-)=(z'+(z')^2-1,(z')^2)
 \quad\text{or}\quad ((z')^3,z'+(z')^2-1).
\]
Put \((p,q')=(g_+,g_-)(\alpha)\) and
\((r',s')=(g_+,g_-)(\zeta)\). In both cases \(p>q'\).
Expanding the score difference and dividing by \((p-q')D\alpha^m\)
gives
\[
 \frac{-c}{D}\le\frac{p+q'}2x^2+
 \frac{|pr'-q's'|xy+|(r')^2-(s')^2|y^2/2
       +|r'-s'|(|d|/D)(|\zeta|/\alpha)^m}{p-q'} .
\]
Here \(D>30.72\) and the left side exceeds
\(.3009-.113/30.72>.29722\).
If \(x\le.25\), substitution of \(y\le.1513/\sqrt{30.72}\)
and \(|d|/D\le.135+.65/30.72\) bounds the right side by
\(.27433\) and \(.29069\), respectively. Thus \(x>.25\).

The last row of the table gives
\(w\le H(z_D/\sqrt D,.1513/\sqrt D)<.85942\), by taking \(D=30.72\).
For \(x\le.31\) we also have
\(w\le H(x+\ell_0 y,y)<.79844\), since \(\ell_0<.70906\).
Splitting at \(x=.31\) now gives
\begin{equation}\label{term:stop}
 \frac{I_1}{(2/\alpha^2)^m}
 =\frac{x}{4|a|w^3}>
 \frac{1}{4(.207)}\min\left\{\frac{.25}{.79844^3},
                  \frac{.31}{.85942^3}\right\}>.58 .
\end{equation}

\subsection{Finishing the count}

Let \(L_0=\log 1.237\) and put
\[
 U_0=\frac{\log(1/\tau)}{L_0},\qquad
 V_0=\frac{\log 2}{2L_0},\qquad
 T_0=\frac{\log(\alpha^2/2)}{L_0},\qquad
 c_*(p)=13.54+\frac{\log(b_*/p)}{L_0}.
\]
Denote the left side of \eqref{term:budget} by \(F_*\).
For \(k\le3\), \eqref{term:disjoint} and \eqref{term:short} give
\[
 F_*<c_*(p_k)-12(1-U_0)-k
\]
since \(U_0<1\). In order these upper bounds are below
\(-.00726,-.77786,-.72871,-.29709\).
For \(4\le k\le6\) we use \eqref{term:long} and \(V_0>1\) to get
\(F_*<c_*(p'_j)-12(1-U_0)+6(V_0-1)-j\), below
\(-.13670,-.44433\) for \(j=0,1\), respectively.

For \(k\ge7\) let \(L=N-j\ge m+k\ge19\).
Equations \eqref{term:long} and \eqref{term:stop} give
\[
 F_*<-L-j+\min\{c_*(p'_j)+U_0m+V_0(L-m),\ c_*(.58)+T_0m\}.
\]
Give weight \(\omega=T_0/(T_0+V_0-U_0)\) to the first bound and
\(1-\omega\) to the second. The coefficient of \(m\) vanishes,
and \(\omega V_0<.94300042\). The resulting bound is below
\[
 \begin{cases}
 1.239851-.05699958L & j=0,\\
 .640531-.05699958L & j=1 .
 \end{cases}
\]
This suffices except when \(j=0\) and \(L=19,20,21\).
For these three values take the maximum of the preceding minimum
less \(L\) over integers \(12\le m\le L-7\). The bounds are below
\(-.30459,-.08163,-.65082\), respectively.

For a rational check reduce each logarithm by powers of two to
\(1\le u'\le2\). With \(v'=(u'-1)/(u'+1)\), use
\[
 0\le\log u'-2\sum_{i=0}^8\frac{(v')^{2i+1}}{2i+1}
 \le\frac{2(v')^{19}}{19(1-(v')^2)}.
\]
Apply this also to \(2\), expressing \(\log\tau\) in terms of
\(\log 2,\log\alpha\). This proves Lemma~\ref{term:cost} and hence
Proposition~\ref{term:prop}.\qed

\section{The area contradiction}\label{sec:global}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\draw[->] (0,0)--(0,3.7) node[above] {$B$};
\draw[->] (0,0)--(13,0);
\draw[accent,dashed] (0,1.8)--(12.9,1.8) node[right,text=black] {$b_*$};
\draw[black!45,dashed] (0,2.9)--(12.9,2.9) node[right,text=black] {$\tfrac18$};
\draw[ink,ultra thick] (.35,3.25)--(3.5,.45);
\draw[ink] (3.5,.45)--(4.2,.38)--(4.9,.8)--(5.6,1.05)--(6.3,1.5)--(7,1.65)
--(8.9,2.05)--(9.8,2.3)--(10.7,2.5)--(11.6,2.75)--(12.5,3.3);
\foreach \x/\y in {.35/3.25,3.5/.45,4.2/.38,4.9/.8,5.6/1.05,6.3/1.5,7/1.65,
8.9/2.05,9.8/2.3,10.7/2.5,11.6/2.75} \fill[ink] (\x,\y) circle (1.8pt);
\draw[ink,thick,fill=white] (12.5,3.3) circle (2.2pt);
\node[right] at (.45,3.35) {mark};
\node[left=2pt] at (3.45,.4) {$B_1$};
\node[below right=0pt and -2pt] at (7,1.65) {stop};
\node[above left=0pt and 1pt] at (12.5,3.3) {next mark};
\foreach \x in {.35,3.5,7,8.9,12.5} \draw[black!45] (\x,.08)--(\x,-.5);
\foreach \x/\y/\lab/\ct in {.35/3.5/{opening}/{1-N},
3.5/7/{zeros}/{\le 8.54+\log(b_*/I_1)/\log\eta},
7/8.9/{active}/{\le 0},
8.9/12.5/{short suffix}/{\le 4}}{
\draw[<->,black!60] (\x+.04,-.33)--(\y-.04,-.33);
\node at ({(\x+\y)/2},-.68) {\strut\lab};
\node at ({(\x+\y)/2},-1.18) {\strut$\ct$};}
\node at (-.1,-1.18) {\strut$M-E$};
\end{tikzpicture}
\caption{Counting up to the next mark. Here the initial zeros end at an active input. Dots represent contraction inputs. The open dot belongs to
the next group. The heights are schematic. The last row bounds the contribution of each part to $M-E$.
From $B\ge b_*$ every short interval raises $B$ (Proposition~\ref{loc:short},
Lemmas~\ref{loc:loss} and~\ref{loc:zero}). A zero can start only at $B\le1/8$
(Lemma~\ref{loc:zero}). If $B$ reaches $b_*$ first, the third part is empty.}
\label{fig:group}
\end{figure}
\subsection{A finite count}
In a complete group let $N\ge3$ count expansions of the opening
interval and $\delta=M-E$. Denote the next input after the opening
interval by the subscript $1$. Figure~\ref{fig:group} shows the counting convention. We first exclude $\delta\ge0$ for a
fixed positive-area list, allowing separate reflection limits as in
Section~\ref{sec:regular}.

\begin{lemma}\label{lem:group}
Every such group with unchanged scale has $M<E$.
\end{lemma}
\begin{proof}
Suppose $\delta\ge0$. The short intervals after the opening have
surplus $N+\delta-1$, so they contain at least two zeros.
We claim $B_1\le b(N)$ in the notation of
Proposition~\ref{term:prop}. This is immediate below $b_*$.
Otherwise $B$ increases throughout the short intervals.
If $N=3$, starting at $.07$ or above would put us above $1/8$
after the first zero, precluding the second by Lemma~\ref{loc:zero}.
For $N\ge4$ the short prefix strictly before the last zero has
surplus at least $N-2\ge2$. Its $Q$ decreases by
Proposition~\ref{loc:pair}. The input of the last zero therefore has
$1/8\ge B\ge 2^{(N-2)/2}B_1$, proving the claim.

No reflection string in the opening can be long. The last such
string would either end at expansion, giving $B_1>.07$ by
Lemma~\ref{loc:escape}, or follow expansion and end at contraction,
giving $B_1\ge3/32$ by Lemma~\ref{loc:double}. Thus
Proposition~\ref{term:prop} applies in a single chart. In particular
$N\ge12$. If $B_1\ge b_*$, Lemma~\ref{lem:high} gives
$\delta\le1-N+4<0$.

If $B_1<b_*$, take zero intervals up to the first input with
$B\ge b_*$ or the first active input, whichever comes first.
The next mark itself is active and lies outside the group.
Any intervening short active interval contributes at most zero
and leaves $B>b_*$ by Proposition~\ref{loc:short} and
Lemma~\ref{loc:loss}. By Lemmas~\ref{lem:stop} and \ref{lem:high}
the total is at most
\[
  \delta\le
  \underbrace{1-N}_{\text{opening}}+
  \underbrace{8.54+\log(b_*/I_1)/\log\eta}_{\text{initial zeros}}+
  \underbrace{4}_{\text{remaining short intervals}}<0 ,
\]
where the strict sign is \eqref{term:budget}. For an empty string
of zeros the middle bound holds because $I_1\le B_1<b_*$.
\end{proof}

\subsection{Why a finite count suffices}
We now return to the varying runs of Section~\ref{sec:regular}.
The next lemma precedes the selection of a group in a limit.
In particular we cannot yet assume that the number of expansions
has a bound.

\begin{lemma}\label{lem:recur}
On the chosen tails, for all sufficiently large $j$, marks recur and
there are absolute $\kappa<1$ and $C$ such that
\[
                                M\le\kappa N+C
\]
for every complete group.
\end{lemma}
\begin{proof}
The gauges $B,\Gamma$ are comparable and bounded above at inputs
by Lemma~\ref{lem:chart}. Every short active interval leaves
$B>b_*$ and every short interval starting at $B\ge b_*$ multiplies
$B$ by at least a common $\xi>1$. To see the uniformity of the
second statement, a sequence approaching gain one or less has
$\Gamma$ bounded below at its start. Extract one interval retaining
its actual tests, with separate endpoint limits for any long string.
Lemmas~\ref{loc:zero} and \ref{loc:loss} and
Proposition~\ref{loc:short} give a strict increase even at equality.
For the first statement use the active lower bound of
Corollary~\ref{lem:floor} in the same argument. Hence the number
of consecutive short intervals after reaching $B\ge b_*$ is bounded.

Fix $\theta,\epsilon$ as in Corollary~\ref{lem:floor}. Starting at
$\Gamma\ge\epsilon$, at most a bounded number of zeros can precede
the first input with $B\ge b_*$ or an active input. Otherwise extract
just $J_0$ such zeros for a fixed integer
\[
       J_0> \max\{0,8.54+\log(8b_*/\epsilon)/\log\eta\}.
\]
All limiting areas are positive. Since $P\le2(u+v)$ in the limit,
$I_0\ge\epsilon/8$. Lemma~\ref{lem:stop} at this prescribed end is
a contradiction. In particular an equality $B_i=b_*$ in the limit
does not require a change of stopping index.

An infinite tail without marks would therefore have to remain at
$\Gamma<\epsilon$ with only zeros. This is impossible. In $m$ such
intervals \eqref{lem:thin} and Lemma~\ref{lem:chart} give growth of
$\Gamma$ by at least $C_0^{-3}(\gamma e^{-2\epsilon_j}/\theta^3)^m$,
which tends to infinity for fixed large $j$.
After a mark, let $m$ count the consecutive inputs with
$\Gamma<\epsilon$ following the opening. They are all zeros. The
opening starts above the active lower bound, multiplies ordinary
area by $\gamma\chi^N$ and increases diameter by at most
$C_1\chi^{N/2}$. Thus
\[
 1\gtrsim \Gamma_{1+m}\gtrsim
    (\chi^{-1/2}e^{-2\epsilon_j})^N
    (\gamma e^{-2\epsilon_j}/\theta^3)^m .
\]
Each nonreflection with its following reflections costs at most
$e^{2\epsilon_j}$ for $G$ and the area factor together. Since
$\sqrt\chi\, e^{4\epsilon_j}\theta^3<\gamma$ with a fixed margin
for large $j$, we have $m\le\kappa N+O(1)$ for a fixed $\kappa<1$.
Afterwards the two bounded counts above and at most one short active
interval finish the group.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:conv}]
Ordinary area tends to zero along each run. Choose a group of
strictly decreasing ordinary area in each sufficiently late tail.
Then
\[
  \chi^E\gamma^M<1,\qquad
  N\le E<t_j M,\qquad t_j=\log(1/\gamma)/\log\chi\longrightarrow1 .
\]
By Lemma~\ref{lem:recur}, $(1-\kappa t_j)M\le C$. Thus all three
counts are bounded. Pass to a subsequence fixing the counts, ranks
and nonreflection decisions. Since the first input is active,
Corollary~\ref{lem:floor} gives positive limiting area. The finite
list of Section~\ref{sec:regular} has $M\ge E$, contradicting
Lemma~\ref{lem:group}. For the standard pair one would have $M>E$
at selection. The equality case matters when $\chi\gamma<1$.
\end{proof}

\section{The rate near the minimum}\label{rate:sec}

Theorem~\ref{thm:conv} puts every sufficiently late triangle near the
minimum. To obtain a rate we shall show that its area is comparable
to the objective error. The delicate case is a thin triangle.
Reflections preserve its side lengths exactly, yet a long succession
of them may bring it appreciably closer to the minimum. We measure
this change at the two ends of the reflection string, then use the
decrease in $Q$ over the surrounding intervals to bound its effect
on the count of contractions.

\subsection{Limits of thin triangles}

Translate the minimum to $0$, subtract its value and make a linear
change of variables so that $\nabla^2 f(0)$ is the identity. Use this
fixed Euclidean metric for all lengths and areas in this section. Write
\[
 R=\sqrt{2W},\qquad F=\frac{A}{R^2},\qquad Z=\frac{d^2}{A},
 \qquad \Gamma=\frac{RA}{d^3}.
\]
Here $d$ is the diameter. At a contraction input set
$\Phi=7u^2+v^2$ using the actual lengths of the two vectors, and put
\[
 Q=\frac{\Phi}{A},\qquad B=\frac{RA}{\Phi^{3/2}},\qquad
 I=\frac{RA}{(2u+v)^3}.
\]
In a limiting parabolic chart these last two quantities become the
earlier $B,I$. Directly,
\begin{equation}\label{rate:ident}
 FZ^3\Gamma^2=1,\qquad R/d=Z\Gamma,\qquad
 Q\asymp Z,\qquad B=F^{-1/2}Q^{-3/2}.
\end{equation}

At contractions $Q$ measures aspect ratio up to constant factors.
The quantity $F$ compares the area to the squared radius. A bound
on $Q$ will keep $F$ away from zero by the upper bound on $\Gamma$.

We give the uniformity convention for the proof. Consider any sequence
of runs with $(\chi_j,\gamma_j)\to(2,1/2)$ in the neighborhood of
Theorem~\ref{thm:conv}. The objectives and starts may vary. Discard
enough of each run that every later vertex and trial lies in a ball
about $0$ of radius at most $1/j$ on which
$\|\nabla^2 f_j-\mathrm{Id}\|\le 1/j$. All estimates below hold on these
tails for large $j$, with constants independent of $j$. In particular,
$d=O(R)$, and Taylor expansion of an affine combination gives
\begin{equation}\label{rate:taylor}
 f_j\Big(\sum_i t_i p_i\Big)-\sum_i t_i f_j(p_i)
 =\frac12\left(\Big|\sum_i t_i(p_i-p_0)\Big|^2
                  -\sum_i t_i|p_i-p_0|^2\right)+o(d^2)
\end{equation}
for a fixed number of bounded coefficients with $\sum_i t_i=1$
and points within $O(d)$ of $p_0$. Here all evaluation points lie
in the ball. The cancellation of the linear terms gives an error in
units of $d^2$ even when $d/R\to0$.

The spread calculations in the proof of Lemma~\ref{lem:chart}
use only the trial tests and an upper Hessian bound. Thus at a
contraction the spread is $O(d^2)$ here as well.
If $R$ is a large multiple of $d$, the gradient at the best vertex
has norm comparable to $R$, so the extent in its direction is
$O(d^2/R)$. If $R=O(d)$, use $A=O(d^2)$ directly. Thus
\begin{equation}\label{rate:upper}
 \Gamma\le C,\qquad F\le C/Z,\qquad R/d\le C Q
\end{equation}
at every contraction. Consequently $F\to0$ and $Z\to\infty$ are
equivalent there. Either condition persists through any fixed number
of nonreflections, with arbitrary intervening reflections, since each
nonreflection changes $d,A$ by factors bounded above and away from
zero.

Here and below we extract limits for a fixed number of nonreflections.
We retain the actual ranks and branches, and for each intervening
reflection string either fix its length or take separate limits on
every fixed window at its two ends. Call the latter string a long gap.
At bounded spread in units of $d^2$, divide lengths by $d$ and score
differences by $d^2$. As $Z\to\infty$, take abscissae along a longest
edge. Assign to each abscissa $x$ the ordinate equal to its limiting
score minus $x^2/2$. Formula~\eqref{rate:taylor} gives the rule
$q(x,y)=y+x^2/2$ on each fixed window.

Consider the height in this construction. At either end of a long
gap the spread is $O(d^2)$ by the two-reflection estimate in
Lemma~\ref{lem:chart} and at most two further steps of
\eqref{rate:taylor}. The projections have a collision by the
ray argument of Lemma~\ref{lem:collision}. Write $w$ for
the common physical diameter throughout the gap. The absolute
difference of the two scores at the repeated projection is the
limit of
\begin{equation}\label{rate:height}
 \frac{2A}{w^3}|\nabla f_j|+o(1)=\frac{2RA}{w^3}+o(1).
\end{equation}
Indeed, the vertex off the longest edge has transverse distance
$2A/w$. Its projection approaches an endpoint in diameter units.
The gradient component along the edge is $O(w)$ by the spread
bound, so replacing the absolute transverse component by the norm
costs $O(A/w^2)=o(1)$. The norm is $R(1+o(1))+O(w)$, and the first
expression in \eqref{rate:height} is bounded by the spread.
Thus if $\beta$ is the limiting ratio of final to initial radius,
\[
 H_{\rm end}=\beta H_{\rm start}.
\]
This also holds for zero height. Even when $\beta=0$, the half-turns
preserve all horizontal differences along the chosen edge up to a
common sign and relabelling. The terminal spread in these units
is $H_{\rm end}$ by the backward ray test in Lemma~\ref{loc:double},
so at most the initial spread. The singleton scores at opposite ends
need not agree.

When $\Gamma$ has a positive limit at a contraction and $Z\to\infty$,
we have $d/R\to0$. The chart has positive area by the same transverse
distance calculation, and the limiting $B,I$ agree with the gauges
above. The radius ratio on a bounded window tends to one. Consider a long gap with $w/R\to0$ at its entrance
and with limiting radius ratio $\beta>0$. Then $w/R\to0$ uniformly
throughout the gap, and the tangential coordinates at the two ends
agree up to translation and reversal. Carry a longest edge, of unoriented
direction $e$, through the half-turns. Wherever two reflections
remain, $|\nabla f_j\cdot e|=O(w)=o(R)$ uniformly along this gap.
The unit gradients lie on two shrinking arcs about the normals to $e$.
Consecutive triangles share vertices and the gradients vary by $O(w)$
on each triangle, so a change of arc is impossible. The last two
moves displace the sites by $O(w)$ as well. This proves the alignment
without summing Taylor errors over the gap.

If instead $\Gamma\to0$ at a contraction, then $A/d^2=O(\Gamma)\to0$
even without a hypothesis on $F$. The transverse linear term in
diameter units is $O(RA/d^3)=o(1)$ and the longitudinal one is bounded.
Completing the square gives the scalar model. The vanishing of
$\Gamma$ persists through every fixed number of nonreflections by
monotonicity of $R$. Lemma~\ref{lem:scalar} applies across a long
gap as well. The first two bracketed reflections force equal radii
in the scalar model, and the terminal backward ray has height zero,
so it ends with equal radii fixed by the same width. In particular
even a first expansion after an unbounded delay is excluded. Hence
on the selected tails
\begin{equation}\label{rate:floor}
 \Gamma\ge c>0,\qquad Q\asymp F^{-1/3}
       \quad\text{at active contraction inputs}.
\end{equation}
Otherwise the preceding scalar argument up to the first expansion
would apply to a sequence with $\Gamma\to0$. The bracket is used
only in the limit, where the contraction coefficient is $1/2$.

\subsection{Short intervals and loss of radius}

In a limiting list with $Z\to\infty$ and positive limiting $\Gamma$
at the contraction inputs, let $\rho$ be the multiplier of $Q$ on
any consecutive intervals, $t$ the number of contractions less the
number of expansions, and $\beta$ the limiting radius ratio there.
The area multiplier tends to $2^{-t}$. By \eqref{rate:ident},
\begin{equation}\label{rate:change}
 \frac{B_{\rm out}}{B_{\rm in}}=\beta\,2^{t/2}\rho^{-3/2}.
\end{equation}
A loss means $\beta<1$. Only a long gap can cause a loss.

Recall from Proposition~\ref{loc:pair} that
\[
 \mathcal H=\{B\ge b_*\}\cup\{u=0\}
\]
is preserved by short intervals, even with loss. In $\mathcal H$
every two or more short intervals have $\rho<1$, and
$\rho\le25/32$ if they contain a loss. A list of length at least
three starting at $u=0$ has $\rho\le67/128$.

\begin{lemma}\label{rate:halve}
There are $L$ and $F_*>0$ such that $L$ successive short intervals
starting at $F<F_*$ satisfy $Q_{\rm out}\le Q_{\rm in}/2$.
\end{lemma}

\begin{proof}
First we claim the halving occurs at some prefix of bounded positive
length. Otherwise take ever longer lists, with $j\to\infty$ and
$F_{\rm in}\to0$, on which no prefix halves $Q$. Extract a diagonal
limit of all fixed prefixes as above. Every fixed $Q$ ratio is bounded
above and away from zero by the distortion bounds. Each prefix has
limiting multiplier at least $1/2$.

If $\Gamma$ has zero limit at any input, all later intervals in
this limit are scalar zeros. By the scalar estimate of
Lemma~\ref{lem:scalar}, $n$ such intervals change diameter by at
most $C\theta^n$ with $\theta<1/\sqrt2$. Hence their multiplier
is at most $C'(2\theta^2)^n$, a contradiction. This treats also a
drop of the radius ratio to zero, without imposing any positive-height
comparison on the interval of transition.

Otherwise all limiting heights are positive. An active interval or
a loss puts the list in $\mathcal H$. Until such an event, zeros
starting below $b_*$ cannot continue below it indefinitely by
Lemma~\ref{lem:stop}, applied to each fixed prefix with the same
positive initial $I$. Once in $\mathcal H$, infinitely many losses
force the product to tend to zero by grouping in pairs and using
Proposition~\ref{loc:pair}. If losses cease, a tail of zeros from $u=0$
halves $Q$ repeatedly. In every other case the remaining pairs
decrease by a uniform factor. To see this, if their multipliers
approached one, take physical representatives of these limiting pairs
with $j\to\infty$, $F\to0$, both radius ratios tending to one and
the multipliers still tending to one. Pairs from $u=0$ already have
the bound $(67/128)(5/4)$, so we can require $B\ge b_*-o(1)$ initially.
Thus $\Gamma$ stays bounded away from zero throughout the new
two-interval limit. Proposition~\ref{loc:pair} gives a strict decrease
in that limit, a contradiction.

Let $J$ be the resulting prefix bound and $D$ a bound on the
multiplier over fewer than $J$ intervals. Choose $L$ so large that
$D\,2^{-\lfloor L/J\rfloor}<1/2$. On any fixed $L$ intervals
starting at $F\to0$, every intervening $F$ tends to zero by
\eqref{rate:ident}--\eqref{rate:upper}. Thus for $F_*$ small we can
successively take halving prefixes until fewer than $J$ intervals
remain. There are at least $\lfloor L/J\rfloor$ such prefixes.
\end{proof}

\subsection{Selecting a bounded group}

\begin{lemma}\label{rate:open}
Every contraction interval satisfies $Q_{\rm out}\le C Q_{\rm in}$,
independently of the number of expansions.
\end{lemma}

\begin{proof}
Use the energy $\Psi=S+7h/5$ of Lemma~\ref{lem:energy} in the fixed
Euclidean metric, where $h$ is the score spread. Denote the opening
contraction input by a subscript $0$. After the contraction and any
initial reflections, $\Psi=O(d_0^2)$ by Lemma~\ref{lem:chart}
and \eqref{rate:taylor}. Consider each subsequent expansion together
with all its following reflections.

We claim that for some $Z_*$, every such block starting at
$Z\ge Z_*$ satisfies $\Psi_{\rm out}\le\chi_j\Psi_{\rm in}$.
Otherwise we could take violating blocks with $j,Z\to\infty$.
For bounded $h/d^2$ and a bounded number of reflections,
\eqref{rate:taylor} gives the limiting chart, including the possibility
of zero area, and the strict margin of Lemma~\ref{lem:energy} applies.
For a long gap, \eqref{rate:height} bounds the final spread by the
spread just after expansion plus $o(d^2)$. If instead $h/d^2\to\infty$,
the spread just after expansion is still unbounded in diameter units
by the expansion formula. At most one reflection follows, necessarily
of rank two, so the spread cannot increase. In both latter cases
reflections preserve $S$, and the expansion alone has a margin
$\chi_j\Psi_{\rm in}-\Psi_{\rm post}\ge c d^2$ by
Lemma~\ref{lem:energy}. The $h$ terms cancel for the actual
coefficient $\chi_j$. This proves the claim, so $\Psi/A$ does not
increase on these blocks.

Throughout the interval $d\ge c d_0$. The opening contraction has
bounded inverse and expansion cannot decrease diameter, since a
half-turn of the expanded triangle about the retained midpoint
contains the old triangle. Also $h\le C R d$ by the gradient
bound. Hence at the start of any block with $Z<Z_*$,
\[
 \frac{\Psi}{A}\le C Z_*(1+R_0/d_0)\le C'Q_0
\]
by \eqref{rate:upper}. The same estimate holds at its end since
$Z$ changes by at most a bounded factor. Start the nonincrease
argument at the end of the last such block, or just before the
first expansion if there was none. At the final contraction
$Q\le C\Psi/A$, which proves the assertion.
\end{proof}

\begin{lemma}\label{rate:extract}
If no neighborhood of $(2,1/2)$ admits a common eventual upper
bound on $Q$ at contractions, there is a limiting group between
consecutive marks with fixed finite counts $M,E$ of contractions
and expansions. Throughout the group $Z\to\infty$ and $\Gamma$
has positive limit. Its total radius ratio satisfies
\begin{equation}\label{rate:budget}
 1\ge\beta_{\rm total}\ge2^{-\delta/2},
 \qquad \delta=M-E\ge0 .
\end{equation}
\end{lemma}

\begin{proof}
Every run has infinitely many contractions since $A\to0$.
Choose runs as above so that the respective upper limits $H_j$
of $Q$ at contractions tend to infinity, allowing $H_j=\infty$.
For $H_j<\infty$ shorten the tail until $Q<1.5 H_j$ throughout.
Then arbitrarily late inputs with $Q>0.8H_j$ must have a mark
among the preceding $L$ intervals. Indeed, if all were short,
the previous block would start with
\[
 F_{\rm prev}\le\gamma_j^{-L}F_{\rm now}
             \le C\gamma_j^{-L}/Q_{\rm now}<F_*.
\]
Lemma~\ref{rate:halve} would give $Q_{\rm prev}>1.6H_j$.
For $H_j=\infty$ use successive record highs of $Q$ instead.
By Lemma~\ref{rate:open} there are thus infinitely many marks,
with $\limsup Q$ there at least $cH_j$ in either case.

It follows that $\ell_j=\liminf F$ at marks tends to zero.
Choose consecutive marks sufficiently late that
\[
 F_{\rm end}\longrightarrow0,\qquad
 F_{\rm end}/F_{\rm start}\le 1+1/j .
\]
For $\ell_j=0$ use new record lows at marks. Otherwise take the
ending value below $(1+1/(4j))\ell_j$ after all values exceed
$(1-1/(4j))\ell_j$. By \eqref{rate:floor} the ending $Q$ tends
to infinity and is at least a fixed fraction of the starting one.
Use the preceding backward estimate on every full block of $L$
short intervals, starting from the end. Each application doubles
the lower bound on $Q$ so the argument repeats. The remaining
fewer than $L$ short intervals and the one marked opening cost a
bounded factor by Lemma~\ref{rate:open}. Hence
\[
 c\le\frac{Q_{\rm end}}{Q_{\rm start}}
 \le C\,2^{-\lfloor(M-1)/L\rfloor}.
\]
This bounds $M$. Since
\[
 \gamma_j^M\chi_j^E
 =\frac{F_{\rm end}}{F_{\rm start}}
    \left(\frac{R_{\rm end}}{R_{\rm start}}\right)^2\le1+1/j ,
\]
$E$ is bounded too. Now fix both counts on a subsequence.
The upper bound gives $\delta=M-E\ge0$. The equality gives
$(R_{\rm end}/R_{\rm start})^2\ge\gamma_j^M\chi_j^E/(1+1/j)
\to 2^{-\delta}$, proving \eqref{rate:budget}. Since $Q_{\rm end}\to\infty$ and
$Q_{\rm end}/Q_{\rm start}$ is bounded above, $Z\to\infty$ at
the starting mark. There $\Gamma\ge c$ by \eqref{rate:floor}. The fixed
counts and positive total radius ratio propagate both properties
throughout the group up to constant factors. Extracting the fixed
windows proves the lemma.
\end{proof}

\begin{proposition}\label{rate:shape}
In some neighborhood of $(2,1/2)$, every run eventually satisfies
$Q\le C$ at contractions and $A\ge cR^2$ at every step, for
absolute $C,c>0$.
\end{proposition}

\begin{proof}
Consider the group in Lemma~\ref{rate:extract}. If $\delta=0$,
\eqref{rate:budget} forces radius ratio one on every interval.
Lemma~\ref{lem:group} excludes this case.

Suppose $\delta\ge1$. Let $N$ count the expansions in the opening
interval, and use a subscript $1$ for its landing. We give the
details of the count with varying radius in
Appendix~\ref{rate:appendix}. By \eqref{rate:ceiling} and its proof the opening has no long gap and
satisfies the ceiling required by Proposition~\ref{term:prop}.
Thus $N\ge12$. From the landing, at most $n$ initial zeros precede
a suffix of excess at most $\delta+3$, where $n=0$ if $B_1\ge b_*$
and otherwise
\[
 n\le8.54+\frac{\log(b_*/I_1)}{\log 1.237}.
\]
Here we used \eqref{rate:suffix} and Appendix~\ref{rate:zeros}.
The extra $\delta$ in the suffix allowance accounts for the entire
change of radius. Consequently
\[
 \delta\le1-N+n+\delta+3 .
\]
For $n=0$ this is impossible. In the other case it requires
\[
 1\le13.54-N+\frac{\log(b_*/I_1)}{\log 1.237},
\]
contrary to Lemma~\ref{term:cost}. This rules out the group and proves
the bound on $Q$. Equations~\eqref{rate:ident} and \eqref{rate:upper}
now give $F=(Z^3\Gamma^2)^{-1}\ge c$ at contractions. Between successive contraction
inputs, $F$ can drop only at the opening contraction, where its new
value is at least $\gamma$ times its old one. This gives the
asserted area bound.
\end{proof}

\subsection{Six steps}

\begin{lemma}\label{rate:six}
After possibly reducing the neighborhood in
Proposition~\ref{rate:shape}, there is a common $\lambda<1$ such
that $W_{i+6}\le\lambda W_i$ eventually on each run.
\end{lemma}

\begin{proof}
Otherwise take runs as above with arbitrarily late six-step ratios
greater than $1-1/j$. Choose such a segment after the area bound
holds. Divide all positions by its initial $R$ and pass to a limit,
keeping the actual branches and ranks. All seven triangles have
positive area and worst norm one, with the limiting comparisons
given by squared Euclidean norm. Each of the first six triangles
must have two unit vertices. Indeed, every contraction inserts a
point strictly inside the unit disk, and every accepted reflection
or expansion has norm at most that of the old second vertex.

If the initial best is interior, the first five steps must therefore
be second-rank reflections. This is impossible in the actual runs by
the proof of Lemma~\ref{lem:spread}. The fifth insertion would
recreate the original worst despite strict decreases of the second
score. This use of the inherited ranks is essential at a limiting tie.

Suppose instead that the three initial vertices are unit. An expansion
cannot insert a unit vertex, for the reflected trial then lies
strictly between the retained midpoint and the expanded site and
would beat the latter. A reflection preserving all three norms
gives an inscribed parallelogram. Its retained pair is antipodal.
The next retained pair contains the new point and one old endpoint,
so cannot be antipodal again. Hence after one or two moves an
interior best $a$ coexists with unit survivors $b,c$, now in
absolute coordinates.

At least three second-rank reflections still have to insert unit
vertices. Thus
\[
 |a+b-c|=|2a-c|=|2a-b|=|b|=|c|=1 .
\]
The last four equalities make $a$ orthogonal to $b-a$ and $c-a$.
Positive area forces $a=0$. Hence $|b-c|=1$ and $|b+c|=\sqrt3$.
But the preceding move inserted $0$ with unit worst and survivors
$b,c$. Reflection, expansion, inside contraction and outside contraction
would respectively give $|b+c|=1,4/3,2,2/3$ in the limit.
This excludes the last case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
Proposition~\ref{rate:shape} gives $R^2\le C A$ eventually, while
$A\le C'd^2\le C''R^2$ near the minimum. Together with
Lemma~\ref{rate:six} these give the claimed common estimates.
\end{proof}

\subsection{Can five steps suffice?}

\begin{corollary}\label{rate:five}
On positive definite quadratics Theorem~\ref{thm:rate} holds with
five in place of six, possibly with a different factor and a
smaller neighborhood.
\end{corollary}
\begin{proof}
Four consecutive $R_2$ moves would insert
\[
 p_1=a+b-c,\quad p_2=2a-c,\quad p_3=2a-b,\quad p_4=a+c-b.
\]
For a quadratic,
\[
 f(p_1)-f(p_4)=f(p_2)-f(p_3)-\bigl(f(c)-f(b)\bigr),
\]
contradicting $f(p_1)>f(p_2)>f(p_3)>f(p_4)$.

Repeat the compactness argument of Lemma~\ref{rate:six} for five
steps. An interior initial best would require four such reflections
in the actual runs. An interior best inserted on the first step would
require three unit insertions by $R_2$, already excluded in that
proof. Thus the first reflection preserves three unit vertices.
Its retained pair is antipodal. The new point enters first or
second, so the old middle point goes next. Calling the old best $x$
and the new point $y$, we discard $-x$ at the second step. Since $|2x+y|>1$, an
inside contraction inserts $a=(y-x)/4$. Two unit insertions by
$R_2$ are still required. In particular $|2a-c|=1$ for $c=x$ or
$y$. But $|(y-3x)/2|>1$ and $|(x+y)/2|<1$ by noncollinearity.
\end{proof}

For a smooth objective, even an equilateral triangle arbitrarily
near the minimizer can lose arbitrarily little in five steps.
Near the origin take
\[
    f(x,y)=x^2+y^2+x^3+\tfrac73xy^2+xy(x^2+y^2).
\]
Multiply the last three terms by a smooth cutoff equal to one on a
small disk and zero outside twice that disk. The Hessian of the
perturbation is uniformly of order at most the disk radius, so
positive definiteness persists. Take $a=0$, $b=r(1,0)$ and
$c=r(1/2,\sqrt3/2)$. On
\[
                  c,\ b,\ b-c,\ -c,\ -b,\ c-b
\]
the cubic term is $r^3$ on the first three points and $-r^3$ on the
last three. On each triple the quartic term decreases strictly.
Thus four $R_2$ moves occur. The fifth reflection trial returns to
$c$, so the method contracts and retains $c-b$. Hence
$W_5/W_0=f(c-b)/f(c)\to1$ as $r\downarrow0$. The starts here vary.
This leaves open whether five steps suffice eventually along each
run in Theorem~\ref{thm:rate}.

\subsection{Rates and repeated words}

\begin{corollary}\label{rate:counts}
For a run as in Theorem~\ref{thm:rate}, let $M_n,E_n$ count the contractions and expansions in the first
$n$ steps and put
\[
 D_n=M_n\log(1/\gamma)-E_n\log\chi,\qquad
 X_n=[b_n-a_n,\ c_n-a_n].
\]
Then
\[
 -\log(W_n/W_0)=D_n+O(1),\qquad
 -\log(d_n/d_0)=D_n/2+O(1).
\]
Also $D_n-D_m\ge c(n-m)-C$ for all $n\ge m$ with $c>0$.
Both singular values of $X_m^{-1}X_n$ are comparable
to $\exp(-(D_n-D_m)/2)$, uniformly over $m\le n$ in the run.
Record for each move its type, the side of any contraction and the
insertion rank. If a fixed nonempty word of these ranked moves occurs in arbitrarily
high powers, its increment in $D$ is positive and its edge matrix
update is diagonalizable over $\mathbb C$ with eigenvalues of
equal modulus.
\end{corollary}

\begin{proof}
In Theorem~\ref{thm:rate} absorb the finite initial segment in the
comparison constants. These constants can depend on the run.
The identities follow from $A_n=A_0\exp(-D_n)$,
and the linear lower bound from iterating the six-step estimate.
Since $|\det X_n|=2A_n$ and $\|X_n\|\asymp d_n$, the matrices
$X_n/\sqrt{2A_n}$ and their inverses are bounded. Taking quotients
gives the singular value estimates. Each ranked move multiplies
the edge matrix on the right by a fixed matrix. On powers of a word,
the linear lower bound for $D_n-D_m$ forces a positive increment per
copy. Dividing the word matrix by the square root of its absolute
determinant gives bounded powers. Unequal eigenvalue moduli or a
nontrivial Jordan block would contradict this bound.
\end{proof}

\begin{corollary}\label{rate:irrational}
For the standard pair, the edge matrix of any word occurring as
in Corollary~\ref{rate:counts} is similar over $\mathbb R$ to a
rotation through an irrational multiple of $\pi$ followed by a
uniform contraction.
\end{corollary}
\begin{proof}
Real eigenvalues or a rational angle would make some power scalar.
Its determinant would have modulus less than one. We show that no
word with such a determinant acts by a scalar.

Represent one coordinate of the three vertices by a column $x$
of sum zero, subtracting the mean after each move. The coordinates
$(x_2-x_1,x_3-x_1)$ identify this action with the transpose of the
edge update. Moving vertex $i$ by a factor $k$ about the opposite
midpoint acts before reordering by
\[
       T_i(k)x=x+\tfrac{k-1}{2}(3e_i-\mathbf 1)x_i .
\]
Here $e_i$ is a coordinate vector and $\mathbf 1=(1,1,1)^{\mathsf T}$.
Since $T_i(-1)$ is minus the transposition of the other vertices,
we can move signs and permutations to the left, relabelling factors
as needed. Combine consecutive factors with the same index using
$T_i(k)T_i(l)=T_i(kl)$ and delete identities. What remains after
the signed permutation is a nonempty product of $T_i(2^a)$ with
nonzero integer exponents and consecutive indices distinct.

On the lattice of integral triples of sum zero, multiply each such
factor by $2^{1+\max(0,-a)}$. Modulo two it becomes
$x\mapsto(3e_i-\mathbf 1)x_i$. Its image generator has ones in
both positions other than $i$, so the product still has rank one
modulo two. An integral scalar map on this lattice has rank zero or
two modulo two, a contradiction.
\end{proof}

For example, identify the plane with $\mathbb C$ and take
$f(w)=|w|^2$. Let $z$ be a root of $4z^2+3z+2=0$.
At $(z^2,z,1)$ the squared norms are $1/4,1/2,1$. The reflection
$z/4-3/2$ has squared norm $41/16$, and the inside contraction is
$(z^2+z+2)/4=z^3$. Thus the new ordered triangle is $z$ times
the old one. The same ranked contraction repeats forever.

\section{Consequences and limits of the argument}

\subsection{A local basin and curved levels}

\begin{corollary}\label{cor:basin}
Suppose $p$ is stationary and $f$ is $C^2$ with positive definite
Hessian on a neighborhood of $\overline B(p,2r)$. There is a sublevel
neighborhood of $p$ in this ball such that if all three initial
vertices lie in it, Theorems~\ref{thm:conv} and \ref{thm:rate} hold with
$W_i$ measured relative to $p$, irrespective of $f$ outside the ball.
\end{corollary}
\begin{proof}
Take $\chi<5/2$ by shrinking $U$. Choose the sublevel below the
minimum on the annulus $r/6\le|x-p|\le2r$. Since the sum of absolute
affine coefficients of any trial is at most $1+2\chi<6$, all trials
stay in $B(p,r)$ and all accepted points stay in the sublevel.
Take the smooth maximum of $f$ and
$\alpha(|x-p|^2-r^2)+\beta$, with $\beta<f(p)$ and $\alpha$ large,
on the larger ball, then use the quadratic alone outside. Here and
below one may smooth $\max(x,y)$ by averaging $\max(x,y+t)$ against
a smooth even probability density of small support. This gives a
convex nondecreasing function of its two arguments, with partials
summing to one, agreeing with the maximum away from a narrow strip.
Thus positive definiteness persists and no trial changes.
\end{proof}

The next result addresses the level curvature question raised in
\cite{Concurrent}. For the standard coefficients its proof could use
Theorem~1 of that paper in place of Theorem~\ref{thm:conv}.

\begin{corollary}\label{cor:tangent}
Let $f$ be continuous and coercive on the plane with a unique minimizer
$p$. Suppose that off $p$ the function is $C^2$, its gradient never
vanishes and its Hessian is positive on nonzero vectors tangent to
its levels. The convergence conclusion of Theorem~\ref{thm:conv} holds.
\end{corollary}
\begin{proof}
A maximum in the interior of a nontrivial segment would have zero
directional derivative and nonpositive second derivative along it.
Thus $f$ is strictly quasiconvex. In particular contractions succeed.
Write $a\le b\le c$ temporarily for the three limiting values.
If $b<c$, eventually every move is a contraction. Take a convergent
subsequence of input triangles. At the limit the retained midpoint
scores at most $b$ and the other contraction endpoint at most $c$.
The new score is strictly below $c$, impossible. If $a<b=c$, the
best is eventually fixed and expansions cease. Since five $R_2$ are
impossible, take a subsequence of contractions. The midpoint now
scores strictly below $b$ in the limit, forcing the next second
value below $b$. Thus all limiting values coincide.

Suppose $a>f(p)$. All points evaluated by the stated rule have value
at least $a$, including rejected trials, since a better reflection would be
accepted or beaten. All lie in a ball of radius $R$ about $p$ by
compactness and the trial formulas. Take $f(p)<l_0<l_1<a$.
On the part of the closed ball of radius $R+1$ with $f\ge l_0$,
$P=\exp(k f)$ has positive definite Hessian for large $k$.
Indeed $\nabla^2f+k\nabla f\nabla f^{\mathsf T}$ is positive
definite by the tangent bound and the Schur complement, uniformly
by compactness. Compare \cite[Proposition 5.2]{BGJ}.

Choose a positive definite quadratic centered at $p$ with values
strictly between $e^{kl_0}$ and $e^{kl_1}$ on this ball. Use it
alone below $l_0$ and take its smooth maximum with $P$ elsewhere
on the ball. As in Corollary~\ref{cor:basin}, a second quadratic
makes the resulting function global without changing it on the
radius-$R$ ball. This function takes a lower value at $p$ than at
any trial, yet preserves every decision. This contradicts
Theorem~\ref{thm:conv}.
\end{proof}

For instance $\log(1+(x^2+y^2)^2+x^4)$ satisfies the last corollary.
Its Hessian vanishes at the origin. If the hypotheses of
Corollary~\ref{cor:basin} hold near the minimum as well, applying it
on the convergent tail gives the same six-step estimate.

The curvature condition alone permits much slower decay of the
objective error. Take $f(0)=0$ and $f(x)=1/\log(1+|x|^{-2})$
elsewhere. This function satisfies Corollary~\ref{cor:tangent} and
gives the same decisions as $|x|^2$. For the standard pair each
step preserves at least half the diameter. Some vertex has norm at
least $d_i/2$, so
\[
              W_i\ge\frac{1}{\log(1+4^{i+1}/d_0^2)} .
\]
In particular no geometric upper bound is possible.

\subsection{Exact comparisons on the parabola}

We record two consequences for the standard model $q$ itself.
A weak word specifies the old order, tested branches, insertion
ranks and all their closed comparisons, as in Section~\ref{sec:regular}.
Call it \emph{consistent} if scores can be assigned to its distinct
tested sites so that the original strict and weak comparisons hold
simultaneously, including rejected trials. These scores need not
be the model scores.

\begin{proposition}\label{prop:model}
For the standard coefficients, consider positive-area model paths
with the inherited order and all the weak comparison tests.
Over their complete groups the supremum of $M/E$
is strictly below one. No ordered word in these paths containing both $C$ and $E$
can repeat by vertical translation. In any fixed bounded box, the
lengths of consistent weak paths starting with area at least a
fixed positive number are bounded.
\end{proposition}
\begin{proof}
Use horizontal width for diameter and put $G=1$. The proof of
Lemma~\ref{lem:recur} applies uniformly in this model. Indeed scale
width to one at inputs. The contraction test bounds the relative
scores by one. The transformations in Lemma~\ref{lem:collision}
and a vertical translation put the input in a compact set. For
a long string the two-reflection spread estimate holds at both
ends in squared width units. The horizontal differences agree up
to sign and labelling, and $A$ is unchanged. Thus no localization
on a compact level curve is needed.

In detail, a sequence of active inputs with $\Gamma\to0$ would
give the forbidden first expansion of Lemma~\ref{lem:scalar}.
The fixed-block argument of Corollary~\ref{lem:floor} therefore
applies, with horizontal widths in place of diameters. Similarly,
if the gain from $B\ge b_*$ approached one, extracting the single
short interval would contradict the strict gain in Section~4.
Finally the energy estimate of Lemma~\ref{lem:energy} is exact in
projection. These are the inputs to Lemma~\ref{lem:recur}, so
$M\le\kappa E+C$ with $\kappa<1$. For large $E$ this gives
$M/E\le(1+\kappa)/2$. For bounded $E$, Lemma~\ref{lem:group}
gives $M/E\le1-1/E$.

A repeating translated word with a mark is a union of complete
groups after cyclic shift, hence increases area. Without marks a
short active interval puts $B$ above threshold, after which it
increases strictly, also impossible.

Finally, from arbitrarily long paths as stated one can extract an
infinite bounded weak path with positive starting area. Fix every
finite set of labels by diagonal subsequences. Equality of affine
trial sites is equality of their barycentric rows for every
noncollinear start, so each prefix retains consistency. A last
infinite string of reflections is impossible by the affine lattice
argument of Lemma~\ref{lem:spread}, using a consistent assignment
on a finite prefix reaching a repeated triangle. Thus there are
infinitely many nonreflections and, by bounded area, infinitely
many contractions. The recurrence proof above forces infinitely
many marks. Area at least doubles between successive marks,
contradicting boundedness.
\end{proof}

There is also a direct realization of each finite consistent word
as a run on a smooth coercive objective with positive definite Hessian.
Start with $e^q$, whose Hessian form at $(x,y)$ on a vector $w$ is
$e^q(w_x^2+(xw_x+w_y)^2)$. Complete it outside the tested box by a
quadratic as in Corollary~\ref{cor:basin}. Add disjoint smooth bumps
at the distinct tested sites, with heights equal to a common small
positive multiple of the assigned scores. Strict comparisons already
present are preserved, ties are resolved as assigned and the
perturbation can be made arbitrarily small in $C^2$. This last
construction is for a finite word. It supplies no single objective
realizing arbitrary choices of weak ties.

\subsection{Why the endpoint charts matter}
For small $d>0$ put $h=d^2/2$ and take
\[
        f=x^2+y+y^2+xy^2,\qquad
        A=(0,0),\quad B=(d,-3d^2/4),\quad C=(0,h).
\]
Cut off just the cubic term outside a small ball, leaving it
unchanged near zero. A cutoff at scale $r$ changes the quadratic
Hessian by $O(r)$, giving a uniformly convex objective.
Two successive $R_1$ translate the ordered triple by $A-C$.
After $j$ pairs let $t=jh/\sqrt d$. Relative to the translated $A$
and in units $d^2$, substitution gives the following scores with
errors $o(1)$ uniform for bounded $t$.
\[
\begin{array}{c|cc|cc|cc}
 &B&C&r_1&r_2&e_1-r_1&e_2-r_2\\ \hline
 &1/4+t^2&1/2&-1/4+t^2&-1/2&3/8+t^2/2&3/8-t^2/2
\end{array}
\]
The last two columns are differences of scores. The string of $R_1$ moves ends
at $t=1/2+o(1)$. For the Taylor quadratic at zero the $t^2$ terms
are absent. Thus over order $d^{-3/2}$ pairs a vanishing change of
Hessian can change a normalized gap by a fixed amount.

Appendix~\ref{bounds:sec} gives tests for the size of the gradient
using only a few decisions. Appendix~\ref{app:potential} gives a
different obstruction to a one-step argument. Even for a fixed
quadratic, a continuous translation-invariant monotone function
of the unordered triangle cannot distinguish shapes of equal area.

\section{Concluding remarks}

For the standard pair, Corollary~\ref{rate:counts} identifies
$-\log_2(W_n/W_0)$ up to a bounded error with $M_n-E_n$. Does
$(M_n-E_n)/n$ have a limit for every noncollinear start, even on
$x^2+y^2$? The six-step estimate gives a positive lower limit.
It leaves open whether two different subsequential rates can occur
along a single run.

There is a related extremal question for the model of a regular level. Among strict
complete groups for $q$ with freely varying initial triangle, what is
\[
               \lim_{k\to\infty}\sup_{E\ge k} M/E \, ?
\]
Proposition~\ref{ex:seq} gives a lower bound of $.229433\ldots$
by varying the starting triangle. Proposition~\ref{prop:model}
puts the answer strictly below one. The examples use a long last
run of expansions. Earlier runs might leave a triangle from which
more contractions are possible at the same total cost.

\paragraph{Verification files.}
The five programs and their expected output are available at
\begin{center}
\href{https://github.com/michaeliu4/nelder-mead-verification/tree/7d97894bf5f2ec5812c48e290b0da393ea269921}{\nolinkurl{github.com/michaeliu4/nelder-mead-verification}}
(commit \href{https://github.com/michaeliu4/nelder-mead-verification/tree/7d97894bf5f2ec5812c48e290b0da393ea269921}{\texttt{7d97894bf5f2}}).
\end{center}
All five use only the standard library of Python~3.11 or later.
Run \texttt{short.py} and \texttt{long.py} for the two tests in
Appendix~\ref{term:cert}, \texttt{spectral.py} and \texttt{count.py}
for the numerical bounds in Sections~\ref{sec:stop} and~\ref{term:sec},
and \texttt{examples.py} for the finite words in Lemma~\ref{loc:escape}
and Appendices~\ref{loc:relative} and~\ref{ex:sec}.
The tests use rational arithmetic. Decimal output is for display.

\clearpage
\section*{AI statement}
OpenAI's GPT-6.2 Astra and GPT-6 in Codex assisted with proofs,
computations and writing. Anthropic's Claude Opus~5.5 and Fable~5.2
helped check the arguments and explore extensions. In reviewing the
manuscript, Claude Opus~5.6 identified a missing case in
Appendix~\ref{loc:relative} and Google's Gemini Carbon High suggested
the five-step comparison and the hexagon example.
The author takes full responsibility for all mathematical results
and the contents of this manuscript.

\clearpage
\appendix
\section{Spread after an expansion}\label{app:energy}

Here we prove the model inequality in Lemma~\ref{lem:energy}. Write
$\rho$ for the product of the two adjacent horizontal spacings and
$D$ for three times the squared displacement of the middle abscissa
from the midpoint of the extreme chord. Both are invariant under
reflection. Over a string of reflections
\begin{equation}\label{eq:rise}
 h_{\rm last}-h_{\rm first}\le
             \min\{2\rho,\max(0,D-h_{\rm first})\}.
\end{equation}
Indeed with retained projections $\pm u$ about their midpoint and
worst offset $v$, the reflected score relative to the best is
$s-h+v^2-u^2$. At an extreme discard the spread cannot rise.
At an interior discard $v^2-u^2=-\rho$, so $R_1$ is forced and
rejection of expansion implies $h\le s/2-u^2/2+2v^2$.
The new spread is $h+\rho\le3v^2=D$.

To get the first bound, start at the first interior discard.
Normalize the endpoints to abscissae $0,1$ with scores $0,s$ and
the middle to abscissa $t$ with score $h$. Its reflection has
abscissa $1-t$ and score $s-h-\rho$. The next trial reflects the
old right endpoint to $-t$ with score $t^2-h$. Acceptance requires
$h\ge t^2$, hence $t<1/2$ since otherwise
$h+\rho\le3(t-1/2)^2<t$. The new worst, the old left endpoint,
is again interior. Putting the better endpoint on the left gives
\[
 (t',h',s')=
 \begin{cases}
 (t,h-t^2,s-t) & \text{if the second move is }R_1,\\
 (1-t,h+\rho-s,t-s)&\text{if it is }R_2 .
 \end{cases}
\]
The first pair lowers the spread. The second gains at most $\rho$
and permits at most one more reflection, gaining $\rho$. This also
covers an incomplete pair.

Now take $u=1$, $x=|v|$ at expansion. The new squared length sum
in our convention is $S'=3+4x^2$, and
$h'=2h-s/2-3x^2+3/2$. To prove the lemma the increase after this
step must be at most
\[
                 9/14+11x^2/7+s/2-(3+x^2)/140 .
\]
For $x\le1/2$, $2\rho=2-8x^2$ and $D-h'\le15x^2-3/2$.
Use the latter, truncated below at zero, up to $x^2=3/20$ and
the former thereafter. The affine inequalities in $x^2$ hold at
both ends of each piece. For $x\ge1/2$, $2\rho=8x-4$ and
$D-h'\le2x^2-9x+25/4$ by $h\ge s/2+2x^2-1/2$. Subtracting the
first bound on $[1/2,33/50]\cup[5,\infty)$ leaves at least
$(219x^2-1120x+647)/140$, positive by the nearest endpoints to its
vertex. On $[33/50,5]$ the second leaves at least
$(-61x^2+1260x-788)/140$, positive by concavity. The allowance is
positive throughout. When $u=0$ we have $\rho=0$ after expansion
and the expansion alone gives the result.

\section{Projection estimates for short intervals}\label{loc:details}

\subsection{The retained chord}
\begin{proof}[Proof of Lemma~\ref{loc:chord}]
After the opening contraction put the endpoints at $0,1$ and the
new point at $s$, reversing if necessary so $0<s\le1/2$. Write the
score at projection $x$ and signed height $H$ above the chord as
\[
 f_Z(x,H)=xZ+x(x-1)/2+H .
\]
Here $Z$ is the difference of the endpoint scores. Initially $Z=z$.
For the new point at $s$ write $H$ for its height. Lemma~\ref{loc:reverse}
gives $s\le1/4$ and, with $p=1/2-2s$,
\begin{equation}\label{loc:chordineq}
 \frac{pz+\max(0,z)}2-\frac{p(1+p)}4
 \le H\le(1/2-s)z,\qquad |z|\le p(1+p)<3/4 .
\end{equation}
Indeed the inverse trials at $-p,1+p$ have heights $2H,-2H$ and
both scores must be at least $\max(0,z)$. The middle point has
score strictly below the larger endpoint score.

When $z\ge0$ the reflected trial from the right endpoint scores
strictly above the middle, since $z<1-s$. For acceptance or
expansion it would have to score at most zero, requiring
\[
 z\ge (2-s)/2+H/(1-s).
\]
This is impossible for $H\ge0$. For $H<0$ use $z<p/2$ and
$H\ge-3/16$ from \eqref{loc:chordineq}.

Consider instead successive pairs of reflections starting with
the left endpoint. We claim the only possible complete pair
preserves $s,H$ and replaces $Z$ by $Z+s$. Initially $z\le0$ and
$-3/8\le H\le0$. While $z\le Z\le0$ the middle point cannot be
worst. At $Z=0$ the preceding right endpoint test still excludes
that choice. Reflection of the left endpoint places the trial at
$1+s$ with height $H$. It cannot be discarded next. Discarding
the old middle at $s$ would give reflected score $2Z+1$, above
both survivors since $Z>-3/4$ and
\[
 2Z+1-f_Z(1+s,H)=(1-s)Z+1-s(1+s)/2-H>0 .
\]
Thus the old right endpoint, now interior, must be worst for the
string to continue. At the first pair this requires
$z\ge f_z(s,H)$. Together with \eqref{loc:chordineq} it gives
\[
 z\ge-(8s^2-8s+3)/12,\qquad
 -H\le(1-s)(3-2s)(1-4s)/12 .
\]
An expansion at this interior point would require
$-H\ge(1/2-s)(3/4-5s/2-Z)$, by comparing its two trials.
Even at $Z=0$ the latter bound exceeds the upper bound by
$(16s^3+16s^2-14s+3)/24>0$.
A reflection gives the point at $2s$ with height $2H$ between
endpoints $s,1+s$ of height $H$. This proves the claim. If
$0<Z+s\le s$ the right endpoint test again fails, since its lower
bound is at least $3/8$.

Only an expansion at the left endpoint at the start of a pair
remains. Its trials at $1+s$ and $3(1+s)/2$ have heights $H,3H/2$.
Comparing them and using \eqref{loc:chordineq} gives
\[
 H\le-(1+s)(Z+3/4+5s/4),\qquad
 z\le-9/20-12s/5-s^2/5 .
\]
This contradicts the first-pair lower bound on $z$ if any pair has
occurred. Hence the expansion is immediate. The point at $s$ is
now worst, since $f_z(s,H)-z\ge-3z/4-s(1-s)/2-p(1+p)/4>0$.
Its projected distance product is $(1-s)(3/2+s/2)\ge39/32$,
whereas the spread
$f_z(s,H)-f_z(3(1+s)/2,3H/2)$ is at most $15/16-9s/8$ by
$z\ge-3/4,\ H\ge-3/8$. Thus contraction follows.
\end{proof}

\subsection{The relative gains for one and two expansions}\label{loc:relative}
\begin{proof}[Proof of Proposition~\ref{loc:short}]
The absolute bound follows from the separate backward calculation
in Lemma~\ref{term:reset}, which uses only the elementary move tests
and the determinant bound. We prove the relative bounds here.

Normalize the first expansion as in Lemma~\ref{loc:origins}. Thus
$d=1$ and $L\in\{1,|t|,|1-t|\}$. Suppose a reflection follows this
expansion. To prove \eqref{loc:follow}, observe that for $e>1$ the trial at $e-1$ has score $-z+1-e-s<-z$,
so expansion was rejected. By \eqref{loc:firstE},
\[
 z+2s\le4-4e+3e^2/4,\qquad
 3s/2\le e^2/2-15e/4+61/16 .
\]
The quadratic is negative on $[5/4,11/2]$, and $t>-2$ gives
$e<11/2$. For $t\ge1$ the same reflected trial must score at most
zero, giving $z+s\ge2t-1/2$. The $C_1,C_2$ rows give respectively
\[
 z+s\le1/8+10t/3-5t^2/2\le23/24,\qquad
 z+s\le61/8-5t-3t^2/2\le9/8 .
\]
Thus only $t=1,s=0$ is possible for $t\ge1$.

\smallskip
\noindent\emph{A single.}
In units $d=1$, $l\in\{1,|e|,|1-e|\}$ cannot equal the projected
width by exteriority. For $0\le e\le1$ this gives $l<1$ and
$L\le1$. For $e<0,t<1$ we have $l\le1$ and $L<1$, since
$L=1$ would mean that the contraction retained the full chord,
contrary to Lemma~\ref{loc:chord}.

For $e>1$ the old second point, now worst, is interior. Hence a
reflection follows and $e=1+\delta$ with $0<\delta<1/4$ by
\eqref{loc:follow}. If $l=1$, Lemma~\ref{loc:reverse} at the end and
\eqref{loc:firstE} at the start give the incompatible bounds
\[
 (1+\delta)\delta(1+2\delta)/2\ge2A_1
 =z+es+e(e-1)/2\ge3/16+3\delta/4+3\delta^2/4 .
\]
Thus $l=\delta$. For $t\ge1$ and a following reflection, we have
$t=1,s=0,z\ge3/2$. Then $2A_1=z+3/8\ge15/8$ similarly excludes
$l=1$, leaving $l=1/2$. Without a following reflection $l=|e|$.
In the three possible origins $C_1,C_2,R_2$, the respective upper
bounds on $(L,l)$ are $(1/5,9/10),(11/10,7/10),(1,1/2)$.
Each gives strict positivity in \eqref{loc:single}.

\smallskip
\noindent\emph{Two expansions separated by reflections.}
Write $W=\max(1,e,1-e)$ for the width between the expansions.
We show that the second expansion retains this full width. For
coincident projections this follows from the preceding-reflection
test in Lemma~\ref{loc:origins}.

For distinct projections consider a reflection of an interior worst
point, rescaling temporarily to width one. Let $a$ be its smaller gap
to an endpoint. This reflection inserts first. If the old scores are
$0,s,h$, its score is $s-h-a(1-a)$. Rejection of expansion gives
$h-s/2\le3/8-2a(1-a)$. Thus the new spread $h+a(1-a)$ is at most
$3(1/2-a)^2$, whence $a\le1/4$. The far endpoint cannot be discarded
without contracting, since $3(1/2-a)^2<1-a$. At the near endpoint
an expansion would have parameter $t_2=-a/(1-a)$ and
$e_2=3/2-2t_2>3/2$. That would leave the new worst interior, forcing
a reflection and contradicting the upper bound in \eqref{loc:follow}
whose proof only needs $t_2>-2$. Reflection at the near endpoint
instead makes the old far endpoint interior and worst. This repeats
the argument.

For $e>1$ the first reflection is interior. For $0<e<1$ it leaves
zero worst between $e-1$ and $e$. For $e<0$ it inserts second since
$-z+1-e-s>-z$, using $s\le1$ from Lemma~\ref{loc:origins} for
$3/4<t\le1$. An immediate expansion would have $t_2=e<0$,
excluded as above. Another reflection leaves $e-1$ worst between
$2e-1$ and $e$. This proves the full-width claim.

Consequently $l\le W$, since the last expansion places its new
point within $W/2$ of the chord if outside. By \eqref{loc:S},
\[
 \Phi_0=4(1-t+t^2)-5L^2/4\ge 2-e+e^2,\qquad
 \Phi_1\le11W^2/4 .
\]
This suffices for $0\le e\le1$. Otherwise put $W=1+b$ with
$0<b\le1/2$. The middle point is at distance $(1-b)/2$ from
the midpoint. Using \eqref{loc:S} once more gives
\[
 \frac{\Phi_1}{\Phi_0}
 \le\frac{7(1+b)^2/4+(1-b)^2}{2+b+b^2}\le\frac{11}7,
\]
the last inequality being $33b^2-2b-11\le0$.

\smallskip
\noindent\emph{Adjacent expansions.}
The second has input projections $(e,0,1)$ and scores $(-z,0,s)$.
Its new point has projection $g$ and score $-H$, where
\begin{equation}\label{loc:adj}
 g=1/4-3t,\qquad H=3h-s/4-6t^2+3t/4+3/32,\qquad
 h+s/4\ge3t^2+t/4+1/32 .
\end{equation}
The inequality compares the second expansion with its reflection.
It forces $t<3/4$, hence $e>0$. Indeed, for $t\ge3/4$ the bound
$s+h\le F$ in either first-rank row is too small. For $C_2$ the
upper bound on $2h+s/2$ minus its required lower bound is at most
$(147-156t-69t^2)/16<0$. For $R_2$ we have $s\le1-t$ and
$3/4\le t\le1$, giving $h>1$ and contradicting every alternative
in \eqref{loc:prev}.

If contraction follows at once, zero must be exterior to $g,e$, so
$4/3<e<11/2$. We have
\[
 \Phi_1=2e^2-6e+8,\qquad
 \Phi_0=e^2-e+13/4-5L^2/4,\qquad L\le\max(1,|t|).
\]
Indeed $L=1-t>1$ for $t<0$ would be the full chord, impossible
by Lemma~\ref{loc:chord}. With $t=3/4-e/2$ the two quadratic
upper bounds on $7\Phi_1-11\Phi_0$ are convex on either side of
$e=7/2$. Their values at $4/3,7/2,11/2$ are $-2,-151/4,-9/2$.

It remains to consider a reflection following the two expansions.
Its score $-H-z+eg$ requires $H\ge eg$. We first restrict $t$ to
$[-1/2,3/10]$. For $3/10<t<3/4$ we have $eg<0$, so this reflection
beats the best. Rejection of expansion requires
\[
 -320h+112s+2160t^2-1400t+189\ge0 .
\]
Eliminate $h,s$ using \eqref{loc:adj} and either $s+h\le F$ or
$2s\le h+1-t$ according to the insertion rank. The former gives
$3s/4\le23/32+t/4-9t^2/4$, the latter
$h\ge8t^2/3+t/3-1/12$. Thus one needs respectively
\[
 624t^2-1416t+363\ge0\quad\text{or}\quad
 1456t^2-1544t+267\ge0 .
\]
Both quadratics are negative at the endpoints and convex.

For $t<-1/2$ we have $P(t)>F$, so $R_1$ is impossible.
Only the $C_2$ origin remains by Lemma~\ref{loc:origins}, giving
\[
 s\ge s_0=(3h-3t^2/4+2t-2)/4,\qquad h\le h_+=4-4t+3t^2/4.
\]
Substitute $s=s_0,h=h_+$ to obtain
\[
 0\le H-eg\le-5(63t^2+36t-71)/32,\qquad
 eg-z\ge(129t^2-60t-56)/16>0 .
\]
Thus $-7/5<t<-1/2$ and the reflection inserts second. The new
worst projects to $e$. The margins for its reflection to beat the
\emph{second} vertex and for its expansion to beat that reflection are
\[
 H-z-g(g-e),\qquad H-z-(eg-z)/2-2g(g-e)-3e^2/8 .
\]
Both increase with $s$ and then with $h$ after setting $s=s_0$.
At the smallest $h$ allowed by $H(s_0,h)\ge eg$ they equal
\[
 (144t^2-648t+19)/72,\qquad -5(144t^2+216t+7)/144 ,
\]
respectively. Both are positive on $(-7/5,-1/2)$.

The reflected trial at $2g$ has score $-2H+g^2$. If $H>g^2$
it beats the best, forcing a third expansion. The only remaining
possibility is $R_2$ with $H\le g^2$. Indeed, the trial beats the
second vertex strictly, and even at a limiting tie with the best
the positive expansion margin rules out $R_1$. Now
$eg\le H\le g^2$ gives $g\ge e$, so $-7/5<t\le-5/4$.
The new projections and scores relative to the best are
\[
                (g,2g,g+e),\qquad (0,g^2-H,eg-z).
\]
Here $0\le g^2-H\le g(g-e)<1$ since $g<9/2$ and $g-e<3/20$,
while $eg-z>13$ by the lower bound above. The worst projection lies
between the other two, possibly at an endpoint. Its reflection beats
the best by $(eg-z)-(g^2-H)+e(g-e)>0$. The expansion beats the
reflection since
\[
                  (eg-z)-(g^2-H)/2+2e(g-e)-3g^2/8>0 .
\]
Thus a third expansion is forced in either case.

\begin{samepage}
For an example requiring the extra reflection, take the ordered $(x,q)$ pairs
\[
          (0,0),\qquad (-13/10,99/10),\qquad (53/20,7987/800).
\]
Direct substitution gives $C_2 E E R_2 R_2 E$, starting with an
inside contraction. Here $t=-13/10$ and the trial at $2g$ misses
the best score by $7/160$.
\end{samepage}

On the remaining interval $L\le1$ and
$\Phi_1=e^2-eg+g^2+l^2$. Excluding full width at the terminal
contraction gives the following lower bounds by substitution.
\[
\begin{array}{c|c|l}
 l&\text{range of }t&11\Phi_0-7\Phi_1\ \text{at least}\\ \hline
 |g|&[-1/2,3/10]&65/4-16t-68t^2\\
 |e-g|&[-1/2,1/12]&23/4-44t-12t^2\\
 e&[1/12,3/10]&15/16+31t/2-33t^2
\end{array}
\]
All three are concave and positive at their endpoints. This finishes
the bounds on $\Phi$. The area is unchanged for a single and doubles
for a double, giving the remaining assertions.
\end{proof}

\subsection{The upper bound at a zero input}\label{loc:barrier}

To finish Lemma~\ref{loc:zero}, suppose $B_0>1/8$ in the far row.
The entry and exit determinant bounds give
\[
 (7+r^2)^{3/2}/8<A_0
 \le\min\{r(r^2-1)/2,(r+2)(r+6)/4\} .
\]
Thus $7/3<r<9/2$ by monotonicity of the two normalized bounds on
the excluded ranges. Write the scores at $-r/2,-1,1$ immediately
after contraction as $p,a,b$, with $\{a,b\}=\{0,s\}$. Put $D=r^2-1$
and let $m$ be the lesser of the old worst and reflected scores.
Then $s\le m\le(s+D)/2$. Evaluating the midpoint and the determinant,
\[
 p=(s-1)/4+m/2-r^2/8,\qquad
 A_0=|m-D/2-s/2+r(b-a)/2|.
\]
For this projected shape a reflection at the interior point requires
spread at most
\[
 J=3(1+r/2)^2/4-4(r-2)\le J(7/3)=35/16 .
\]
Indeed it inserts first, so expansion was rejected. For interior
distances $x,y$ this gives $h-s'/2\le3(x+y)^2/8-2xy$ with $h$ the
spread and $s'$ the second score above the best. Use $s'\le h$,
$x=2$ and $y=r/2-1$.

If $a=s$, then $A_0\le D/2+(r-1)s/2$. Using
$(7+r^2)^{3/2}\ge r^3+21r/2$ gives
\[
 s>r^2/4-3r/4+15/8+23/(8(r-1))>\max(9/4,r^2/4-1).
\]
For the constant bound take the quadratic at $7/3$ and the reciprocal
at $9/2$. For the other bound subtract $r^2/4-1$ and take $r=9/2$.
Hence $p\le s/2-1/2+r^2/8<s$. The worst is interior and its
spread exceeds $J$, forcing expansion.

If $b=s$, then $A_0\le\max(D/2,rs/2)$. The same cubic inequality
excludes $D/2$, whence
\[
 s>(7+r^2)^{3/2}/(4r)
 \ge r^2/4+21/8+7/(2r^2)>r+2 .
\]
Squaring the middle comparison gives $35r^4/4+49r^2-196\ge0$.
The last follows from $(r-2)^2/4+7/(2r^2)>3/8$, using the second
term through $r=3$ and the bounds at $3,9/2$ thereafter. Again
$p<s$, and the spread exceeds the product $r+2$ of the distances
at the worst point. Contraction is impossible. A reflection makes
the point at $-r/2$ interior and worst, with spread at least
\[
 p\ge3s/4-1/4-r^2/8
 >r^2/16+55/32+21/(8r^2)>35/16 .
\]
An expansion is again forced. This proves the upper bound.

\section{The two finite suffix tests}\label{term:cert}

Here we give a reproducible rational calculation for
Lemmas~\ref{term:reset} and \ref{term:tail}. It checks a continuum of
starting triangles. The only subdivision variable is the middle projection
\(t\) just after the last expansion. A failed interval test leads to a
longer suffix, without discarding any triangle.

\subsection{Rows for a fixed word}

Use the three projection orders in Section~\ref{term:sec}, with scores
\(0,s,h\). Start with \(s\ge0,\ h-s\ge0\). Given retained sites
\(a,b\) in score order, put \(p=(a+b)/2,\ T_\nu(v)=p+\nu(v-p)\).
To reconstruct a word, read it from right to left. Delete the newly
inserted site \(v\) from rank \(i\), leave \(a,b\) in their inherited
order, then append \(w\) as specified below. Each row adds the indicated
inequalities and \(q(w)\ge q(b)\).
\[
\begin{array}{c|c|c|l}
 \text{letter}&i&w&\text{additional tests}\\ \hline
 E&1&T_{-1/2}(v)&q(v)\le q(T_{-1}(w))\le q(a)\\
 R_1&1&T_{-1}(v)&q(T_{-2}(w))\ge q(v)\\
 R_2&2&T_{-1}(v)&\\
 C_i&i&T_2(v)&q(T_{-1}(w))\ge q(w)
\end{array}
\]
For \(R_1\) the expansion was tested and rejected. For \(C_i\) the
better of the old worst and its reflection was \(w\) and both scored at
least \(q(b)\). A contraction is always the leftmost letter, so we need
not choose which of the two was the old worst.

We may omit \(C_3E\) even in the weak limit. If \(v\) entered third,
the next expansion would be the other old trial \(d=T_{-1}(w)\)
and its reflection trial would be \((p+d)/2\). Thus
\[
 q(b)\le q(d)\le q((p+d)/2)\le q(a)\le q(b).
\]
Equality implies
\(0=(x_a-x_b)^2/16+(x_p-x_d)^2/8\) by the midpoint identity,
impossible at positive area.

All rows have the form
\(n_i\cdot(s,h)+f_i(t)\ge0\), where \(n_i\) is constant and \(f_i\)
has degree at most two. To generate them interpolate
\(x\) and \(q-x^2/2\) affinely, then restore the quadratic term.
For the short test only, split each root according to whether a
reflection follows the last expansion. For the initial ordered triple
\(a,b,c\) add \(q(T_{-1}(c))\le q(b)\) in the reflection case and the
opposite inequality in the immediate contraction case. In the latter
case use only \(g=t,1,1-t\), respectively, in the three projection
orders of Section~\ref{term:sec}. Otherwise, and always for the long
test, allow both \(t,1-t\).

\subsection{Eliminating the scores}

Use two lists. The first contains nonzero quadratics or lower degree
polynomials \(f\) that must be nonnegative. Include \(f_i\) for every
zero normal. For each pair of opposite nonzero normals use a positive
combination cancelling the normals. For each triple \(i,j,k\) compute
\[
 \det(n_j,n_k),\quad\det(n_k,n_i),\quad\det(n_i,n_j).
\]
If all three have the same strict sign, use their absolute values as
weights on \(f_i,f_j,f_k\). Discard identically zero results.

The second list contains bounds on \(\epsilon\Delta\),
\(\epsilon=\pm1\). For each independent pair of normals solve
\[
 \lambda(t)n_i+\mu(t)n_j
  =\epsilon\,\nabla_{s,h}\Delta .
\]
Both multipliers are affine. Keep the record \((\epsilon,\lambda,\mu,P)\)
with
\[
 P(t)=\epsilon t(1-t)/2-\lambda(t) f_i(t)-\mu(t) f_j(t).
\]
Wherever \(\lambda,\mu\ge0\), the rows imply
\(\epsilon\Delta\ge P(t)\). Call a point excluded if a first-list
polynomial is negative there, or if for each sign there is a record
with \(\lambda,\mu,P\ge0\) there. In the second case \(\Delta=0\).

\subsection{Interval test}

Split \([0,1]\) at every isolated coincidence of two abscissas in
each reconstructed triple, including the triple after the last
backward step. For each resulting closed interval \([l,r]\), perform
the following two tests.
\begin{enumerate}
\item For \(f(t)=a+bt+ct^2\) in the first list, test
\[
 \max\{f(l),f(r),2a+b(l+r)+2clr\}\le0 .
\]
Require at each endpoint either \(f<0\) or that the point be excluded
as above. If any \(f\) passes, close the interval. The displayed
values are the Bernstein coefficients with the middle one doubled.
The Bernstein basis sums to one and is nonnegative on the interval,
with every term positive in its interior.
Since \(f\) is nonzero it is strictly negative in the interior.
\item For each second-list record with both multipliers nonnegative
at both endpoints set
\[
 z=\min\{P(l),P(l)+(r-l)P'(l)/3,P(r)-(r-l)P'(r)/3,P(r)\}.
\]
These are the cubic Bernstein coefficients, so
\(\epsilon\Delta\ge z\) throughout. Require \(z>0\).
For each allowed gap \(g\), require the same one of
\[
 2z>(1-g)(2-g),\qquad
 z^2>(2b)^2(1-g+2g^2)^3
\]
to hold at both endpoints, with \(b\) from \eqref{term:gap}.
The right sides are convex in \(t\). Thus one record passing for all
allowed gaps contradicts \eqref{term:gap} and closes the interval.
\end{enumerate}
If neither test closes the interval, bisect it and require both halves
to close, allowing at most fourteen bisections along each path.
The word closes only if all intervals close.

\subsection{Word recursion}

Start with \(E\) at each root. In the long test return success
immediately on the word \(E^{12}\), the desired suffix.
Otherwise run the interval test. If the word closes, return success.
For an unclosed word starting with a contraction, or of length exceeding
20, return failure. In all other cases prepend each of the following
permitted letters and require success for every child.
\begin{itemize}
 \item Always try \(R_1,R_2\). Try \(E\) unless this is the short test
 and two expansions are already visible.
 \item Try \(C_1,C_2,C_3\) in the short test or once three expansions
 are visible in the long test. Omit \(C_3\) if the current first
 letter is \(E\).
\end{itemize}
These rules include every possible predecessor. The length cutoff
would report failure if reached on an unclosed word. The following
counts give, in order, words requiring predecessors and words closed
by the interval test. The short counts combine both roots per order.
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\text{short}}&\multicolumn{2}{c}{\text{long}}\\
 \text{order}&\text{branch}&\text{close}&\text{branch}&\text{close}\\ \hline
 (0,t,1)&10&40&53&215\\
 (0,1,t)&3&14&6&19\\
 (t,1,0)&0&2&0&1\\ \hline
 \text{total}&13&56&59&235
\end{array}
\]
There are no failures. The short test visits 69 words and closes
every branch. In the long test the table counts 294 words. One
further word, \(E^{12}\) in the first order, returns immediately
without an interval test. Thus \(m\ge12\) is the only remaining case.

For a check on the longest branches, take \(C_2 E^{10}\) in order
\((0,t,1)\). Here \(b=.0255\). Splitting at coincidences gives
16 intervals. The first test closes 12 and the second closes the
remaining four, without bisection. For \(C_2 E^{11}\) the corresponding
counts are 18, 14 and four.

\section{Counting contractions when the radius falls}\label{rate:appendix}

We supply the count in Proposition~\ref{rate:shape}. Work in the
limiting group of Lemma~\ref{rate:extract} with $\delta\ge1$.
An interval with $k$ expansions contributes $1-k$ to the excess.
Recall that $\rho$ is the multiplier of $Q$ and $\beta$ the radius
ratio. Both multiply under concatenation.

\subsection{The opening interval}

The opening has $N\ge3$ expansions and radius ratio $\beta_L$.
The remaining short intervals have excess $N+\delta-1$. We show
\begin{equation}\label{rate:ceiling}
 B_1\le\max\{b_*,2^{-(N-1)/2}/8\}.
\end{equation}
Suppose the landing satisfies $\mathcal H$, since otherwise
$B_1<b_*$. Take the prefix $P$ of the short intervals ending just
before their last zero. Its excess is at least $N+\delta-2\ge2$.
At the input of that zero $B\le1/8$ by Lemma~\ref{loc:zero} in
the absence of a long gap, and by Lemma~\ref{loc:loss} otherwise.
As $\beta_P\ge 2^{-\delta/2}/\beta_L$, \eqref{rate:change} gives
\begin{equation}\label{rate:opening}
 B_1\le \tfrac18\,2^{-(N-2)/2}\beta_L\rho_P^{3/2}.
\end{equation}
If $P$ contains a loss, $\rho_P\le25/32<2^{-1/3}$ by
Proposition~\ref{loc:pair}. Otherwise $\beta_P=1$ and
\eqref{rate:change} directly gives $B_1\le2^{-(N+\delta-2)/2}/8$.
This proves \eqref{rate:ceiling}.

In particular $B_1\le1/16$. Consider the last long gap in the
opening, if any. If it ends at an expansion, the continuations of
Lemma~\ref{loc:escape} give $B_1>.07$, since the remainder of the
opening is bounded. Otherwise it ends at the closing contraction
and follows an expansion. Its initial height is at least $3/16$
by Lemma~\ref{loc:double}, and its radius ratio is at least
$\beta_L$. Hence $u_1=0$ and $B_1=H_{\rm end}/2\ge3\beta_L/32$.
Now $\mathcal H$ holds, so \eqref{rate:opening} gives instead
$B_1\le\beta_L/(8\sqrt2)<3\beta_L/32$. This excludes every long
gap in the opening, including a gap before the first expansion.
The opening therefore lies in one chart and \eqref{rate:ceiling}
implies $B_1\le b(N)$ in Proposition~\ref{term:prop}.

\subsection{The final short intervals}

Consider any suffix of short intervals starting with $B\ge b_*$,
or with $u=0$ and $B\ge\alpha b_*$ for some $0<\alpha\le1$.
In the first case set $\alpha=1$. Suppose
\[
             \alpha\beta_{\rm suffix}\ge2^{-\delta/2}.
\]
We claim its excess $T$ satisfies
\begin{equation}\label{rate:suffix}
                         T\le\delta+3 .
\end{equation}
Otherwise $T\ge\delta+4$. The prefix up to, but excluding, the
penultimate zero has excess at least $T-2\ge3$. Let $B_p,B_l$
be the values at the penultimate and last zero inputs. If the prefix
contains a loss or starts with $u=0$, Proposition~\ref{loc:pair} gives
$\rho\le25/32$ on it. For the radius ratio $\beta_{\rm rem}$ from
the penultimate zero input to the end, \eqref{rate:change} gives
\[
 B_p\,\beta_{\rm rem}
 \ge b_*2^{(T-2-\delta)/2}(32/25)^{3/2}
 \ge 2b_*(32/25)^{3/2}>.07 .
\]
A zero starting at $B\ge.07$ cannot lose radius by
Lemma~\ref{loc:loss}, and multiplies $B$ by at least
$(40/17)^{3/2}/2$ by Lemma~\ref{loc:zero}. Each intervening active
interval multiplies $B$ by at least its own radius ratio. This follows
from \eqref{rate:change}, since $\rho<1$ for a single expansion and
$\rho\le11/14<2^{-1/3}$ for two. Consequently
$B_l>.07(40/17)^{3/2}/2>1/8$, which is impossible.

In the remaining case $\alpha=1$ and the prefix has no loss.
Then $B_p\ge2^{3/2}b_*>.07$, so again the penultimate zero has
no loss. The same contradiction follows unless an intervening
active interval loses radius. That interval has $\rho\le1/2$ by
Lemma~\ref{loc:loss}. The part preceding it has at least two
intervals, so its multiplier is less than one, and all subsequent
intervals before the last zero are active. The excess before that
zero is at least $T-1$, whence
\[
 B_l\ge b_*2^{(T-1-\delta)/2}2^{3/2}\ge8b_*>1/8 .
\]
This proves \eqref{rate:suffix}.

\subsection{The zeros immediately after the opening}\label{rate:zeros}

If $B_1\ge b_*$, \eqref{rate:suffix} applies at once. Otherwise
let $\alpha_i$ denote the radius ratio from the landing to the
$i$th contraction input, with $\alpha_1=1$. On the initial zeros
use
\[
 \widetilde B_i=B_i/\alpha_i,\qquad
 \widetilde I_i=I_i/\alpha_i .
\]
Stop on reaching $\widetilde B_i\ge b_*$, an active input, or the
end of the group, whichever occurs first. The number $n$ of zeros
so taken satisfies
\[
 n\le8.54+\frac{\log(b_*/I_1)}{\log 1.237}.
\]
We explain why the proof of Lemma~\ref{lem:stop} applies to these
quantities. All tests up to the input of the first loss use the
actual areas. At the first loss the zero starts at $r=2$ or $u=0$
and ends at $u'=0$ by Lemma~\ref{loc:loss}. In either case
$2u'+v'=(2u+v)/2$, so $\widetilde I$ gains a factor four.
All subsequent zeros preserve $u=0$ and multiply both modified
quantities by four. Thus the length identities used to group the
zeros still apply, and after the first loss each further zero by
itself gives the required gain.

In particular, a final incomplete group of nine or more zeros
must start with at least three slow returns, all before a loss.
Its initial upper bound $.0151$ for $I$ uses the actual area.
In the forced exit following a long string of slow returns, the
first subsequent ratio above seven is finite. The first loss can
therefore affect the next decision only if the ratio there is
exactly two. Only the far endpoint can then be discarded. The
resulting multiplier of $\widetilde B$ is
$(11/4)^{3/2}/2>2.1$, and any further multiplier is four.
Thus the exit estimate holds as well. No determinant inequality is
applied to an area enlarged by a change of radius.

At a crossing the actual $B$ is at least $b_*$, or $u=0$ and
$B\ge\alpha_i b_*$. In either case \eqref{rate:suffix} applies by
\eqref{rate:budget}. If a short active interval comes first, it
contributes at most zero to the excess. Its landing has $B\ge b_*$
or, by Lemma~\ref{loc:loss}, $u=0$ and $B\ge3\beta/32$ with
$\beta$ the ratio on that interval. Use $\alpha=\beta$ in the
latter case. At the next mark there is nothing left to count.
This proves the bound $n+\delta+3$ for the excess after the opening.

\section{Error estimates from individual steps}\label{bounds:sec}

Here we take the standard coefficients. Some estimates give
information before the eventual bounds of Theorem~\ref{thm:rate}
apply. Write $R=\sqrt{2(f(c)-f(p))}$.

\begin{proposition}\label{bounds:error}
Under the hypotheses of Theorem~\ref{thm:conv}, fix a compact
sublevel set. Every contraction with input vertices in this set
satisfies $AR\le C d^3$. For an active contraction of sufficiently
small diameter, $AR\ge c_0d^3$. The constants and the diameter
threshold depend only on $f$ and the set.
\end{proposition}

\begin{proof}
All accepted vertices before the next contraction lie in the set,
and all trials in a fixed compact set. At the opening contraction,
$f(r)\ge f(b)$ and the mixed difference give
$f(c)-f(a)\le C d^2$. Taylor expansion at $c$ bounds the scalar
products of $\nabla f(c)$ with both incident edges by $C'd^2$
in absolute value. Taking a determinant gives
\begin{equation}\label{bounds:grad}
                    A|\nabla f(c)|\le C''d^3 .
\end{equation}
Here only an upper Hessian bound is needed. Positive definiteness
on the compact set gives $|\nabla f(c)|\asymp R$.

For the converse suppose $d\to0$ at active inputs with $AR=o(d^3)$.
Use coordinates along and perpendicular to an initial diameter.
The transverse width $h=2A/d$ is $o(d)$ since $d=O(R)$.
Contraction leaves transverse width at most $h$ and longitudinal
width between $d/2$ and $d$, by solving for the discarded vertex.
Reflections preserve these widths. Within each trial the transverse
linear term is $O(Rh)=o(d^2)$ since all sites lie within $O(R)$
of $p$.

At the initial input divide displacements by $d$ and score differences
by $d^2$. Bounded spread bounds the longitudinal linear term.
After extraction the score is a scalar square up to translation
and positive scaling, because the longitudinal curvature is bounded
away from zero. Lemma~\ref{lem:scalar} rules out expansion after
any bounded number of reflections. For a diverging number, the
first two reflections force equal scalar radii and hence a repeated
projection. This collision is carried to the terminal end by
half-turns. There the last two reflections give bounded spread in
the same units by the proof of Lemma~\ref{lem:chart}. Take a new scalar limit
in the same direction, allowing a different curvature and center.
Its backward ray has height zero and cannot end at expansion by
Lemma~\ref{loc:double}. This contradicts activity.
\end{proof}

\begin{corollary}\label{bounds:criterion}
Let $f$ be strictly convex and $C^2$ with bounded sublevel sets,
and assume $\nabla^2 f(p)$ is positive definite. All vertices converge to $p$ if and only if
\[
             \sup_{i:\, A_{i+1}=A_i/2} A_i/d_i^3=\infty .
\]
In that case $A_i/d_i^3\to\infty$ over all iterations.
\end{corollary}

\begin{proof}
The area test selects precisely the contractions. By
\eqref{bounds:grad}, unbounded ratios force a subsequence of worst
vertices with vanishing gradient. Compactness, strict convexity and
monotonicity of the worst score imply convergence.

Conversely, let $P$ be the quadratic Taylor polynomial at $p$, and
let $\zeta$ be smooth, equal to one on the unit ball and zero outside
the ball of radius two. For small $\epsilon>0$ the function
\[
 P(x)+\zeta((x-p)/\epsilon)\bigl(f(x)-P(x)\bigr)
\]
has positive definite Hessian everywhere. Indeed, on the ball of
radius $2\epsilon$ the remainders of orders $k=0,1,2$ are
$o(\epsilon^{2-k})$, so the change to the Hessian of $P$ is $o(1)$.
This function agrees with $f$ on all vertices and trials of a
sufficiently late tail, and has bounded sublevels. Apply
Theorem~\ref{thm:rate} to this exact tail to get $A_i\asymp d_i^2$.
Since $d_i\to0$, the ratio diverges as claimed.
\end{proof}

\begin{proposition}\label{bounds:radial}
For $f(x)=|x-z|^2/2$ at an active contraction of any scale,
\[
             \frac{1}{128(3+\sqrt5)^2}\le
             \frac{A|c-z|}{d^3}\le\frac12 .
\]
The upper bound holds at every
contraction and is sharp. For $f$ as in Proposition~\ref{bounds:error}
and $H=\nabla^2 f(c)$, contractions with $d\to0$ satisfy
\[
 \frac{A_H|H^{-1/2}\nabla f(c)|}{d_H^3}\le\frac12+o(1)
\]
with area and diameter in the metric $H$.
\end{proposition}

\begin{proof}
Use the retained midpoint as origin and write the sites as
$\pm u,v$, with $U=|u|$, $V=|v|$. The two points $\pm v$ both
score at least as high as either retained point, or equivalently
\[
 |z\cdot u|+|z\cdot v|\le K=(V^2-U^2)/2 .
\]
Maximize $A|v-z|$ at a vertex of this diamond. When $z\cdot v=0$,
the maximum on that diagonal is
$V\sqrt{A^2+K^2}=V|v-u||v+u|/2\le d^3/2$.
When $z\cdot u=0$,
\[
 A^2|v-z|^2\le A^2(V^2+2K)+U^2K^2\le U^2(V^2+K)^2.
\]
Now $2U(V^2+K)=U(3V^2-U^2)\le(U^2+V^2)^{3/2}\le d^3$,
since the difference of the relevant squares is $V^2(V^2-3U^2)^2$.
Equality occurs at the outside contraction with
$u=(1/\sqrt3,0)$, $v=(0,1)$, $z=(0,-1/3)$.
For the smooth estimate take the Taylor quadratic at $c$ in the
metric $H$. Its center is at distance $|H^{-1/2}\nabla f(c)|$ from
$c$. The diamond inequality holds with an extra $o(d_H^2)$ on the
right. Taking the nearest point of the original diamond in the two
scalar-product coordinates changes $A_H|v-z|$ by $o(d_H^3)$ by
Cramer's rule. If $K<0$, the same rule gives $A_H|z|=o(d_H^3)$
and $A_H V\le V\sqrt{A_H^2+K^2}\le d_H^3/2$.

For the lower bound choose coordinates $(X,Y)$ about $z$ along
and perpendicular to an initial diameter. Put
$h=2A/d$, $J=2Rh$, $\ell=\sqrt{2J}$. As before, transverse width
is at most $h$ and the horizontal width after contraction is
$D\ge d/2$ until the next expansion. The residual $Y^2/2$ differs
by at most $Rh$ between vertices. Between the reflection and the
old second or worst the bounds are $J,2J$, respectively, since
the trial radius is at most $3R$ and the transverse distances are
at most $h,2h$. At accepted expansion both trials have radius at
most $R$ and their transverse distance is at most $h$.

Use $a,b,c,m,r$ now for the horizontal coordinates. Ordering gives
$|a|\le|b|+\ell$ and $\max(|a|,|b|)\le |c|+\ell$.
If $d>3\ell$, the first contraction leaves a point in each of
$X\le\ell$ and $X\ge-\ell$. Otherwise orient the axis so that
both survivors and the new point exceed $\ell$. Write $M=\max(a,b)$.
For inside contraction $4m(m-c)=r^2-c^2\ge-4J$, so
$c\le m+\ell/2$. A negative $c$ would give $|c|<m-2\ell$
from the new point, impossible. Thus $M-\ell\le c\le m+\ell/2$,
forcing $d\le3\ell$. For outside contraction $4m(m-c)\le4J$
forces $c>0$, and $|r|\ge b-\ell\ge M-2\ell$. A negative $r$
would give $(m+r)/2\le\ell$. Otherwise
$M-\ell\le c=2m-r\le\min(a,b)+2\ell$, again impossible.

A reflection preserves this bracket if $D>\ell$. Removing
$c\le\ell$ with $a,b>\ell$ would give $D\le\ell$ for $c\ge0$,
and $r^2-c^2>4J$ for $c<0$. Reverse signs for the other endpoint.
At expansion write the coordinates as $m\pm u,m+v$ with $v\ge0$.
Comparing the trials and using the order gives
\[
 2mv\ge3v^2-\ell^2,\qquad |u|\le v+\ell.
\]
The bracket gives $m\le |u|+\ell\le v+2\ell$, so
$v\le(2+\sqrt5)\ell$ and $D\le2(3+\sqrt5)\ell$.
Thus $d\le4(3+\sqrt5)\ell$ in all cases. Substitution of
$\ell^2=8RA/d$ proves the lower bound.
\end{proof}

\begin{proposition}\label{bounds:trial}
Suppose two $R_2$ moves are followed by a reflected trial which
does not improve on the best. In coordinates centered at that
initial best $a$ with metric $H=\nabla^2 f(a)>0$, put
$g=H^{-1/2}\nabla f(a)$ and let $d$ denote the metric diameter.
If the normalized Hessian differs from the identity by at most
$\eta\le1/2$ in operator norm on the ball of radius $3d$, then
\[
 |g|\le d\left(\frac1{\sqrt3}
       +\eta\sqrt{\frac{17/4+2\eta}{1-\eta^2}}\right).
\]
The constant at $\eta=0$ is sharp. With the first two moves alone
there is no uniform bound for $|g|/d$, even for quadratics.
\end{proposition}

\begin{proof}
Write $b,c$ for the other two vertices and $w=c-b$. The tests are
\[
 f(c)\ge f(b)>f(-w)>f(-c)\ge f(0),\qquad f(-b)\ge f(0).
\]
For $D(x,y)=f(x)+f(y)-f(x+y)-f(0)$ they give
$D(b,-c),D(-w,-b),D(c,-w)\ge0$. Integrating the Hessian over each
parallelogram bounds all three angle cosines of the triangle below
by $-\eta$. For $v=b,c$, Taylor's formula at $\pm v$ gives
$|g\cdot v|\le(1+\eta)|v|^2/2$. The same upper bound on $g\cdot w$
follows from $f(-w)\ge f(0)$. Integrating along $[b,c]$ gives
\[
 g\cdot w\ge-(|c|^2-|b|^2)/2-\eta d|w|
 \ge-|w|^2/2-2\eta d|w|
\]
by $b\cdot w\le\eta |b||w|$.

For $g\ne0$, write $-g/|g|=\alpha\widehat u+\beta\widehat v$
between adjacent unit rays of $\{\pm b,\pm c,\pm w\}$, with
$\alpha,\beta\ge0$. The triangle $0,u,v$ is congruent to the
original since $u-v$ is the third signed edge. Its circumcenter
has norm at most $d/\sqrt3$, as the largest angle lies between
$60^\circ$ and $120^\circ$. Its projections on the rays are
$|u|/2,|v|/2$. Order the rays so the respective errors in the bounds
for $-g$ are at most $\eta d/2,2\eta d$. The total error is at most
$\eta d(\alpha/2+2\beta)$. Since
$\alpha^2+\beta^2-2\eta\alpha\beta\le1$, Cauchy--Schwarz in this
quadratic form gives the stated estimate.

For sharpness take $f(x)=|x|^2/2+g\cdot x$, $b=(1,0)$,
$c=(1/2,\sqrt3/2+t)$ and $g\cdot b=g\cdot c=1/2$.
For small $t>0$ the tested scores at $c,b,-w,-c,-b$ are
$K+1/2,1,K,K-1/2,0$, where $K=|c|^2/2$. Then $|g|/d\to1/\sqrt3$.
Instead take $b=(t,t)$, $c=(1,0)$ and $g=(1/2,1/(4t))$.
The same scores are $1,1/4+t/2+t^2,1/4-t/2+t^2,0,t^2-t/2-1/4$.
The first two moves are still $R_2$ but the third trial beats the
best and $|g|/d\to\infty$.
\end{proof}

\section{The sharp scalar rate with a fixed best site}\label{app:scalar}

The exponent in Lemma~\ref{lem:scalar} can be improved when one
labeled best point survives. Consider the scalar comparisons for
$(x-t)^2$, with a nonconstant triple bracketing $t$ and the surviving
best site at zero. Along $j$ zero intervals, including all their
reflections, the width is at most
\[
          C\kappa^j W_0,\qquad \kappa=(\sqrt{33}-1)/8 ,
\]
where $W_0$ is the initial width and $C$ is absolute.
The constant $\kappa$ is the modulus of the negative root in
McKinnon's repeated inside contraction \cite[(2.4)--(2.5)]{McKinnon}.
Here we allow the other contraction and arbitrary intervening
reflections as well. This base is sharp. With $t=0$ the ordered triple $0,-\kappa,1$ undergoes
inside contraction inserting $\kappa^2$ and repeats up to signed
scale $-\kappa$.

To prove the bound put $\lambda=2\kappa$ and
$N=\max(b,c)+\lambda\min(b,c)$ for the two distances to zero.
Then $W\le N\le(1+\lambda)W$ for width $W$, and
$1-\lambda/4=\kappa\lambda$. We show that a contraction gives
$N'\le\kappa N+40|t|$, and any reflection string gives
$N'\le\max(N,2(1+\lambda)|t|)$. All-equal radii require support
$\{0,2t\}$, so the claims follow there from width alone.

Orient the worst at $C>0$. If the companion is $-B<0$ then
$-B/2\le t\le(C-B)/2$. The reflected score minus the worst is
$(B+2C)(B+2t)\ge0$. Equality ties the companion with zero strictly
below the worst, so reflection cannot be accepted. Inside contraction
inserts $z=C/2-B/4$. For $z\ge0$,
$N'\le B+\lambda z=\kappa(C+\lambda B)$, which exceeds
$\kappa N$ by at most $2\kappa(\lambda-1)|t|$.
For $z<0$ we have $B>2C$ and $B\le4|t|$. Outside contraction
requires $B=2|t|$ and gives $N'\le C/2+(3/4+\lambda)B$.

Otherwise orient the sites at $0\le B\le C$, discarding $C$.
Here $t\ge0$ and, if $B>0$, $t\le B/2$. A discarded duplicate
at zero would force equal radii. Reflection inserts $B-C$, giving
$N'=C+(\lambda-1)\min(B,C-B)\le N$. Inside contraction requires
$(B-2C)(B-2t)\ge0$, so $B\le2t$ and
$N'\le C/2+(1/4+\lambda)B$. Outside contraction inserts
$z=3B/4-C/2$. If $z\le0$ then
$N'\le B+\lambda(C/2-3B/4)\le\kappa N$.
Otherwise the contraction test gives $C\ge2B-2t$ and hence
$B\le4t$. These bounds prove both recurrences.

Consequently $N_j\le\kappa^j N_0+200|t|$. For $t\ne0$ take the
first index $i$ with $\kappa^i N_0\le|t|$, if reached.
Then $W_i\le201|t|$. Every subsequent width is at least $|t|$
by bracketing and survival of zero. Lemma~\ref{lem:scalar} therefore
bounds the number of remaining contractions by an absolute constant.
This absorbs the additive term in the claimed estimate.

\section{Monotone functions of a triangle}\label{app:potential}

This independent argument uses irrational rotations and the
inverse function theorem. The dependence of the proof on position and on several successive
moves has a simple motivation. Even for a single quadratic, a
translation-invariant function of the current triangle can record
no strict progress if it is monotone at every step.

\begin{proposition}\label{prop:potential}
Let $F$ be a continuous translation-invariant real function on
unordered noncollinear triangles in the plane. Suppose that for
$f(x)=|x|^2/2$ and the standard coefficients, $F$ is nondecreasing
at every accepted step from every initial triangle. Then
\[
                  F(T)=g(A(T)),\qquad g(2A)=g(A)
\]
for a continuous $g:(0,\infty)\to\mathbb R$, where $A$ is Euclidean
area. The same holds for nonincreasing $F$ by negation. Conversely
every such $F$ is unchanged at every step.
\end{proposition}

\begin{proof}
Translation allows us to choose the centre of the quadratic separately
for each comparison. We first show that halving any median from an
acute vertex leaves $F$ unchanged, with the opposite edge fixed.

Write $T=\{-u,u,v\}$, where the angle at $v$ is acute, so $|v|>|u|$.
With centre $-v$ the worst point is $v$ and reflection attains the
minimum. The reverse reflection works with centre $v$, giving
$F(-T)=F(T)$. With centre zero, reflection ties the worst and
inside contraction gives $T'=\{-u,u,v/2\}$. Choose $n\perp u$ with
$n\cdot v>0$. With centre $-Ln$ and $L$ large, the worst point of
$T'$ is $v/2$, its reflection $-v/2$ improves on the best, and
expansion to $-v$ improves further, by the terms linear in $L$.
Hence $F(T)\le F(T')\le F(-T)=F(T)$. We can therefore use the inverse
of a median halving whenever the angle at its output is acute.

\smallskip
\noindent\emph{A family of rotations.}
Centre the triangle at its centroid and write the first two vertices
as rows of $X$. The third is minus their sum. Halving the first or
second median and recentring acts by left multiplication by
\[
 M_1=\begin{pmatrix}1/2&0\\1/4&1\end{pmatrix},\qquad
 M_2=\begin{pmatrix}1&1/4\\0&1/2\end{pmatrix}.
\]
Put
\[
 K=M_1M_2M_1^{-1}M_2^{-1}
   =\frac1{64}\begin{pmatrix}60&-14\\14&65\end{pmatrix},\qquad
 \Sigma=\begin{pmatrix}1&-5/28\\-5/28&1\end{pmatrix}.
\]
Then $\det K=1$ and $K\Sigma K^T=\Sigma$. Thus conjugation by
$\Sigma^{-1/2}$ takes $K$ to a rotation. Its trace $125/64$ cannot
be a sum of roots of unity, since a rational algebraic integer is
integral. Its powers are therefore dense in the circle
$\{D\in\mathrm{SL}_2(\mathbb R):D\Sigma D^T=\Sigma\}$.

Write $P=XX^T=\left(\begin{smallmatrix}a&b\\b&c\end{smallmatrix}\right)$
and let $\kappa_\Sigma(P)$ be the ratio of the larger to the smaller
eigenvalue of $\Sigma^{-1/2}P\Sigma^{-1/2}$. We claim that all four
moves in $K$ preserve $F$ when $\kappa_\Sigma(P)<9/2$.
For rows $x,y$, acuteness at $x$ means
$(x-y)\cdot(2x+y)>0$. Apply this test at the output of each inverse
and the input of each direct move. In chronological order the tests
are $\operatorname{tr}(LP)>0$ with $L$ symmetric. The table rescales
each test by a positive constant.
\[
\begin{array}{c|r|c}
 &\operatorname{tr}(LP)&(\operatorname{tr}(\Sigma L))^2/(-\det(\Sigma L))\\ \hline
 M_2^{-1}&-4a-4b+35c&5476/759\\
 M_1^{-1}&140a-172b-13c&92/33\\
 M_2&-20a-44b+91c&92/33\\
 M_1&476a-316b-25c&5476/759
\end{array}
\]
Each symmetric $\Sigma^{1/2}L\Sigma^{1/2}$ has eigenvalues
$\lambda_+>0>\lambda_-$ with positive sum. The last column is
$(t-1)^2/t$ for $t=\lambda_+/|\lambda_-|$. Its entries exceed
$49/18$, the value at $9/2$, so $t>9/2$. In this eigenbasis the
diagonal entries of $\Sigma^{-1/2}P\Sigma^{-1/2}$ differ by a
factor less than $9/2$, proving the claim. The circle preserves
this condition. Iterating $K$ and using continuity gives invariance
of $F$ under the whole circle there.

\smallskip
\noindent\emph{From rotations to fixed area.}
Pass to orthonormal coordinates on the plane of labels with sum zero.
This replaces $X$ by $G^{1/2}X$ and $P,\Sigma$ by congruence with
$G^{1/2}$, where $G=\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$.
Relative eigenvalues are unchanged. The new $\Sigma$ has eigenvalues
$69/28,33/28$, of ratio $s=23/11$. Cyclic relabelling rotates the
label plane by $120^\circ$, giving three forms $\Sigma_i$ whose
major axes, as lines, are $60^\circ$ apart.

Let $\kappa(P)$ denote the ordinary eigenvalue ratio. On
$\kappa(P)<99/46$ all three circles preserve $F$ locally, since
$\kappa_{\Sigma_i}(P)\le s\kappa(P)<9/2$. Their generators are
$\Sigma_i J$, where $J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
These are linearly independent. Indeed the traceless parts of the
$\Sigma_i$ are nonzero vectors $120^\circ$ apart in the plane of
traceless symmetric matrices, and their traces are equal and positive.
The inverse function theorem applied to the product of the three
flows at time zero gives a neighborhood of the identity in
$\mathrm{SL}_2(\mathbb R)$. Hence $F$ is locally constant at fixed
signed area $\sqrt3\det X/2$. Each such slice is connected
by polar decomposition. At fixed determinant we can continuously
reduce the eigenvalue ratio to one by taking powers of the
unit-determinant part of $P$, and each component of $\mathrm O(2)$
is connected.
An odd relabelling reverses orientation. Thus $F=g(A)$ here.

Now let $1\le r=\kappa(P)\le21/4$ and choose the nearest major axis
of the $\Sigma_i$, at angle $|\theta|\le\pi/6$. Normalize both forms
to determinant one. Their relative trace is
\[
 (\sqrt{r/s}+\sqrt{s/r})\cos^2\theta
 +(\sqrt{rs}+1/\sqrt{rs})\sin^2\theta .
\]
It is largest at $|\theta|=\pi/6$ and, by convexity in $\sqrt r$,
at one of the two endpoints in $r$. The larger squared value is
$3179/483<121/18=(\sqrt{9/2}+\sqrt{2/9})^2$.
Thus $r_i=\kappa_{\Sigma_i}(P)<9/2$. The corresponding circle
rotates the relative form $\Sigma_i^{-1/2}P\Sigma_i^{-1/2}$ freely.
Align its major axis with the minor axis of $\Sigma_i$. This gives
ordinary ratio $\max(s/r_i,r_i/s)<99/46$ at unchanged area and
unchanged $F$. Hence $F=g(A)$ throughout $r\le21/4$.

\smallskip
\noindent\emph{The remaining triangles.}
The three median vectors are images under $X^T$ of label vectors of
length $\sqrt{3/2}$ with lines $60^\circ$ apart. Indeed each median
is $3/2$ times the corresponding centred vertex. Thus for the longest
median $v$ and eigenvalues $\lambda_1\ge\lambda_2$ of $P$, if
$r>21/4$ then
\[
 |v|^2\ge(9\lambda_1+3\lambda_2)/8>(201/200)\operatorname{tr}P .
\]
Since $\operatorname{tr}P=2|u|^2+2|v|^2/3$ for opposite half-edge
$u$, this vertex is acute. Halving its median quarters $\det P$
and decreases $\operatorname{tr}P$ by $|v|^2/2$. It therefore
multiplies $\operatorname{tr}P/\sqrt{\det P}$ by less than $199/200$.
This quantity is at least two, so finitely many halvings bring us
to $r\le21/4$.

One halving on an equilateral triangle changes $r$ from one to four.
Both triangles already satisfy $F=g(A)$, giving $g(A/2)=g(A)$ at
every scale. This removes the area changes in the preceding sequence.
Continuity follows by scaling an equilateral triangle. The converse
follows from the area multipliers $1,2,1/2$.
\end{proof}

\section{Groups with many contractions}\label{ex:sec}

The closing value \(B_1\) of a marked interval can fall below \(b_*\),
and the number of contractions before the next mark can grow linearly
in the number of expansions. All examples use the standard coefficients.
We give strict finite words for \(q=y+x^2/2\). The substitution
\((x,y)\mapsto(wx,w^2y)\) in \(f(x,y)=y+(x^2+y^2)/2\)
gives \(q+w^2y^2/2\) in units of \(w^2\). Thus each word occurs
on this one coercive quadratic for sufficiently small \(w>0\).
The initial triangle varies with the word.

\subsection{Finite examples}

Put \(P(x,s)=(x,s-x^2/2)\). Start with
\((a,b,c)=(P(0,0),P(1,s),P(t,h))\) and apply the substitution
\[
 (a,b,c)\longmapsto(c,d,3(c+d)/4-a/2),\qquad d=a+c-b
\]
exactly \(k\) times. This reverses the pairs in \eqref{term:pair}.
Use \((a,c,2b-(a+c)/2)\) as the initial triangle, so an inside
contraction restores the triple. Write \(C_{\rm in},C_{\rm out}\)
for the two types of contraction. The resulting words start with
\(C_{\rm in}(ER_2)^kE^m C_{\rm out}\).
\[
 \begin{array}{c|ccc|r|c|c}
 k&t&s&h&m&B_1\ \text{between}&\text{least gap}\\ \hline
 0&.15595&2.10&3.36&28&.02517,\ .02518&.0081\\
 6&.4025&.597&49.67&12&.02464,\ .02465&.0005
 \end{array}
\]
To check the table iterate the affine trials in Section~1 with rational
inputs. Take the minimum of the two adjacent score differences in each
ordered triple, the gaps at the branch boundaries for the reflection
and the gap between competing trials when both are evaluated. At
\(C_{\rm out}\) compute \(A^2/\Phi^3\) on its input. In the second row
the word continues \(C_{\rm in}EER_1E\), with the expansion rejected
at \(R_1\). With the initial move numbered zero, the next contraction is at
move 104, as one can check by the same iteration.
Hence \(M=2,\ E=18\) for that complete group.

Short groups may have larger ratios than the limits below. From
\(P(0,0),P(.58,.35),P(1,.37)\) the same calculation gives
\(C_{\rm in}(ER_2R_2)^2 E\,C_{\rm in}E^3\), with minimum gap
\(143/10240\). The next contraction after this prefix is at move 88.
The second contraction starts the next mark,
so the first group has \(M/E=1/3\).

\subsection{A sequence of complete groups}

Retain \(\alpha,\zeta,\tau\) from Section~\ref{term:sec} and set
\(\Lambda=\alpha^3/2\).

\begin{proposition}\label{ex:seq}
For every \(0\le r\le\log_2\alpha\) there
are strict complete first groups for \(q\), also realizable on
\(f(x,y)=y+(x^2+y^2)/2\), with \(E\to\infty\) and
\[
 \frac{M}{E}\ \longrightarrow\
 \frac{-\log\tau+(r/2)\log 2}{(1+r)\log\Lambda}.
\]
The limits at \(0\) and \(\log_2\alpha\) are \(0.103544\ldots\) and
\(0.229433\ldots\), respectively.
\end{proposition}

\begin{proof}
We construct the word
\[
 C_{\rm in}(ER_2)^k E^{n+2}R_2 C_{\rm in}^{j_n}
 \quad\text{followed by}\quad C_{\rm out}ER_2EE .
\]
The pure run ends very close to the minimum of a scalar quadratic.
The recurrence in the inside contractions is McKinnon's
\cite[(2.4)--(2.5)]{McKinnon}. During these contractions the small transverse displacement
eventually changes the ranks. We choose \(n\) so this change starts
a new marked interval.

\smallskip
\noindent\emph{The pairs.}
Take \(r=p/q_0\) rational with \(0\le r<\log_2\alpha\), \(n\) a multiple of
\(2q_0\), and \(k=rn\) if \(r>0\), \(k=2\) otherwise. Put
\[
 T=(7-\sqrt{33})/8,\quad K_c=\frac{128}{107+3\sqrt{33}},\quad
 K_*=(5+\sqrt{17})/4 .
\]
Fix \(K_c<K\le K_*\) when \(r=0\), or \(4/3<K\le K_*\) otherwise.
Immediately after the initial inside contraction prescribe projections
\(0,1,a\) and scores \(0,s_0,h_0\), with
\[
 a=\tfrac12+2^{-k}(T-\tfrac12-\delta/2),\qquad
 h_0=a s_0+(K-1)a(1-a)/2 .
\]
Thus \(K\) is four times area divided by \(a(1-a)\). Use
\(s_0>0\) sufficiently small for \(k=2\), and \(s_0=1/12\) for
growing \(k\). Let \(D_n=2^k K a(1-a)\), and choose \(\delta>0\) by
\[
 \delta=g\sqrt{D_n}\,\alpha^{-n/2},\qquad
 g^2=(\alpha-1)(\alpha-\zeta)/\alpha^3 .
\]
The right side decreases near zero and at zero is
\(O((2^k/\alpha^n)^{1/2})=o(1)\), giving a unique small root.
The desired ordered triple \(A,B,C\) is created from
\(B,C,2A-(B+C)/2\). Indeed \(h_0>s_0\), the old worst scores
\(-(s_0+h_0)/2+(3+2a+3a^2)/8>h_0\) and its reflection scores
\(2(s_0+h_0)+2a\) more, by substitution for large \(n\).

For a pair starting at \(0,1,t\) with scores \(0,s,h\), the new
\(t,s,D\) are \(3/2-2t,2t-1/2-s,2D\). The reflection following the
expansion has score relative to the previous best
\[
 L(t,s,D)=(1/2-2t)s-D+2t^2-1/8.
\]
It enters second if \(L<0\) and the new \(s>0\).
Throughout the preparation \( .41<t<.675\), so \(h\ge s\) implies
both strict expansion comparisons by \(2t(1-t)>3/8\).

For \(k=2\) check at \(\delta=0,s_0=0\).
The two new second scores are positive. The first \(L\) is below
\(-.02\), the second equals \(1/2-2Ka(1-a)<0\), since
\(4a(1-a)=1/K_c\) and \(128a^2-152a+41=0\).
Thus the comparisons persist for small positive \(s_0,\delta\).
For growing \(k\), put \(d_i=(-2)^i(a-1/2)\). Then
\[
 t_i=1/2+d_i,\quad
 s_i=1/4+(-1)^i(s_0-1/4+2d_0)-2d_i,\quad D^{(i)}=2^i K a(1-a).
\]
For \(i<k\), \(-.09<d_i<.175\) with \(d_i<0\) for even \(i\), so all \(s_i\) are positive,
as is \(s_k\to s_0+1-2T\). The first \(L\) tends to \(1/3-K/4<0\).
The second is negative since \(D^{(1)}\to K/2\), and for \(i\ge2\)
use \(D^{(i)}\ge D^{(2)}\to K\) and \(2t_i^2-1/8<.79\).
In both families the pure run starts at \(t=T-\delta/2\),
with \(D=D_n\) and second score \(s=s_k\).

\smallskip
\noindent\emph{The run of expansions.}
Use affine coordinates \(x,z\) with \(y=(s-1/2)x+D_nz/2\).
Index the chronological triple \((t,1),(1,0),(0,0)\) by \(-1,0,1\).
Under continued expansions the recurrence of Section~\ref{term:sec}
gives
\[
 \begin{gathered}
 z_i=c+d-c\alpha^i-d\zeta^i,\qquad
 x_i=X_0+A_0\zeta^i-\delta z_i/2,\\
 c=\frac{2}{(\alpha-1)(\alpha-\zeta)},\quad
 d=\frac{2}{(1-\zeta)(\alpha-\zeta)},\quad
 A_0=\frac1{1-\zeta},\quad X_0=-\zeta A_0 .
 \end{gathered}
\]
We verify expansion from every triple starting at \(i=-1,\ldots,n\).

For bounded indices and \(k=2\), first set \(\delta=0\).
Then \(.514<s<.516,\ 1<D_n=K/K_c<2.22\) for small \(s_0\).
The initial expansion is strict by \(h\ge s\) and
\(-s/2-2T(1-T)+3/8<0\). At \(i\ge0\) the discarded site lies
strictly between the retained projections, by the alternating
\(\zeta\)-term. Thus the reflection beats the best if the ranks
have held so far, by the quadratic reflection identity.
The score has form
\(\text{constant}+C_1\zeta^i+C_2\zeta^{2i}-\sigma\alpha^i\),
with \(C_1=A_0(X_0-1/2+s)-D_nd/2,\ C_2=A_0^2/2,\ \sigma=D_nc/2\).
Writing \(R(u)=u^2+u-1\), the expansion minus reflection score is
\[
 C_1\zeta^i(\zeta^3-R(\zeta))
 +C_2\zeta^{2i}(\zeta^6-R(\zeta)^2)
 -\sigma\alpha^i(\alpha^3-R(\alpha)).
\]
It is negative since
\(.101(.90)+.106(2.20)<.5(1.25)\), using these respective
upper bounds on the first two coefficient products and lower bounds
on the third, and \(\zeta^2<\alpha\).
For growing \(k\), \(D_n\to\infty\). The first expansion is strict
since \(h\to\infty\), and the second reflection beats the best by
\(s>2t-1/2\). Its expansion improves it by order \(D_n\).
Thereafter at bounded indices the score divided by \(D_n\) tends
to \(z_i/2\), strictly descending from the triple \(0,-1,-3/2\).
For a descending linear score both expansion comparisons are strict.

If \(i,n-i\to\infty\), then for fixed offsets \(h'\),
\[
 \frac{x_{i+h'}^2}{D_n\alpha^i}
 =O\big((\zeta^2/\alpha)^i/D_n+\alpha^{i-n}+\alpha^{-i}/D_n\big)=o(1).
\]
The limiting scores in these units, including the trials, are affine
on the samples \(-c\alpha^{h'}/2\), giving the same strict comparisons.

For bounded offsets from \(n\) put
\[
 X=x/(\sqrt{D_n}\alpha^{n/2}),\quad Z=z/\alpha^n,\quad
 U=gc/2,\qquad \epsilon=\tau^n/\sqrt{D_n}.
\]
Then \((X,Z)_{n+h'}=(U,-c)\alpha^{h'}+O(\epsilon)\), since
\((|\zeta|/\alpha)^n/\epsilon=\sqrt{D_n/\alpha^n}\to0\).
The score in units of \(D_n\alpha^n\) is
\(X^2/2+b_nX+Z/2\), where \(b_n=(s-1/2)/(\sqrt{D_n}\alpha^{n/2})=o(\epsilon)\).
Thus the limiting scalar score on \(\alpha^{h'}\), up to positive
scale, is \(u^2/2-\alpha^3u\). At samples \(1,\alpha,\alpha^2\)
the reflection \(R(\alpha)\) improves the best and the expansion
\(\alpha^3\) reaches the minimum. Earlier fixed offsets give strict
improvements as well. These three cases exhaust any sequence of
first incorrect decisions. The next reflection enters second since
its distance \(\alpha^2-\alpha\) from the minimum is less than
\(\alpha^3-\alpha^2\).

\smallskip
\noindent\emph{The return to a mark.}
Shear to \(Y=Z+(c/U)X\) and center at the new best \(O\).
The score difference on a displacement \((u,v)\) is
\(u^2/2+\ell_nu+v/2\) with
\(\ell_n=X_O+b_n-c/(2U)=O(\epsilon)\).
Let \(v_0,v_1\) be the worse and better survivor displacements.
Inside contractions inserting second would give
\[
 v_{j+2}=v_j/2+v_{j+1}/4,\qquad
 v_j=P a_+^j+Q a_-^j,\qquad a_+=\alpha/2,\quad a_-=-1/\alpha .
\]
The limiting horizontal displacements have ratio \(a_-\), so
\(Q_X\to-U\alpha^2(\alpha-1)<0\) and \(P_X,P_Y,Q_Y=O(\epsilon)\).
In fact \(P_Y/\epsilon\) tends to a positive constant. The signed
determinant of the chronological launch triple in \(x,z\) is \(-1\).
Each expansion multiplies it by \(-2\) and the reflection with the
stated survivor order keeps its sign and magnitude. Thus
\[
 (a_--a_+)\det(P,Q)=\det(v_0,v_1)=4(-1)^{n+3}\epsilon .
\]
Now use even \(n\) and \(P_XQ_Y=O(\epsilon^2)\).

Choose a subsequence and integers \(j_n=-\log_\Lambda\epsilon+O(1)\)
so that
\[
 d_{n,j_n}\to4/5,\qquad d_{n,j}=\frac{P_Y}{2Q_X^2}\Lambda^j .
\]
Indeed \(D_n/2^k\) has a positive limit and
\(\log_\Lambda(\tau\,2^{-r/2})=-1/2+(1-r)\log_\Lambda2/2\)
is irrational. A rational \(\log_\Lambda2\) would force a positive
power of \(\alpha\) to equal a power of two, impossible by conjugation.
Density modulo one persists along multiples of \(2q_0\).

For \(0\le j\le j_n\), scale horizontal displacements by \(Q_Xa_-^j\)
and scores by its square, absorbing the linear term into the vertical
coordinate. The two survivors then have coordinates
\[
 (1,d_{n,j})+o(1),\qquad (a_-,a_+d_{n,j})+o(1)
\]
uniformly. Indeed \(a_+/a_-^2=\Lambda\), and the errors are
\(O(\epsilon(a_+/|a_-|)^j+\epsilon|a_-|^{-j})=o(1)\) since both
bases are smaller than \(\Lambda\).
For \(j<j_n\) we have \(0\le d_{n,j}<.34\). On this whole range,
writing \(d'=d_{n,j},\ u'=1/\alpha\), reflection minus worst is
\(u'+(u')^2/2+(a_+-2)d'>0\) in the ideal coordinates. The inside
point \(((u')^2,a_+^2d')\) scores strictly between the best and
second. Thus all \(j_n\) proposed contractions occur.

At \(d'=4/5\) start from \(O=(0,0)\), \((-u',4a_+/5)\)
and \((1,4/5)\). Direct substitution gives the following scores
to within \(.002\).
\[
\begin{array}{c|rrrrr}
 \text{move}&C_{\rm out}&E&R_2&E&E\\ \hline
 \text{reflection}&1.1434&-.5068&-1.0413&-2.3697&-3.5990\\
 \text{accepted point}&.5522&-1.1635&-1.0413&-3.4671&-4.5503
\end{array}
\]
In fact iterating the same tests up to the next contraction gives
\[
        C_{\rm out} E R_2 E^7 R_2 E^{15} C_{\rm out}.
\]
The adjacent ordered gaps and the gaps in the branch comparisons
are greater than $.12217$. To check the bound, enclose $\sqrt{33}$
between adjacent multiples of $10^{-30}$, propagate the affine
coordinates at both endpoints and square the resulting intervals
to bound the scores. Hence this whole continuation persists for
the approximating triangles, first in $q$ and then after dilation.
Thus \(M=j_n+1,\ E=n+k+2\).
Taking the ratio gives the assertion for rational \(r\) in the
half-open range. For any other \(r\), including \(\log_2\alpha\),
use rationals tending to it and take the \(i\)-th group with
\(E\ge i\) and ratio within \(1/i\) of the corresponding limit.
\end{proof}

\begin{remark}
For the two-pair construction one may replace \(\alpha^3\) in
the definition of \(g^2\) by \(17/4\). The scalar minimum then moves
to \(17/4\). Since
\[
 (R(\alpha)+\alpha^3)/2<17/4,\qquad
 (\alpha+\alpha R(\alpha))/2<17/4<(\alpha^2+\alpha R(\alpha))/2 ,
\]
the last expansion is followed immediately by an outside contraction.
Here \(A\asymp2^n,\ \Phi\asymp\alpha^n\), so \(B_1\asymp\tau^n\to0\).

The lower thresholds on \(K\) are sharp in the following restricted
sense. Suppose the initial triple after contraction has \(0<a<1\),
\(h_0=a s_0+(K-1)a(1-a)/2,\ K\le K_*\). Suppose the pairs exhaust the
preparation, the final run tends to infinite length and its starting
\(t\) stays bounded. If \(k\to\infty\) then \(a\to1/2\).
For \(a>1/4\), insert \(s_0\le(K-1)a/2\) into \(L\le0\) to get
\[
 K\ge4a-1/3-1/(6a),
\]
hence \(\liminf K\ge4/3\) in this case. At fixed \(k\) the launch
scores stay bounded, so \(t\to T\). Otherwise the growing horizontal
mode in \eqref{term:resid} would give scores growing like
\(\alpha^{2i}\) along an infinite limiting run, contradicting descent.
Thus \(a\to1/2+(-1/2)^k(T-1/2)\). For odd \(k\) or even \(k\ge4\)
this exceeds \(.478\), giving a lower bound greater than \(K_c\).
For \(k=0\) one would have \(h_0\le(K_*-1)a/2<.101\) while the first
expansion requires \(h_0\ge3/8-2a(1-a)>.110\).
For \(k=2\) the second \(L\) is increasing in \(s_0\), so its value
at zero gives \(\liminf K\ge K_c\), as claimed.
\end{remark}

\end{document}